%% file: CUBIC_ASSIGNMENT_SCALING.tex
\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}

\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!40!black,urlcolor=blue!60!black]{hyperref}
\usepackage{microtype}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{convention}[theorem]{Convention}

\newcommand{\eu}{\mathrm{e}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\cyc}{\mathcal{C}}
\newcommand{\rh}{\mathcal{H}}

\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\height}{\operatorname{ht}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\Gam}{\operatorname{Gamma}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\parent}{\operatorname{par}}

\title{Cubic scaling and the square-root transition in random assignment}
\author{Jack Kenter}
\address{Independent Researcher}
\email{jackkenter.research@gmail.com}
\date{20 December 2026. Preprint, not peer-reviewed.}
\hypersetup{pdfsubject={Research preprint in probability and combinatorial optimization}}

\subjclass[2020]{Primary 60C05; Secondary 05C80, 90C27}
\keywords{random assignment problem, near-optimal solutions, exponential costs, essential uniqueness, random mappings}
\hypersetup{pdftitle={Cubic scaling and the square-root transition in random assignment},pdfauthor={Jack Kenter}}

\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,{\rm d}}
\newcommand{\pl}[1]{\left(#1\right)_+}

\begin{document}

\input{parts/introduction}
\input{parts/preliminaries}
\input{parts/chart}

\input{parts/lower}
\input{parts/upper}
\input{parts/response}
\input{parts/tails}
\input{parts/gap}
\input{parts/profile}

\input{parts/fields}

\input{parts/asymptotic}
\input{parts/window}
\input{parts/crossover}
\input{parts/forecasts}
\input{parts/literature}
\section*{Computational scope}
In the reproducibility package, \texttt{paper/checks/} contains
\texttt{enclose.py} for Section~\ref{sec:enclose} and
\texttt{critical.py} for the gap and separation bounds in
Section~\ref{sec:crt-new} and Appendix M of the extended edition,
respectively. The package also provides selected finite checks
and the data and programs for both experiments. Neither the
simulations nor the supplementary theorems enter the proofs of the
main article.
\section*{AI-assistance disclosure}
The author directed the research. Large language models contributed
substantially to mathematical exploration, proof development, computation,
writing and adversarial review. Several arguments, including the comparison
at the collision scale, originated in model-generated proof proposals.
The manuscript has not undergone independent human peer review.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}

%% file: parts/introduction.tex
\begin{abstract}
How much does it cost to change at least $k$ matches of an optimal
assignment? For an $n$ by $n$ matrix of independent rate-one exponential
costs, we prove that the least extra total cost is asymptotic to
$\kappa(k/n)^3$ throughout $\sqrt n\ll k\ll n$, where
$0.532831235<\kappa<0.532831236$. On every such deterministic window
the supremum of the relative error tends to zero in $L^r$ for each
fixed $1\le r<\infty$, with no further rate condition.
D'Ambrosio obtains cubic-order bounds above the square-root scale and
the same coefficient when the matrix limit is taken first. To control relative
error we compare finite problems of different sizes at the same scale
of path collisions. When $k/\sqrt n$ tends to a positive constant,
the excess multiplied by $n^{3/2}$ converges in law to a nondegenerate
optimization value on a continuum tree. Below this scale the limit
is the nonexponential law of the rescaled gap to the second assignment.
The transition determines when a prediction made before seeing the
matrix can have vanishing relative error in probability.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{How much does it cost to change an assignment?}\label{sec:intro}

How isolated is the cheapest assignment? A small gap to the runner-up
need not mean that the two assignments look alike: one alternating
cycle can change many partners. To measure this separation, require
at least $k$ matches to change, leaving the choice of matches free.
When does doubling the quota multiply the extra cost by eight, and
when can both quotas be met by the very same competitor?

\subsection{The model and the observable}
Let $Y=(Y_{ij})_{i,j\in[n]}$ have independent $\Exp(1)$ entries, $[n]=\{1,\dots,n\}$. For a permutation $\pi$ of
$[n]$ write
\[
  E(\pi)=\sum_{i=1}^n Y_{i,\pi(i)} .
\]
Costs are \emph{unscaled sums}; with this normalization the expectation $\E\min_\pi E(\pi)$ converges to
$\zeta(2)$ by \cite[Theorem~1]{Aldous2001}. We use its value for comparison and in the extended edition.
Because the entries have a joint density,
distinct permutations have distinct costs almost surely, so there is an almost surely unique minimizer $\sigma$; on the null event of ties we let $\sigma$ be the least
minimizer in a fixed enumeration of the permutations, so that $\sigma$ is a measurable function of $Y$.
Put
\[
  d_n(\pi)=\frac1n\#\{i:\pi(i)\neq\sigma(i)\},\qquad R(\pi)=E(\pi)-E(\sigma)\ge0,
\]
\[
  F_n(d)=\min\{R(\pi):d_n(\pi)\ge d\}\qquad(0<d\le1).
\]
Throughout $n\ge2$. Composing $\sigma$ with an $n$-cycle changes
every match, so $F_n$ is finite, nondecreasing and almost surely
positive at every positive distance.

\paragraph{Two ways of requiring a change.}
In $F_n(d)$ the distance requirement must hold on each matrix. We also
consider a constraint imposed only on average, allowing larger changes
when alternatives are cheap.
A \emph{random permutation} is a random variable with values in the
permutations of $[n]$, defined on a probability space carrying $Y$; it may depend on $Y$ and on independent auxiliary
randomness. For $0<d\le1$ put
\[
  G_n(d)=\inf\bigl\{\E R(\pi):\ \pi\text{ a random permutation with }\E\,d_n(\pi)\ge d\bigr\},
\]
the minimal expected excess under an expected-disagreement constraint.

\subsection{The cubic law and its boundary}
Set $F_n(0)=G_n(0)=0$. For a total penalty $s\ge0$ let
\[
 P_n(s)=\max_\pi\{s d_n(\pi)-R(\pi)\}.
\]
This is the saving relative to keeping the optimum after adding
$s/n$ to each original match. Write $B=(3\kappa)^{-1/2}$ and
$A_*=2B/3$, where the constant $\kappa$ is specified in
Theorem~\ref{thm:coeffmain} below.
\begin{theorem}[Cubic cost above the square-root scale]\label{thm:all-window}
In exponential square assignment, for every fixed $1\le r<\infty$
and deterministic $0<b_n\le c_n\to0$ with $n b_n^2\to\infty$,
\[
 \E\sup_{b_n\le d\le c_n}|F_n(d)/d^3-\kappa|^r\longrightarrow0,\qquad
 \sup_{b_n\le d\le c_n}|G_n(d)/d^3-\kappa|\longrightarrow0.
\]
For $b_n^2\le s\le c_n^2$, with the supremum error tending to zero in $L^r$,
$P_n(s)/s^{3/2}\to A_*$. At these prices every optimizer has
$d_n(\pi)/\sqrt s\to B$ and $R(\pi)/s^{3/2}\to B/3$
in the same sense, including the supremum over optimizers.
\end{theorem}
These suprema are measurable: $F_n$ is a finite step function,
and each permutation's affine price function attains the maximum
on a closed interval, possibly empty or a single point. On each
nonempty interval use its endpoints and a countable dense set
in its interior.

For an integer quota $k$, put $d=k/n$ and $x=k/\sqrt n$. The
transition is governed by $x^2=nd^2$. At fixed positive $d$ the whole
limiting curve matters, not just its behavior near zero.

\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Number of required changes & Least extra cost in the square model\\ \midrule
$1\le k\ll\sqrt n$ & $n^{3/2}F_n(k/n)\Rightarrow D_*$, the runner-up law\\
$k/\sqrt n\to x\in(0,\infty)$ & $n^{3/2}F_n(k/n)\Rightarrow C(x)$, a nondegenerate law\\
$\sqrt n\ll k\ll n$ & $F_n(k/n)/(\kappa(k/n)^3)\to1$ in every finite $L^r$\\
$k/n\to d>0$ & $F_n(k/n)\to\mathcal F(d)$ in mean\\
\bottomrule
\end{tabular}
\end{center}

Throughout, $a\ll b$ means $a/b\to0$.
Section~\ref{sec:crt-new} defines $D_*$ and $C(x)$ on the same tree.
The first row concerns the least \emph{total} excess, not the
first switch under a penalty: the latter minimizes excess per unit
of disagreement.
Theorem~\ref{thm:composite} joins these regimes for means and
quantiles. Corollary~\ref{cor:predict} shows why changing the
coefficient cannot repair the approximation at the boundary.
For any fixed relative tolerance strictly between zero and one,
a prediction using only $n$ and $k$ can be correct with probability
tending to one exactly when $k/\sqrt n\to\infty$.

\subsection{The limiting profile and the constant}
Write $\|\,\cdot\,\|_\infty$ for the supremum over $[0,1]$.
\begin{theorem}[Uniform profile]\label{thm:uniform}
There is a deterministic continuous strictly increasing convex $\mathcal F$ on $[0,1]$ with
\[
 \E\|F_n-\mathcal F\|_\infty+\|G_n-\mathcal F\|_\infty\to0.
\]
For a deterministic convex $p$, $P_n\to p$ in expected supremum norm on compact price intervals and
$\mathcal F(d)=\sup_{s\ge0}\{sd-p(s)\}$.
\end{theorem}
\begin{theorem}[Iterated cubic coefficient]\label{thm:coeffmain}
There is a unique continuous survival function $H$ with
$H(t)+1-H(-t)=O(t^{-3})$ as $t\to+\infty$ solving, for $z\in\R$,
\begin{equation}\label{ode}
 M(z)=\int_z^\infty H(t)\,dt,\qquad
 H'(z)=\tfrac23\{(1-H(z))M(z)-H(z)M(-z)\}.
\end{equation}
With $B=\int_0^\infty H(z)H(-z)\,dz$ we have
\[
 p(s)\sim \tfrac23 B s^{3/2},\quad
 \mathcal F(d)\sim\kappa d^3,\qquad
 \kappa=\frac1{3B^2},\qquad 0.532831235<\kappa<0.532831236
\]
as $s,d\downarrow0$. The decimal enclosure uses the integer computation described
in Section~\ref{sec:enclose}. The formula for $\kappa$ is analytic.
\end{theorem}
In particular $\lim_{d\downarrow0}d^{-3}\lim_{n\to\infty}\E F_n(d)$ and its counterpart
for $G_n$ both equal $\kappa$. Uniform absolute convergence does not imply
relative convergence on a moving scale. At $d\ll n^{-1/2}$ even the orders of the two expectations differ.

\subsection{Why two limits require a comparison}
D'Ambrosio~\cite[Theorems A, B, 1 and 2]{DAmbrosio2026} also obtains
the uniform limiting curve and its iterated cubic coefficient for
exponential assignment and complete-graph matching. In square
assignment his simultaneous bounds already give cubic \emph{order}
above the square-root scale. For example, at
$k=\lceil\sqrt n\log\log n\rceil$ these bounds put the ratio to
$(k/n)^3$ between positive constants. Neither this nor uniform
\emph{absolute} convergence identifies its limit there.
Theorem~\ref{thm:all-window} gives the relative equivalent even on
windows starting arbitrarily slowly above $\sqrt n$;
Theorem~\ref{thm:crossover-new} gives the random law at the boundary.

Aldous and Percus~\cite{AldousPercus2003} predicted cubic scaling
for mean-field matching. Pagnani, Parisi and Ratiéville~\cite{PagnaniParisiRatieville2003}
studied a coupled recursion numerically for complete-graph matching.
For uniform or exponential costs the extended edition also obtains
$\kappa$ on the complete graph in mean root units, taking the even
vertex count to infinity before sending the changed fraction to zero.
The unrestricted shrinking result here concerns square assignment.
Section~\ref{sec:literature}
describes the models and cost units.

\paragraph{Why the square root?}
Relative to the optimum, a competitor consists of disjoint cycles.
The chart of Section~\ref{sec:chart} makes tree steps free and
expresses other costs using independent exponential residuals.
Following fresh steps for $\ell$ rows creates order $\ell^2/n$
opportunities in expectation to hit the path already traced. At
$\ell$ of order $\sqrt n$, a single return can therefore close a
cycle of the same order. Another way to see the cost scale is to
count potential returns from ancestors to descendants: with $n$
vertices and paths of order $\sqrt n$, one expects order $n^{3/2}$
such pairs, suggesting a smallest residual of order $n^{-3/2}$.
This heuristic omits eligibility and cycles with several jumps.
Counting routes and constructing competitors give simultaneous
bounds at every positive distance (Sections~\ref{sec:lower}
and~\ref{sec:wiring}). They explain the scale
$\max(d,n^{-1/2})^3$ independently of the exact coefficient.
Sections~\ref{sec:responses} and~\ref{sec:runner} distinguish
the first penalty that changes the solution from the least total
cost of any change.

\paragraph{The coefficient.}
Sections~\ref{sec:profile}--\ref{sec:enclose} first keep the
price fixed. On the Poisson tree, two projections give upper and
lower values. In fact Theorem~\ref{thm:whole} identifies
$\mathcal F(d)$ as the exact minimum excess over spatially invariant
perfect matchings on that tree with root disagreement at least $d$.
A repair of finite matchings recovers the quota
even when the finite cost curve is not convex. The small-price
behavior $p(s)\sim(2B/3)s^{3/2}$ makes the price for distance $d$
approximately $d^2/B^2$. Subtracting the saving from $sd$ gives
$d^3/(3B^2)$. This argument alone controls an iterated limit.

\paragraph{From the iterated limit to shrinking quotas.}
At price $s$, paths of order $s^{-1/2}$ and a sample of order
$n\sqrt s$ rows give order $L=ns$ repeat contacts. Section~\ref{sec:collision-comparison}
replaces the sampled problem by one depending on $L$ alone up to
controlled errors. The same $L$ can then be used at a different
matrix size where the fixed-price approximation is accurate.
Lemma~\ref{lem:band-window} controls the open ends in
Proposition~\ref{prop:open-window}. The key step is then
Lemma~\ref{lem:erase-window}. A rejected restart
can shift all later links if one pairs them by position. Instead we
match restarts by the cuts that created them, then randomize the
allocation. To recover independent tests with success probability
$2/3$ we integrate out the actual trajectory and then the ideal
restart marks. The critical
law in Theorem~\ref{thm:crossover-new} has a separate proof. It is
the large-argument conclusion of Corollary~\ref{cor:cross-large}
that uses the full comparison, not the converse.

\paragraph{Further results in the extended edition.}
The supplement proves uniqueness and endogeny of the charged
recursion at each fixed price. In particular $\mathcal F$ is strictly
convex and $C^1$ in the interior. Near-minimizers at the same hard
quota agree on all but a vanishing fraction of vertices, uniformly
in the quota (an absolute, not a relative, stability statement).
Complete-graph matching has the same limiting profile in mean root
units for continuous laws with linear behavior at zero. Under a
power remainder at zero the supplement also gives a logarithmic
shrinking window there, not the full range of
Theorem~\ref{thm:all-window}. In square exponential assignment the
first tie price and the number of rows changed at that tie, rescaled
by $n$ and $1/\sqrt n$ respectively, are asymptotically independent.
Appendix M goes further. After subtracting the first supporting line
from all limiting critical competitors, the entire remaining list is
independent of the first tie price. The first competitor selected by
price differs from the runner-up with limiting probability above $12.3\%$.

Appendix P distinguishes two kinds of freedom. For an excess budget
$t\to0$ with $L=nt^{2/3}\to\infty$, exponentially many alternatives
in $L$ can be separated on the scale $t^{1/3}$, each using a single cycle.
Yet only order $L/\log L$ disjoint cycles can be switched on and off
within budget. The word \emph{at least} also matters. When
$1\ll k^2/n\ll\log k$, requiring exactly $k$ changes raises the
minimum excess by a factor diverging in probability.

\paragraph{Finite interpretation.}
For $n=10{,}000$ and $k=500$, $x=5$. The leading term is about
$0.00006660$ in total cost units. It carries no finite error guarantee.
Proposition~\ref{prop:strip} bounds the chance of landing within
$10\%$ of that number by $0.737$ without using simulations. Appendix O in
the extended edition gives a separate statistical study of budgets.

\paragraph{Notation and conditioning.}
The main quantities are the sample lower-quota cost $F_n$, the mean-quota cost
$G_n$, the saving $P_n$, the first tie price $T_n^*$ and the disagreement $X_n(s)$.
$A_n(t)$ denotes the radius at excess $t$. The transition matrix $Q$ of a fresh
step given the potentials is distinct from the prefix kernel given the entire chart.
The infinite-tree argument uses fresh local variables in each section.
\begin{convention}\label{conv}
We write $x_+=\max(x,0)$ and use natural logarithms. Conditional probabilities
are regular conditional probabilities.
In the exponential model we distinguish the following four sources of randomness, in addition to independent sampling used in constructions
(Propositions~\ref{prop:chart}, \ref{prop:forest} and~\ref{prop:spacings}). The \emph{chart} $(U,D)$: given $U$, the
scaled diagonal costs $D_v$ are independent with explicit row laws. The \emph{tree data}: given $(U,D)$, the
\emph{pair} $(o,T)$ is uniform over eligible pairs (the parent choices are not independent in general), and the mark
$a$ is uniform and independent of the input costs and root.
The \emph{auxiliary prefix map} $f$ is the inverse image of $(o,T,a)$
under the concatenation in Lemma~\ref{lem:ferrers} and Remark~\ref{rem:NPS}.
Given the chart its rows are independent uniforms on their prefixes.
Equivalently one can generate these rows first, recover the pair and mark,
then reveal the residuals. An unrelated map would not give routes in the
observed tree. The
\emph{residuals}: given $(o,T,d,q)$, the $\xi_e$ of the off-diagonal arcs off $T$ are independent unit exponentials,
and $R_e=(-a_e)_++\xi_e$.

\end{convention}

%% file: parts/preliminaries.tex
\section{Preliminaries}\label{sec:prelim}

We use the following classical facts (see, e.g.,~\cite{BoucheronLugosiMassart2013} for concentration inequalities):
Markov, Chebyshev and Cauchy--Schwarz inequalities; Kolmogorov's maximal
inequality for sums of independent centered square-integrable variables; Hoeffding's lemma
($\E\eu^{\lambda(X-\E X)}\le\eu^{\lambda^2(b-a)^2/8}$ for $X\in[a,b]$) and Hoeffding's inequality; Bernstein's
inequality for independent centered summands bounded above by $b$ with variance sum $V$,
\[
  \Pr\Bigl(\sum X_i\ge t\Bigr)\le\exp\Bigl(-\frac{t^2}{2(V+bt/3)}\Bigr);
\]
the Efron--Stein inequality $\Var F\le\frac12\sum_i\E(F-F^{(i)})^2$, where $F^{(i)}$ is computed with the $i$-th
independent coordinate replaced by an independent copy; and McDiarmid's inequality
$\Pr(F\le\E F-t)\le\exp(-2t^2/\sum_ic_i^2)$ for $F$ of independent coordinates with bounded differences $c_i$.
We also use the change of variables formula, Fubini--Tonelli, and elementary exponential and Gamma integrals.
For the limit argument we also use standard compactness and fixed point theorems,
conditional expectations, the Poisson insertion formula and integrality of bipartite flows.

\begin{lemma}[Adapted Bernoulli lower tail]\label{lem:bernoulli}
Let $I_1,\dots,I_\ell\in\{0,1\}$ be adapted to a filtration $(\mathcal F_j)$ with $\Pr(I_j=1\mid\mathcal
F_{j-1})\ge p$ for every $j$. Then $\Pr(\sum_jI_j\le p\ell/2)\le\eu^{-p\ell/8}$.
\end{lemma}

\begin{proof}
$\E[2^{-I_j}\mid\mathcal F_{j-1}]=1-\frac12\Pr(I_j=1\mid\mathcal F_{j-1})\le1-p/2\le\eu^{-p/2}$, so by iterated
conditioning $\E2^{-\sum I_j}\le\eu^{-p\ell/2}$. By Markov,
$\Pr(\sum I_j\le p\ell/2)\le2^{p\ell/2}\eu^{-p\ell/2}=\exp(-p\ell(1-\log2)/2)\le\eu^{-p\ell/8}$, since
$(1-\log2)/2>0.15>1/8$.
\end{proof}

\begin{lemma}[Weighted exponential deviations]\label{lem:wexp}
Let $\epsilon_1,\dots,\epsilon_N$ be independent $\Exp(1)$ and $c_1,\dots,c_N\ge0$ deterministic, not all zero.
For $t>0$,
\[
  \Pr\Bigl(\Bigl|\sum_sc_s(\epsilon_s-1)\Bigr|\ge t\Bigr)\le2\exp\Bigl[-\min\Bigl(\frac{t^2}{4\sum_sc_s^2},
  \frac{t}{4\max_sc_s}\Bigr)\Bigr].
\]
Each one-sided tail $\Pr(\pm\sum_sc_s(\epsilon_s-1)\ge t)$ is bounded by the same expression without the factor $2$.
\end{lemma}

\begin{proof}
For $0\le x\le1/2$, $\log\E\eu^{x(\epsilon-1)}=-x-\log(1-x)=\sum_{k\ge2}x^k/k\le\frac{x^2}{2(1-x)}\le x^2$ and
$\log\E\eu^{-x(\epsilon-1)}=x-\log(1+x)\le x^2/2$. For $\lambda\ge0$ with $\lambda\max c_s\le1/2$, Markov gives
$\Pr(\pm\sum c_s(\epsilon_s-1)\ge t)\le\exp(-\lambda t+\lambda^2\sum c_s^2)$. Take
$\lambda=\min(t/(2\sum c_s^2),1/(2\max c_s))$. If the first term is the minimum the exponent is
$-t^2/(4\sum c_s^2)$; otherwise $\lambda\sum c_s^2\le t/2$ and the exponent is at most $-\lambda t/2=-t/(4\max
c_s)$.
\end{proof}

\begin{lemma}[Simplex bound]\label{lem:simplex}
If $\epsilon_1,\dots,\epsilon_k$ are independent $\Exp(1)$ then $\Pr(\sum_{i\le k}\epsilon_i\le t)\le t^k/k!$
for $t\ge0$.
\end{lemma}

\begin{proof}
The joint density is at most one on $\R_+^k$ and $\{x\in\R_+^k:\sum x_i\le t\}$ has volume $t^k/k!$.
\end{proof}

\begin{lemma}[Gamma upper tail]\label{lem:gammatail}
For every integer $m\ge1$, if $G\sim\Gam(2m-1,1)$ then $\Pr(G>3m)\le\eu^{-0.18m}$.
\end{lemma}

\begin{proof}
Let $k=2m-1<3m$ and $\theta=1-k/(3m)\in(0,1)$. By Markov,
$\Pr(G>3m)\le\eu^{-3m\theta}(1-\theta)^{-k}=\exp(-3m+k+k\log(3m/k))$. Now
$k\log(3m/k)=k\log\tfrac32+k\log\tfrac{2m}{2m-1}\le k\log\tfrac32+1$ since $\log(1+1/k)\le1/k$. Hence the
exponent is at most $-m+(2m-1)\log\tfrac32\le-m+2m\cdot0.41=-0.18m$, using $\log\frac32<0.41$
(use $1+.41+.41^2/2+.41^3/6>1.5$).
\end{proof}

\begin{lemma}[Stochastic domination]\label{lem:gammadom}
If $\lambda\ge m>0$ and $G\sim\Gam(k,\lambda)$ (shape $k$, rate $\lambda$), then $G$ is stochastically dominated
by $\Gam(k,1)/m$. Any mixture of such laws is dominated by $\Gam(k,1)/m$.
\end{lemma}

\begin{proof}
$\Gam(k,\lambda)$ is the law of $G_1/\lambda$ with $G_1\sim\Gam(k,1)$, and $G_1/\lambda\le G_1/m$. Mixtures
preserve the inequality between distribution functions.
\end{proof}

%% file: parts/chart.tex
\section{The rooted shortest-path chart}\label{sec:chart}

\subsection{Alignment}
Let $\Omega_{\mathrm{id}}\subset(0,\infty)^{n\times n}$ be the set of matrices for which the identity is the unique
minimizer of $\pi\mapsto\sum_iy_{i,\pi(i)}$. Two distinct permutations have equal cost only on a proper
hyperplane, so $\sigma$ is almost surely unique. Put $X_{ij}=Y_{i,\sigma(j)}$. The map $Y\mapsto(\sigma,X)$ is a
bijection from a full-measure set onto $S_n\times\Omega_{\mathrm{id}}$ (up to null sets), and each fibre
$\{\sigma\}\times\Omega_{\mathrm{id}}$ is the image of a column permutation, which preserves the density
$\eu^{-\sum y}$. Hence $\sigma$ is uniform, $X$ is independent of $\sigma$, and $X$ has density
$n!\,\eu^{-\sum_{ij}x_{ij}}\one_{\Omega_{\mathrm{id}}}(x)$. For a permutation $\pi$, the permutation
$\pi'=\sigma^{-1}\circ\pi$ satisfies $\sum_iY_{i,\pi(i)}=\sum_iX_{i,\pi'(i)}$ and $\pi(i)\ne\sigma(i)$ iff
$\pi'(i)\ne i$. Hence $F_n$ is the same functional of $X$ with the optimum replaced by the identity.

\begin{convention}
In rooted-chart calculations we write $Y$ for the aligned matrix, so that $Y$ has density $n!\,\eu^{-\sum
y}\one_{\Omega_{\mathrm{id}}}$, the optimum is the identity, $E(\pi)-E(\mathrm{id})=R(\pi)$ and
$d_n(\pi)=n^{-1}\#\{i:\pi(i)\ne i\}$. We also take a root $o$ uniform on $[n]$ and independent of $Y$.
For unconditioned graph events, individual-entry exposures, input-law comparisons
and local limits, $Y$ denotes the original independent array. Relabeling follows
those arguments and is used only for invariant events or a specified conditional
calculation. The aligned entries are not independent.
\end{convention}

\subsection{Shortest paths, potentials and reduced costs}
Let $\vec K_n$ be the complete digraph on $[n]$ without loops; arcs are ordered pairs $(i,j)$, $i\ne j$. Put
$d_i=Y_{ii}$ and give the arc $(i,j)$ the weight $\Delta_{ij}=Y_{ij}-d_i$.

\begin{lemma}\label{lem:cycles}
For $Y\in\Omega_{\mathrm{id}}$ every directed cycle of $\vec K_n$ has positive $\Delta$-weight.
\end{lemma}

\begin{proof}
A directed cycle $i_1\to i_2\to\dots\to i_k\to i_1$ with distinct $i_t$ defines the permutation $\pi$ that maps
$i_t\mapsto i_{t+1}$ (indices mod $k$) and fixes all other points; $E(\pi)-E(\mathrm{id})$ is the cycle weight,
which is positive by unique optimality of the identity.
\end{proof}

Hence the $\Delta$-distance $\operatorname{dist}(i,o)$ from $i$ to $o$, the infimum of the $\Delta$-weights of directed
walks from $i$ to $o$, is attained by simple paths: deleting a directed cycle from a walk does not increase its weight,
and there are finitely many simple paths. In particular $\operatorname{dist}(o,o)=0$. Let
$\Omega^\ast_o\subset\Omega_{\mathrm{id}}$ be the set where in addition (a) for every $i$ the shortest simple path
from $i$ to $o$ is unique, and (b) every arc not on these shortest paths satisfies the shortest-path inequality
strictly (defined below). Two distinct simple paths with the same endpoints have different sets of off-diagonal
entries, so (a) fails only on finitely many proper hyperplanes. For (b), suppose that (a) holds, let $(i,j)$ be an arc
not on these shortest paths, and let $P_i,P_j$ be the shortest simple paths from $i$ and $j$ to $o$. Equality in the
shortest-path inequality for $(i,j)$ reads $\Delta_{ij}+w(P_j)=w(P_i)$, with $w$ the $\Delta$-weight, a linear equation in
the entries of $Y$. It is not an identity: $Y_{ij}$ has coefficient $1$ on the left, since the simple path $P_j$ starts
at $j$ and so does not use the arc $(i,j)$, while on the right it has a nonzero coefficient only if $P_i$ begins with
$(i,j)$, which would put $(i,j)$ on a shortest path. Ranging over the finitely many choices of $(i,j)$, $P_i$ and $P_j$,
(b) fails only on a finite union of proper hyperplanes. Hence
$\Pr(Y\in\Omega^\ast_o)=1$ for each $o$. On $\Omega^\ast_o$ the first arcs of the shortest paths form a spanning
in-arborescence $T$ rooted at $o$ (every $i\ne o$ has exactly one outgoing arc, to its \emph{parent}
$\parent(i)$, and all paths lead to $o$), by uniqueness and optimal substructure.

Define potentials $q_o=0$, $q_i=-\operatorname{dist}(i,o)$, and for all $i,j\in[n]$
\begin{equation}\label{eq:aR}
  a_{ij}=d_i+q_j-q_i,\qquad R_{ij}=Y_{ij}-a_{ij}.
\end{equation}
Then $R_{ii}=0$, and for $i\ne j$, $R_{ij}=\Delta_{ij}+\operatorname{dist}(j,o)-\operatorname{dist}(i,o)\ge0$ by
the triangle inequality, with equality exactly on the arcs of $T$ (strict inequality off $T$ is condition (b)).
For every permutation $\pi$ the potentials telescope:
\begin{equation}\label{eq:Rpi}
  R(\pi)=\sum_i\bigl(Y_{i,\pi(i)}-d_i\bigr)=\sum_iR_{i,\pi(i)}+\sum_i\bigl(q_{\pi(i)}-q_i\bigr)=\sum_iR_{i,\pi(i)} .
\end{equation}
On tree arcs $a_e=Y_e>0$. Off the tree $Y_e=a_e+R_e>0$ and $R_e>0$, so $R_e>(-a_e)_+$.

\subsection{The inverse map and the Jacobian}
Fix a root $o$ and a spanning in-arborescence $T$ rooted at $o$. Consider parameters $d\in\R^n$,
$q=(q_i)_{i\ne o}\in\R^{n-1}$ (with $q_o=0$), and $R=(R_e)_{e\in\vec K_n\setminus T}$, define $a$ by \eqref{eq:aR},
and let
\[
  \Theta(o,T)=\Bigl\{(d,q,R):d_i>0\ \forall i,\ a_e>0\ \forall e\in T,\ R_e>(-a_e)_+\ \forall e\notin T\Bigr\}.
\]
Define $\Psi_{o,T}(d,q,R)=Y$ by $Y_{ii}=d_i$, $Y_e=a_e$ for $e\in T$ and $Y_e=a_e+R_e$ for $e\notin T$.

\begin{lemma}\label{lem:inverse}
For $(d,q,R)\in\Theta(o,T)$ the matrix $Y=\Psi_{o,T}(d,q,R)$ lies in $\Omega^\ast_o$, its shortest-path tree to
$o$ is $T$, and its potentials and reduced costs are $q$ and $R$ (with $R=0$ on $T$ and the diagonal). Conversely,
for $Y\in\Omega^\ast_o$ with tree $T$, the potentials and reduced costs of $Y$ lie in $\Theta(o,T)$ and
$\Psi_{o,T}$ maps them back to $Y$.
\end{lemma}

\begin{proof}
All entries of $Y$ are positive: $d_i>0$, $a_e>0$ on $T$, and $a_e+R_e>a_e+(-a_e)_+\ge0$ off $T$. Extend $R$ by
zero on $T$. For every arc, $\Delta_{ij}=Y_{ij}-d_i=q_j-q_i+R_{ij}$. Along a directed cycle the potentials cancel,
so its weight is $\sum R_e$ over its arcs. An in-arborescence contains no directed cycle, so every cycle contains an
arc off $T$, where $R_e>0$; thus every cycle has positive weight, and every permutation $\pi\ne\mathrm{id}$, being a
product of disjoint cycles, has $E(\pi)>E(\mathrm{id})$. A simple path from $i$ to $o$ has weight
$q_o-q_i+\sum R_e=-q_i+\sum R_e\ge-q_i$, with equality if and only if all its arcs lie in $T$, i.e. it is the
tree path. Hence the tree path is the unique shortest path, $\operatorname{dist}(i,o)=-q_i$, and the reduced costs
are $R$; off-tree arcs satisfy the shortest-path inequality strictly. The converse was shown in the previous
subsection, and $\Psi_{o,T}$ reproduces $Y$ by construction.
\end{proof}

\begin{lemma}\label{lem:jacobian}
For fixed $(o,T)$, $\Psi_{o,T}$ is an affine bijection of $\R^n\times\R^{n-1}\times\R^{n(n-1)-(n-1)}$ onto
$\R^{n\times n}$ whose Jacobian determinant has absolute value one.
\end{lemma}

\begin{proof}
Order the output coordinates as (diagonal; arcs of $T$; other arcs) and the inputs as $(d;q;R)$. The diagonal
outputs equal $d$. The tree outputs are $d_i+q_{\parent(i)}-q_i$, $i\ne o$. The remaining outputs are $R_e$ plus a
function of $(d,q)$. The matrix is block lower triangular. The diagonal blocks are the identity, the matrix
$B=(\partial(q_{\parent(i)}-q_i)/\partial q_j)_{i,j\ne o}$, and the identity. Ordering $[n]\setminus\{o\}$ by
increasing tree depth, the row of $i$ has $-1$ in column $i$ and possibly $+1$ in column $\parent(i)$, which comes
earlier; so $B$ is triangular with diagonal $-1$ and $|\det B|=1$.
\end{proof}

\subsection{Residuals and the chart law}

\begin{proposition}[Chart law]\label{prop:chart}
On $\Theta(o,T)$ write $\xi_e=R_e-(-a_e)_+>0$ for $e\notin T$. Then the random vector $(o,T,d,q,\xi)$ has, with
respect to counting measure on $(o,T)$ and Lebesgue measure on $(d,q,\xi)$, the density
\begin{equation}\label{eq:chartdensity}
  \frac{n!}{n}\,\eu^{-\Lambda(d,q)}\prod_{e\in T}\one\{a_e>0\}\prod_{i}\one\{d_i>0\}
  \prod_{e\notin T}\eu^{-\xi_e}\one\{\xi_e>0\},\qquad
  \Lambda(d,q)=\sum_id_i+\sum_{i\ne j}(a_{ij})_+ .
\end{equation}
In particular, conditionally on $(o,T,d,q)$ the residuals $(\xi_e)_{e\in\vec K_n\setminus T}$ are independent
$\Exp(1)$, and $R_e=(-a_e)_++\xi_e$ for every $e\notin T$.
\end{proposition}

\begin{proof}
The pair $(o,Y)$ has density $\frac1n\cdot n!\,\eu^{-\sum y}$ on $[n]\times\Omega_{\mathrm{id}}$, and
$\Omega^\ast_o$ has full measure. By Lemmas~\ref{lem:inverse} and~\ref{lem:jacobian}, for each of the finitely many
pairs $(o,T)$, the change of variables $Y=\Psi_{o,T}(d,q,R)$ maps $\Theta(o,T)$ bijectively onto the part of
$\Omega^\ast_o$ with tree $T$, with unit Jacobian. The further shift $R_e=\xi_e+(-a_e)_+$, $e\notin T$, is affine with unit Jacobian
(triangular in $(d,q,\xi)$) on each of the finitely many regions where the signs of the $a_e$, $e\notin T$, are
fixed; the boundaries $\{a_e=0\}$ are null sets, so its Jacobian equals one almost everywhere. Finally $\sum_{ij}Y_{ij}=\sum_id_i+\sum_{e\in T}a_e+\sum_{e\notin T}(a_e+R_e)$, and
$a_e=(a_e)_+$ on $T$ while $a_e+R_e=(a_e)_++\xi_e$ off $T$; so $\sum Y=\Lambda+\sum_{e\notin T}\xi_e$. Boundary
cases of the strict inequalities are null sets.
\end{proof}

\begin{remark}[Which variables are independent, and given what]\label{rem:residuals}
The independence in Proposition~\ref{prop:chart} is exact, but two points about it should be kept in view.

\emph{Residuals versus reduced costs.} The independent unit exponentials are the residuals $\xi_e$ of the
off-diagonal arcs off $T$, not the reduced costs themselves. On such an arc with $a_e>0$ (an \emph{eligible} arc, as defined in the next subsection) the two agree, $R_e=\xi_e$; on an arc with $a_e<0$ the reduced cost is shifted,
$R_e=-a_e+\xi_e$, and has conditional support $(-a_e,\infty)$. For instance, for the aligned $2\times2$ matrix with
rows $(1,1)$ and $(3,1)$ and root $o=1$, the identity is optimal, $T=\{2\to1\}$, $q_2=-2$, $a_{12}=-1$, $R_{12}=2$ and
$\xi_{12}=1$; the shift persists on an open set of matrices.

\emph{Fixed candidates versus selected optimizers.} The product law applies to the residuals of a \emph{fixed} set
of arcs, chosen as a function of the structural data $(o,T,d,q)$ alone. It does not say that the residuals used by
a permutation selected after seeing the costs are independent unit exponentials. For example, if $n=3$, $o=1$ and
$T=\{2\to1,3\to1\}$, the transpositions of $\{1,2\}$ and of $\{1,3\}$ each use one off-tree arc, $(1,2)$ and $(1,3)$; on
the event, of positive probability, that both arcs are eligible, the lesser of the two excess costs is
$\min(\xi_{12},\xi_{13})$, which is $\Exp(2)$ given the structure.
Thus Section~\ref{sec:lower} applies the product law before taking a
union over jump sets, and Section~\ref{sec:wiring} forms blocks before
minimizing over them. In the adaptive exploration of
Section~\ref{sec:collision-comparison} we instead specify which
coordinates are still unobserved at each step.
\end{remark}

\subsection{Scaled coordinates, ranks and prefixes}
Put $\bar q=n^{-1}\sum_iq_i$ and
\[
  D_i=n\,d_i,\qquad U_i=n(q_i-\bar q)\qquad(i\in[n]).
\]
$U$ lies in the hyperplane $\{\sum_iU_i=0\}$, on which we use the measure $\lambda_{\mathrm H}$ defined as the image of
Lebesgue measure on $(U_1,\dots,U_{n-1})$. Dropping any other coordinate instead gives the same measure, because the
change between two such coordinate systems on the hyperplane is linear with determinant $\pm1$. The quantity
$\Lambda$ depends on $q$ only through differences, and
\[
  a_{ij}=\frac{D_i+U_j-U_i}{n}.
\]

Almost surely the $U_i$ are distinct, since $(d,q)$ has a density by Proposition~\ref{prop:chart} and each set
$\{U_i=U_j\}$, $i\ne j$, is a proper hyperplane. We \emph{rank} the vertices by decreasing $U$ and from now on identify each
vertex with its rank, so that $U_1>U_2>\dots>U_n$ (row and aligned column labels are moved together, which is
harmless since $F_n$, $T$ and the reduced costs are equivariant under simultaneous relabelling of rows and
columns). Precisely, on each of the $n!$ chambers $\{U_{\tau(1)}>\dots>U_{\tau(n)}\}$, $\tau\in S_n$, ranking is the
fixed relabelling by $\tau$, a permutation of coordinates with Jacobian one; it maps roots, trees and off-tree arcs
bijectively to their relabelled versions, commutes with the definitions below and leaves \eqref{eq:chartdensity}
invariant. So the density in ranked labels is $n!$ times the density \eqref{eq:chartdensity} restricted to the chamber
$U_1>\dots>U_n$; this is the step ``the $n!$ chambers contribute equally'' in the proof of
Proposition~\ref{prop:spacings}. For a vertex $v$ define
\[
  k_v=\#\{j:U_j>U_v-D_v\}\qquad\text{(including } j=v\text{)} .
\]
Since $D_v>0$, the set $\{j:a_{vj}>0\}\cup\{v\}=\{j:U_j>U_v-D_v\}$ is exactly the \emph{prefix} $[k_v]$ of ranks,
and $k_v\ge v$. An arc $(v,w)$ with $w\ne v$ is \emph{eligible} if $w\le k_v$, i.e. $a_{vw}>0$. A pair $(o,T)$ is
\emph{eligible} if all arcs of $T$ are eligible; by \eqref{eq:chartdensity}, only eligible pairs occur.

\begin{definition}[Heights]\label{def:height}
For a spanning in-arborescence $T$ with parent map $\parent$, the \emph{height} $\height_T(v)$ is the largest
$h\ge0$ such that $v=\parent^h(u)$ for some vertex $u$ (the length of the longest tree path ending at $v$). We set
$V_{\ge h}(T)=\{v:\height_T(v)\ge h\}$. Heights increase strictly along any tree path toward the root. For a map $f:[n]\to[n]$
and $h\ge0$, $f^h([n])$ is the image of the $h$-th iterate.
\end{definition}

\subsection{Counting eligible trees: the Ferrers identity}

Fix the prefix lengths $(k_v)$ with $v\le k_v\le n$. A map $f:[n]\to[n]$ is \emph{eligible} if $f(v)\le k_v$ for every
$v$; there are $\prod_vk_v$ of them. For a map $f$ let $\cyc(f)$ be its set of cyclic points and
$\phi_f=f|_{[n]\setminus\cyc(f)}$ its \emph{hanging forest}. For an eligible pair $(o,T)$ and a vertex $a$ (the
\emph{mark}) let $\Sp(T,a)$ be the vertex set of the tree path from $a$ to $o$ (the \emph{spine}) and
$\phi_{T,a}=\parent|_{[n]\setminus\Sp}$.

For a nonempty $S\subseteq[n]$ define
\[
  \mathrm{Perm}(S)=\#\{\text{bijections }\pi:S\to S:\ \pi(v)\le k_v\ \forall v\in S\},
\]
\[
  \mathrm{Ham}(S)=\#\{(v_1,\dots,v_m)\text{ ordering of }S:\ v_{t+1}\le k_{v_t}\ \forall t<m\}.
\]

\begin{lemma}\label{lem:ferrers}
$\mathrm{Perm}(S)=\mathrm{Ham}(S)$ for every nonempty $S\subseteq[n]$.
\end{lemma}

\begin{proof}
Write each cycle starting with its minimum, order the cycles by decreasing
minima and concatenate. Each join goes to a smaller label and is permitted.
Conversely cut the path before each successive record low. Closing each block
to its minimum gives a permitted step since $k_v\ge v$. These operations
are inverse, including on singleton blocks. See Remark~\ref{rem:NPS} for
the antecedents of the construction.
\end{proof}

\begin{proposition}[Tree count and forest law]\label{prop:forest}
(a) The number of eligible pairs $(o,T)$ is $n^{-1}\prod_vk_v$.

(b) Let $f$ be a uniformly random eligible map, i.e. $f(v)$ independent and uniform on $[k_v]$, and let $(o,T)$ be
a uniformly random eligible pair with an independent uniform mark $a\in[n]$. Then
$(\cyc(f),\phi_f)\overset{d}{=}(\Sp(T,a),\phi_{T,a})$.

(c) Consequently, for every $h\ge0$, writing $Z_h(f)=|f^h([n])\setminus\cyc(f)|$,
\[
  \bigl(|\Sp(T,a)|,\ |V_{\ge h}(T)\setminus\Sp(T,a)|\bigr)_{h\ge0}\overset d=\bigl(|\cyc(f)|,\ Z_h(f)\bigr)_{h\ge0},
\]
jointly in $h$, and $|V_{\ge h}(T)|\le|\Sp(T,a)|+|V_{\ge h}(T)\setminus\Sp(T,a)|$.
\end{proposition}

\begin{proof}
Fix $S$ and a map $\phi:[n]\setminus S\to[n]$ with $\phi(v)\le k_v$ such that every orbit of $\phi$ enters $S$
(i.e. $\phi$ has no cycle). The eligible maps with $\cyc(f)=S$ and $\phi_f=\phi$ are exactly the maps equal to
$\phi$ off $S$ and to an eligible bijection of $S$ on $S$: $S$ is then invariant and $f|_S$ bijective, so $S$
consists of cyclic points, and points off $S$ are not cyclic since $\phi$ has no cycle. There are
$\mathrm{Perm}(S)$ of them. The triples $(o,T,a)$ with spine $S$ and forest $\phi$ are exactly $\phi$ together
with an admissible ordering $(v_1,\dots,v_m)$ of $S$ used as the tree path $a=v_1\to\dots\to v_m=o$; the union is
an eligible spanning in-arborescence rooted at $o$, and every such triple arises once. There are $\mathrm{Ham}(S)$
of them. By Lemma~\ref{lem:ferrers} the two counts agree for every $(S,\phi)$. Summing over all $(S,\phi)$ gives
$\prod_vk_v=n\cdot\#\{(o,T)\text{ eligible}\}$, which is (a), and the equality of counts for each $(S,\phi)$ is (b).

For (c), we use the convention that, for a map $\phi$ defined on a subset of $[n]$, $\phi^h(u)=v$ means that
$u,\phi(u),\dots,\phi^{h-1}(u)$ lie in the domain of $\phi$ and the $h$-th iterate equals $v$ (with $\phi^0(u)=u$). Let
$v\notin\Sp(T,a)$. No spine vertex has its parent off the spine (the parent of a spine vertex is the
next spine vertex), so all tree-descendants of $v$ are off the spine and are descendants of $v$ under
$\phi_{T,a}$; thus $\height_T(v)\ge h$ iff some $u$ has $\phi_{T,a}^h(u)=v$. Similarly, for a noncyclic point $v$
of $f$, all $f$-preimages of $v$ are noncyclic, and $v\in f^h([n])$ iff some $u$ has $\phi_f^h(u)=v$. Both are the
same functional of the pair (set, forest), so (b) gives the joint identity in law. The inequality is trivial.
\end{proof}

Note that no order of the spine is transferred by Proposition~\ref{prop:forest}; only the set and the forest.
Since $\cyc(f)\subseteq f^h([n])$, we define
\begin{equation}\label{eq:Wh}
  W_h=|f^h([n])|=|\cyc(f)|+Z_h(f),
\end{equation}
so that $|V_{\ge h}(T)|$ is stochastically dominated by $W_h$ given the prefixes, jointly in $h$. Explicitly, given
$f$, choose $(o,T,a)$ uniformly among the $\mathrm{Ham}(\cyc(f))$ triples with spine set $\cyc(f)$ and forest $\phi_f$.
By the proof of Proposition~\ref{prop:forest}(b), for each pair $(S,\phi)$ the numbers of eligible maps and of triples
with that pair are equal, so $(o,T,a)$ is uniform over eligible pairs and marks; and by part~(c),
$|V_{\ge h}(T)|\le|\cyc(f)|+Z_h(f)=W_h$ pointwise, for every $h$.

\subsection{The law of the chart}

\begin{proposition}[Potentials and prefixes]\label{prop:spacings}
(a) Conditionally on $(U,D)$, the pair $(o,T)$ is uniform over eligible pairs, and conditionally on $(o,T,U,D)$ the variables $\xi_e$, $e\notin T$,
are independent $\Exp(1)$, with $R_e=(-a_e)_++\xi_e$, as in Proposition~\ref{prop:chart}.

(b) The marginal law of $U$ (on ranked labels) is: the spacings $S_r=U_r-U_{r+1}$, $1\le r\le n-1$, are
independent with $S_r\sim\Exp(r(n-r)/n)$.

(c) Conditionally on $U$, the $D_v$ are independent, and with
$\rh_v(t)=n^{-1}\sum_{j}[(t+U_j-U_v)_+-(U_j-U_v)_+]$ (the sum includes $j=v$), $\Pr(D_v>t\mid U)=\eu^{-\rh_v(t)}$ for every $t\ge0$. (The formula is not asserted
for $t<0$: for $v>1$ and small negative $t$ one has $\rh_v(t)<0$. Since $D_v>0$, $\Pr(D_v>t\mid U)=1$ for $t<0$.)

(d) For ranks $v\le s<n$, with $A_v(s)=\sum_{r=v}^{s}rS_r/n$,
\[
  \Pr(k_v>s\mid U)=\eu^{-A_v(s)} ,
\]
and $\Pr(k_v>s\mid U)=1$ for $s<v$.
\end{proposition}

\begin{proof}
Change variables from $(d,q_{-o})$ to $(D,U_{-o})$; the determinant is $n^n$ for $d\mapsto D$ and, for $q_{-o}\mapsto
U_{-o}$, the determinant of $nI-J$ in dimension $n-1$ ($J$ the all-ones matrix), which is $n^{n-2}$. The inverse
volume factor $n^{-(2n-2)}$ does not depend on the root, and by the remark on $\lambda_{\mathrm H}$ the measure
does not either. Summing \eqref{eq:chartdensity} over eligible $(o,T)$ (which only affects the indicator product)
and integrating out $\xi$, Proposition~\ref{prop:forest}(a) gives the density of $(U,D)$ with respect to
$\lambda_{\mathrm H}\otimes\mathrm{Leb}$, before ranking,
\[
  \frac{n!}{n^{2n-1}}\cdot\frac{\prod_vk_v}{n}\,\eu^{-\Lambda}
  =\frac{(n-1)!}{n^{n-1}}\,\eu^{-\sum_{i<j}|U_i-U_j|/n}\prod_v\frac{k_v}n\eu^{-\rh_v(D_v)} ,
\]
using $\Lambda=n^{-1}\sum_{i<j}|U_i-U_j|+\sum_v\rh_v(D_v)$, obtained by adding and subtracting
$n^{-1}\sum_{j\ne v}(U_j-U_v)_+$ in row $v$ (the term $j=v$ of $\rh_v$ contributes $D_v/n$). This proves (a), since
the density is constant over eligible pairs. On $[0,\infty)$ the function $\rh_v$ is continuous and piecewise linear, with
$\rh_v(0)=0$ and $\rh_v(\infty)=\infty$; at every $t>0$ other than its finitely many breakpoints
$t\in\{U_v-U_j\}$ it has derivative $k_v(t)/n$, where $k_v(t)=\#\{j:U_j>U_v-t\}\ge1$ for $t>0$ (the index $j=v$
is counted; at $t=0$ the strict inequality gives $k_v(0)=v-1$, which is $0$ for $v=1$). Hence each factor
$(k_v/n)\eu^{-\rh_v(D_v)}=\rh_v'(D_v)\eu^{-\rh_v(D_v)}$, defined for almost every $D_v>0$, is a probability
density on $(0,\infty)$, which proves (c) and
shows that $U$ has density $\frac{(n-1)!}{n^{n-1}}\eu^{-\sum_{i<j}|U_i-U_j|/n}$. On the chamber
$U_1>\dots>U_n$, map the spacings $(S_1,\dots,S_{n-1})$ to $(U_1,\dots,U_{n-1})$ via
$U_r=\sum_{s\ge r}S_s-n^{-1}\sum_ssS_s$. Its matrix is $L-n^{-1}\mathbf 1v^{\top}$ with $L$ upper triangular of
ones and $v=(1,\dots,n-1)$; since $L^{-1}\mathbf 1=e_{n-1}$, its determinant is $1-(n-1)/n=1/n$. Each spacing
$S_r$ is crossed by $r(n-r)$ pairs, so $\sum_{i<j}|U_i-U_j|=\sum_rr(n-r)S_r$. The $n!$ chambers contribute equally,
and the spacing density is $n!\cdot\frac{(n-1)!}{n^{n-1}}\cdot\frac1n\prod_r\eu^{-r(n-r)S_r/n}=\prod_r\frac{r(n-r)}n
\eu^{-r(n-r)S_r/n}$, since $\prod_{r<n}r(n-r)=((n-1)!)^2$. This is (b). For (d), $k_v>s$ iff
$D_v>U_v-U_{s+1}=\sum_{r=v}^sS_r$, and on the interval where $U_v-t$ lies between $U_{r+1}$ and $U_r$ ($r\ge v$) the
slope of $\rh_v$ is $r/n$; hence $\rh_v(U_v-U_{s+1})=A_v(s)$.
\end{proof}

\begin{remark}
The root $o$ is not in general conditionally uniform given $(U,D)$ (it is when all $k_v=n$, since every spanning
in-arborescence is then eligible); only the pair $(o,T)$ is uniform among eligible pairs.
Nothing below uses the conditional law of $o$ alone. The spacings and prefixes
are computed from the chart $(U,D)$. They do not determine it, since the continuous
coordinate $D_v$ can vary without changing $k_v$. From an eligible pair and the
uniform mark $a$ we can recover the auxiliary map $f$ by the explicit bijection of Remark~\ref{rem:NPS},
realizing Proposition~\ref{prop:forest}. Equivalently, sample $f$ first and use the
explicit concatenation to obtain ordered routes before exposing residuals.
The forest identity alone gives the spine set and hanging forest, without its order.
We write $\Pr_U$ and $\E_U$ for conditional probability
and expectation given $U$, and $\Pr_k$, $\E_k$ for the law of the auxiliary map $f$ given the prefixes.
\end{remark}

\begin{remark}[Antecedents of this section]\label{rem:NPS}
\emph{Rooted charts.} Lemmas~\ref{lem:inverse} and~\ref{lem:jacobian} are the exponential-cost counterparts of Mordant's rooted charts
for uniform costs~\cite[Lemma~2.1]{Mordant2026}, which likewise parametrize the costs by a root, a tree, dual
potentials and reduced costs with unit Jacobian.

\emph{Exponential costs.} For exponential costs, Atashbar~\cite[Section~18]{Atashbar2026}, following Mordant's change
of variables, fixes the root at a vertex, uses the shortest-path out-tree (on the transposed array) and obtains
the density of the diagonal and potentials after integrating out the off-tree entries; this is the fixed-root form of
\eqref{eq:chartdensity}, upon transposition. Reversing an out-path from $o$ to $i$ changes its length by $d_o-d_i$, so for the out-distances $u_i$ the in-potentials are $q_i=d_i-u_i-d_o$. The factorization before integration gives the shifted residual law of
Proposition~\ref{prop:chart}. The public notes~\cite{Tharunekam2026} treat rectangular matchings with a grounded
determinant of Ferrers type, independent gaps of the potentials and conditionally independent censored endpoint laws,
and in the square case average over a uniform root; this overlaps with Proposition~\ref{prop:forest}(a) and
Proposition~\ref{prop:spacings}(b),(c). The proofs given here are self-contained, and we claim no priority for the
statements they share.

\emph{Tree count and forest correspondence.} The count in Proposition~\ref{prop:forest}(a) is known in determinantal form: through the directed matrix-tree
theorem it is equivalent to a determinant identity for the Ferrers zero-one matrix $F_{ij}=\one\{j\le k_i\}$; in the proof
of~\cite[Lemma~5.2]{Mordant2026}, for prefixes with $k_i\ge i$, the matrix $\mathrm{diag}(k)-F+\mathbf 1\mathbf
1^{\top}$ is upper triangular with determinant $\prod_ik_i$. The identity of Lemma~\ref{lem:ferrers} is the zero-drop case of the
drop--descent equidistribution of Buhler and Graham~\cite[Section~2,
Fact, pp.~322--323]{BuhlerGraham1994}. On $S$ put $w\prec v$ if
$w>k_v$. This is a strict partial order since $k_v\ge v$ and
$u>k_w\ge w>k_v$ implies $u>k_v$. Forbidden images are drops,
and forbidden consecutive steps are descents. With reverse numerical
order as the linear extension, their cycle ordering is the one below.
A direct bijection that respects the prefixes is the Rényi--Joyal
construction~\cite[Section~2.2]{Heilman2022} used in Lemma~\ref{lem:ferrers}.
Its concatenated path starts at the mark $a$ and ends at the root $o$.
The hanging forest is untouched, so this realizes Proposition~\ref{prop:forest}(b) bijectively. The correspondence is
a prefix-restricted form of the classical correspondence between maps $[n]\to[n]$ and doubly rooted trees on $[n]$
going back to Joyal~\cite{Joyal1981}. What the rest of the paper uses is the restriction to eligible maps and eligible trees
and its use in constructing disjoint paths; we do not claim the unrestricted principle.

\emph{Spacings.} Proposition~\ref{prop:spacings}(b) is a known result in other coordinates. The rest of the paper uses
part (b) itself, for instance in the first-price calculation, together with parts
(a), (c) and (d) and the joint statement. Delete row $o$ and, for each aligned column $i$, let $T_i$ be the minimal cost of a matching of
the remaining $n-1$ rows into the columns other than $i$. For $i=o$ the restriction of the identity is optimal,
since any competitor extended by $o\mapsto o$ is a permutation of $[n]$. For $i\ne o$, relative to that
restriction a feasible matching decomposes into a simple path from $i$ to $o$ in $\vec K_n$, fixed points and
disjoint directed cycles, and its cost minus $T_o$ equals the total $\Delta$-weight of the path and the cycles.
Cycles have positive weight (Lemma~\ref{lem:cycles}) and every simple path from $i$ to $o$ arises, so
$T_i-T_o=\operatorname{dist}(i,o)=-q_i$. The multiset $\{T_i\}$ does not change under the alignment
permutation $\sigma$, and since $o$ is independent of the costs, deleting row $o$ of the unaligned matrix leaves an
$(n-1)\times n$ matrix of independent $\Exp(1)$ entries. For such a matrix Nair, Prabhakar and
Sharma~\cite[Theorem~2.4]{NairPrabhakarSharma2005}, in the case $m=n-1$ (see also~\cite[Theorem~2]{Wastlund2006}),
prove that the increments of the increasingly sorted column-deletion costs are independent exponentials, the $j$-th
with rate $j(n-j)$. Sorting the $T_i$ increasingly sorts the $U_i=n(q_i-\bar q)$ decreasingly, and multiplying the
increments by $n$ gives independent $S_r\sim\Exp(r(n-r)/n)$, which is Proposition~\ref{prop:spacings}(b). A computation of the same kind, with the
same Jacobian factor $1/n$, appears in~\cite[Lemma~3.3]{Mordant2026}, for uniform costs and under a product
reference law that differs from the exact law treated here.
\end{remark}

\subsection{The first change and small penalties}\label{sec:firstintro}

For $s\ge0$ let $\pi_s$ minimize $R(\pi)-s d_n(\pi)$, breaking ties
by a fixed order. Equivalently add $s/n$ to each entry of the optimum
and solve the assignment problem again. Let $A_n(t)$ be the largest
disagreement of an assignment with excess at most $t$, and let the
diameter be the largest normalized Hamming distance between two such
assignments. Define the smallest total penalty at which another assignment ties the original optimum by
\[
 T_n^*=\min_{\pi\ne\sigma} R(\pi)/d_n(\pi).
\]
The per-edge penalty
is $T_n^*/n$. Write $X_n(s)=d_n(\pi_s)$ for the disagreement at penalty $s$.

\begin{theorem}[First change]\label{thm:first}
For every $n\ge2$ and $s\ge0$,
\[
 \Pr(T_n^*>s)=\eu^{-(n-1)s/2}\,
 \E\exp\left\{-\frac1n\sum_{i<j}(s-|U_i-U_j|)_+\right\}.
\]
Here $U_1>\cdots>U_n$ are the ranked potentials of Section~\ref{sec:chart}, whose gaps have rates $j(n-j)/n$. The expectation factor lies between $\exp(-ns^2/8)$ and $1$.
In particular $nT_n^*$ converges in distribution to $\Exp(1/2)$
(rate parameter). For $x>0$, with probability at least
$\exp(-(n-1)x/(2n)-x^2/(8n))$,
$F_n(d)\ge xd/n$ simultaneously for all $0<d\le1$.
\end{theorem}

\label{sec:firstproof}
\begin{proof}[Proof of Theorem~\ref{thm:first}]
Fix a permutation $\tau$. On the event that $\tau$ wins and remains
optimal on raising each of its costs by $s/n$, translate exactly these $n$
coordinates up by $s/n$. The image is precisely the set of matrices on
which $\tau$ wins and its selected entries all exceed $s/n$, up to null
sets. Indeed, lowering those entries back can only improve $\tau$ relative
to its competitors. The Jacobian is one and the product density is multiplied
by $\eu^{-s}$. For each fixed $s$, ties in either test have probability
zero by a finite union of affine hyperplanes. Summing over $\tau$ gives
\[
 \Pr(T_n^*>s)=\eu^s\Pr(\min_i D_i>s)
 =\eu^s\E\exp\left(-\sum_i\rh_i(s)\right)
\]
by Proposition~\ref{prop:spacings}(c). The diagonal contributes $s$ to
the sum. Each unordered pair contributes $(s+(s-|U_i-U_j|)_+)/n$.
This proves the identity.

For $j=i+k$, the gap $U_i-U_j$ is a sum of $k$ independent exponentials
of rates at most $n/4$. Therefore the expected number of ranks below $i$
within distance $v$ is at most $nv/4$. Indeed we can couple the gaps from
$i$ to dominate the successive arrival times of a rate-$n/4$ Poisson process
by using the same unit exponentials. Equivalently one can sum the Erlang
densities over all $k\ge1$, obtaining $n/4$. Integrating over $0\le v\le s$
and summing over $i$ bounds the expected correction in the exponent by
$ns^2/8$. Jensen gives the lower bound. Taking $s=x/n$ proves the limit
and the simultaneous lower estimate, since $F_n(d)\ge dT_n^*$.
\end{proof}

%% file: parts/lower.tex
\section{The lower bound}\label{sec:lower}

\begin{theorem}[All-distance lower bounds]\label{thm:finite}
For every $n\ge2$ and $0<a\le10^{-3}$,
\[
 \Pr\{\text{some }\pi\ne\sigma\text{ has }R(\pi)<a\max\{d_n(\pi)^3,n^{-3/2}\}\}\le 40a.
\]
In particular, with probability at least $0.96$, simultaneously for every $0<d\le1$,
$F_n(d)\ge10^{-3}d^3$. For deterministic $0<b_n\le1$ with $b_n\sqrt n\to\infty$,
for every fixed $0<a<1/81$, the probability that $F_n(d)\ge a d^3$
throughout $[b_n,1]$ tends to one.
For $0<a<1/9$ the same conclusion holds on $[b_n,d_a]$
for some fixed $d_a>0$. In particular, when $d=d(n)\to0$ and
$d\sqrt n\to\infty$,
\[
 \liminf_n\frac{\E F_n(d)}{d^3}\ge\liminf_n\frac{G_n(d)}{d^3}
 \ge\frac1{9}.
\]
Moreover, for every $n\ge2$ and $0<d\le1$,
\[
  \E F_n(d)\ge G_n(d)\ge d^3/34^2 .
\]
\end{theorem}

Section~\ref{sec:finite} proves the theorem.

\subsection{Climbs and jumps}
Fix an eligible pair $(o,T)$ and a permutation $\pi\ne\mathrm{id}$. Let $M(\pi)=\{i:\pi(i)\ne i\}$, so
$|M(\pi)|=n\,d_n(\pi)$. An arc $(i,\pi(i))$ with $i\in M(\pi)$ is a \emph{tree step} if it is an arc of $T$, i.e.
$\pi(i)=\parent(i)$, and a \emph{jump} otherwise. Let $k=k(\pi)$ be the number of jumps.

\begin{lemma}\label{lem:climbs}
(a) $k\ge1$, and $R(\pi)\ge\sum_{e\in J(\pi)}\xi_e$, where $J(\pi)$ is the set of $k$ jump arcs; these are distinct
arcs off $T$.

(b) $M(\pi)$ is the disjoint union of $k$ \emph{climbs}: tree paths $v,\parent(v),\dots,\parent^{\ell-1}(v)$,
$\ell\ge1$, each starting at the head of a jump and ending at the tail of a jump.

(c) For every integer $h\ge1$, $|M(\pi)|\le kh+|V_{\ge h}(T)|$.
\end{lemma}

\begin{proof}
(a) Every nontrivial cycle of $\pi$ is a directed cycle of $\vec K_n$, and $T$ contains no directed cycle, so every
cycle contains a jump. By \eqref{eq:Rpi}, $R(\pi)=\sum_iR_{i,\pi(i)}$; diagonal terms and tree steps contribute zero
and a jump $e$ contributes $R_e=(-a_e)_++\xi_e\ge\xi_e$ (Proposition~\ref{prop:chart}). Distinct rows give distinct
arcs.

(b) Cut each nontrivial cycle of $\pi$ just after each of its jumps. Each piece starts at the head of a jump and is
followed by tree steps until the tail of the next jump, i.e. it is a tree path.

(c) Heights increase strictly along a tree path toward the root, so a climb contains at most $h$ vertices of height less than $h$.
\end{proof}

\begin{lemma}[Counting]\label{lem:count}
Given $(o,T)$, for every integer $k\ge1$ and real $B>0$, the permutations with exactly $k$ jumps and
$|M(\pi)|<2B$ have at most $n^k(2B)^k/k!$ distinct jump sets $J(\pi)$.
\end{lemma}

\begin{proof}
Such a $\pi$ is determined by: the set of the $k$ climb starts ($\le\binom nk\le n^k/k!$ choices); the climb lengths,
listed in increasing order of the starts, which are positive integers with sum $|M(\pi)|\le\lceil2B\rceil-1$ and are
encoded by their strictly increasing partial sums in $[1,\lceil2B\rceil-1]$ ($\le\binom{\lceil2B\rceil-1}k\le(2B)^k/k!$
choices; the climbs and their tops are then determined by $T$); and the bijection sending each climb top to the start
of the next climb ($\le k!$ choices), which determines $J(\pi)$. Codes that do not come from a permutation with
exactly $k$ jumps are simply not used.
\end{proof}

\subsection{A finite-size lower bound via random starts}\label{sec:finite}
The proof counts alternatives with disjoint climbs directly in the random
tree. After prescribing these paths, we contract them and sum the weights
of the remaining trees. A comparison with sampling without replacement
then bounds the cost in probability of having no collision. No height
or image estimate is needed.

\paragraph{Averaging the prefixes.}
Write $z_r=r(n-r)S_r/n$, $1\le r<n$. By Proposition~\ref{prop:spacings} these are independent
unit exponentials. Given $U$ alone, the auxiliary map $f$ has independent rows with transition probabilities
\[
 Q(x,j)=\E\bigl[\one_{\{k_x\ge j\}}/k_x\mid U\bigr].
\]
Put $w_j=\Pr(k_1\ge j\mid U)$, $p_j=Q(j,1)$, $\mu=n^{-1}\sum_j w_j$ and $B=\sum_j p_j$.
The vectors $w,p$ and each row of $Q$ are nonincreasing in the column index, and
\begin{equation}\label{eq:annealed}
    w_j/n\le Q(x,j)\le p_j,\qquad p_j\ge1/n.
\end{equation}
Indeed, the conditional laws of $k_x$ increase stochastically with $x$ by the survival
formula of Proposition~\ref{prop:spacings}(d), which gives the lower bound and the monotonicity of $p$.
If $x\le j$, the law of $k_x$ given $k_x\ge j$ and $U$ is that of $k_j$ given $U$, by division of the
survival probabilities. If $x>j$, use $Q(x,j)=p_x\le p_j$.

Let $\mathcal E=\{\mu\ge2/5,\ B\le3\}$. We claim
\begin{equation}\label{eq:finitegood}
  \Pr(\mathcal E^c)\le 2\eu^{-n/50}.
\end{equation}
In fact $w_j=\exp(-\sum_{r<j}z_r/(n-r))$. By the exponential order-statistic spacing identity,
$w_2,\dots,w_n$ have the joint law of the decreasing order statistics of $n-1$ independent uniforms
on $(0,1)$. Hence $n\mu$ has the law of one plus their sum, and Hoeffding gives
$\Pr(\mu<2/5)\le\eu^{-n/50}$. Also, summation by parts gives
\[
 p_j=\frac1n+\sum_{v=j}^{n-1}\frac{\Pr(k_j\le v\mid U)}{v(v+1)}
 \le\frac1n+\sum_{r=j}^{n-1}\frac{z_r}{n-r}\left(\frac1r-\frac1n\right)
 =\frac1n\left(1+\sum_{r=j}^{n-1}z_r/r\right).
\]
Thus $B\le1+n^{-1}\sum_{r<n}z_r$ and $\Pr(B>3)\le2^{n-1}\eu^{-n}$ by the exponential
moment at $1/2$. This proves \eqref{eq:finitegood}.

\paragraph{Exact moved counts.}
For a fixed ordered list of $k$ positive lengths summing to $m$ (in
vertices), take $k$ independent uniform starting labels with replacement,
independent of the tree. Follow parents for those lengths. Let $V_0$
mean that all paths exist and their $m$ vertices are distinct.
Write $v_{m,k}$ for the maximum probability of $V_0$ over the lists.
The expected number of permutations moving $m$ rows with $k$ jumps
and excess at most $b$ is bounded by
\begin{equation}\label{eq:finitecode}
 v_{m,k}\frac{n^k}{k!}\binom{m-1}{k-1} k!\frac{b^k}{k!}
 \le v_{m,k}\frac{k}{m}\frac{(bnm)^k}{(k!)^2}.
\end{equation}
Indeed, for each ordered length list, the expected number of ordered
starts giving disjoint paths is $n^k\Pr(V_0)$. Each permutation is
represented $k!$ times by ordering its climbs, with lengths carried
along. There are at most $k!$ wirings. The last factor comes from
Lemma~\ref{lem:simplex} for each valid wiring given the full chart and
tree, before averaging. This also proves the bound restricted to any
event depending only on $U$, with $v_{m,k}$ replaced by the maximum
joint probability of that event and $V_0$.

\paragraph{Counting only disjoint paths.}
Put $B_2^*=n\sum_j p_j^2$. For $n\ge70$ we will use
\begin{equation}\label{eq:prefmom}
 \left\|\frac{B_2^*+(B_2^*)^2}{\mu}\right\|_2\le150.
\end{equation}
Indeed by the arithmetic-geometric mean inequality applied to the $w_j$,
$\E\mu^{-4}\le(1-4/n)^{-(n-1)}\le\exp(4n/(n-4))<100$.
The sums $\sum_{r=j}^{n-1}z_r/r$ are distributed jointly as the decreasing
order statistics of $n-1$ independent unit exponentials, with a zero
appended. The bound on $np_j$ following~\eqref{eq:finitegood} therefore
dominates $B_2^*$ by a mean of $n$ independent copies of $V=(1+X)^2$,
where $X$ is unit exponential (replace the zero by an extra sample).
By Jensen this mean has eighth moment at most that of the mean of
64 copies, by taking a uniform subset of 64. For explicit arithmetic,
let $M_{i,j}$ be the $j$th moment of a sum of $i$ copies divided by 64.
Starting with $M_{0,j}=\one_{\{j=0\}}$, the binomial recurrence
\[
 M_{i+1,j}=\sum_{a=0}^j\binom ja M_{i,j-a}64^{-a}
              \sum_{b=0}^{2a}\binom{2a}b b!
\]
gives $M_{64,8}<6^8$. H\"older gives~\eqref{eq:prefmom}, since
$100^{1/4}(6+6^2)<150$.

For $n\ge70$ and $m\ge3$ we claim
\begin{equation}\label{eq:disjoint}
 v_{m,k}\le500\exp(-2m^2/(9n)).
\end{equation}
We give details because the tree rows themselves are dependent.

Given $U$, the probability of a specific eligible rooted tree after averaging
over the prefixes is $n p_o\prod_{i\ne o}Q(i,\parent(i))$, by
Propositions~\ref{prop:forest} and~\ref{prop:spacings}. Fix a distinct
list of labels for our directed paths. Contract each path to its endpoint,
leaving unused labels as singleton components. Write $L$ for the set of
endpoints including singletons, and $C_j$ for component $j\in L$. The
unforced outgoing choices have stochastic matrix
$P_{ij}=\sum_{v\in C_j}Q(i,v)$ on $L$. Given the labels, summing tree
weights gives the product of the forced transitions times
$n\sum_{j\in L}p_j\tau_j$, where $\tau_j$ is the sum of products of
$P$-entries over trees oriented to $j$. Indeed each intercomponent arc
can land anywhere in its target component. The root is necessarily an
endpoint.

Here is a direct bound on the completion factor. Write
$P=\mu\mathbf1\nu^\top+A$ with
$\nu_j=\sum_{v\in C_j}w_v/(n\mu)$, so $A\ge0$ has row sums
$1-\mu$. For a stochastic matrix, the principal cofactor of $I-P$ deleting
$j$ equals $\tau_j$: expand the determinant of the remaining rows as
the probability of no directed cycle outside $j$, by inclusion--exclusion
over disjoint cycles, allowing loops. Equivalently the determinant terms
are partial permutations with sign $(-1)$ per cycle. Since $P$ is positive,
the right nullspace of $I-P$ consists of constants by the maximum principle.
Thus its adjugate is $\mathbf1\tau^\top$ and $\tau^\top P=\tau^\top$.
The rank-one determinant identity gives
\[
 \mu\sum_j\tau_j=\det(I-A)\le1.
\]
The last determinant is again the probability of no cycles, with missing
row mass sent to a cemetery state. This also covers one component.
Since $P_{ij}\le\sum_{v\in C_j}p_v$, stationarity yields
\[
 n\sum_{j\in L}p_j\tau_j
 \le\frac1\mu\left(B_2^*+
 n\sum_{j\in L}\sum_{v\in C_j\setminus\{j\}} p_jp_v\right).
\]

It remains to sum the forced products, including $n^{-k}$ for the starts.
These are the weights of independent walks using fresh $Q$ draws, with
uniform restarts at the specified path boundaries. For the first term use
these draws unchanged. For each cross term, the two marked positions
(endpoint and earlier vertex) are distinct. At each such position, the
ordinary draw probability of label $i$, multiplied by $p_i$, is at most
$p_i^2$. Replace the draw by the distribution proportional to $p_i^2$
and pull out $B_2^*/n$ per marked position. All draws remain nonincreasing
in rank. Only at these two positions can the lower bound $w_i/n$ fail.

\paragraph{Comparison with a shuffled deck.}
Retain $l=m-2$ unmarked draws (omit two arbitrary positions in the
unweighted case), requiring distinctness just among these draws.
Conditional on past retained draws and $U$, the next draw has a
nonincreasing law with masses at least $w_j/n$, by mixing over any
omitted draws. Generate a new process by normalizing this law at each
step on the labels still unused. The probability of distinctness in
the original sequence is the expectation in this process of the product
of the normalizing masses, by multiplying transition probabilities.
For successive generated labels $Y_1,\ldots,Y_l$ this product is at most
\[
 \exp\left(-\frac1n\sum_{i=1}^l(l-i)w_{Y_i}\right).
\]
Couple each rank in the remaining ordered list, by a common uniform
quantile, to a uniform rank in a second deck sampled without replacement.
The former rank is always smaller or equal by monotonicity. For every
initial segment of labels, the first process has taken at least as many
from it at every time. Indeed the only possible loss of this inequality
starts from equal counts, when both decks have equally many remaining
in that segment. Thus every partial sum of weights in the first process
dominates its counterpart in the second, as $w$ is decreasing. Summing
these partial sums shows that the distinctness probability is bounded by
\[
 g_l(U)=\E\left[\exp\left(-\frac1n\sum_{i=1}^l(l-i)w_{J_i}\right)
                         \,\middle|\,U\right],
\]
where the $J_i$ are the first labels of an independent random permutation.

Averaging this last expression is especially simple. A random reshuffling
of the $w_j$ gives independent uniforms except for a random position
occupied by one. Replacing that one by a fresh uniform increases the
exponential. By conditional Jensen and
$\E\exp(-t W)\le\exp(-t/2+t^2/24)$ for a uniform $W$ on $[0,1]$,
\[
 \E g_l(U)^2\le\exp\left(-\frac{l(l-1)}{2n}
    +\frac{l(l-1)(2l-1)}{36n^2}\right)
 \le \exp\left(-\frac{4l(l-1)}{9n}\right).
\]
The uniform bound follows by comparing the series of $\sinh(x)/x$
and $\exp(x^2/6)$ at $x=t/2$, using $(2j+1)!\ge6^j j!$.
There are at most $m$ cross terms, each with prefactor
$n(B_2^*/n)^2/\mu$, so the completion bound summed over labels is at most
$(B_2^*+(B_2^*)^2)g_l(U)/\mu$. Apply Cauchy--Schwarz and
\eqref{eq:prefmom}, using $m^2-l(l-1)\le5n$ and
$150\exp(10/9)<500$, to obtain~\eqref{eq:disjoint}.

\paragraph{Summation and expectation.}
Write $Z_{n,r}$ for the minimum of $R(\pi)/\max\{d_n(\pi)^3,n^{-3/2}\}$
over permutations moving at least $r$ rows. Use the elementary series
estimate $\sum_{k\ge1} kx^{2k}/(k!)^2\le x^2\eu^{2x}$, obtained by
removing one factorial factor $k$ and comparing with a product of
exponential series. Fix $0<a\le10^{-3}$.

For $m<\sqrt n$, use threshold $a n^{-3/2}$ in~\eqref{eq:finitecode}
and the trivial path probability one. The sum over $k$ is then at most
$(a/\sqrt n)\exp(2\sqrt{am/\sqrt n})$. Summing over these $m$ costs
at most $2a$.
For $\sqrt n\le m\le\sqrt{70n}$ a violation requires
$T_n^*<70a/n$, since the price per unit disagreement is then less
than $a(m/n)^2$. Theorem~\ref{thm:first}, whose proof uses only the chart,
bounds this probability by
$(n-1)70a/(2n)+(70a)^2/(8n)\le35a$ for all these $m$ together.

For $m>\sqrt{70n}$ we necessarily have $n>70$. Apply
\eqref{eq:disjoint} in~\eqref{eq:finitecode} with $b=a(m/n)^3$.
With $x=\sqrt a\,m^2/n$, $2/9-2\sqrt a>0.158$.
Thus the remaining contribution is at most
\begin{equation}\label{eq:finitefail}
 500a\sum_{m>\sqrt{70n}}^n\frac{m^3}{n^2}\exp(-0.158 m^2/n)<3a.
\end{equation}
Indeed $x^3\exp(-u x^2)$ decreases above $\sqrt{70}$ for $u=0.158$.
Its integral there plus the boundary term for mesh $1/\sqrt n$,
multiplied by 500, is at most
$500\eu^{-70u}((1+70u)/(2u^2)+70)<3$.
This proves $\Pr(Z_{n,1}<a)\le40a$.
For $r/\sqrt n\to\infty$ only the last range remains. For every
fixed $0<a<1/81$ the same final sum starting at $r$ with exponent
$2/9-2\sqrt a>0$ tends to zero.

Finally $Z=Z_{n,1}>0$ almost surely. Integrating its lower tail gives
$\E Z^{-1/2}\le32+40\int_{32}^\infty x^{-2}\,dx<34$.
For any possibly randomized assignment, H\"older's inequality gives
\[
 \E d_n(\pi)\le\E[R(\pi)^{1/3}Z^{-1/3}]
 \le(\E R(\pi))^{1/3}(\E Z^{-1/2})^{2/3}.
\]
Taking the infimum and using $G_n(d)\le\E F_n(d)$ proves the expected bound of Theorem~\ref{thm:finite}.

\paragraph{A stronger coefficient at shrinking distances.}
We prove the following refinement. For each $0<a<1/9$ there is
$d_a>0$ such that, whenever $b_n\sqrt n\to\infty$, with probability
tending to one
\begin{equation}\label{eq:mesolower}
 F_n(d)\ge a d^3\quad(b_n\le d\le d_a).
\end{equation}
We use the stationary frequencies of the fresh transition chain to sharpen
the cost of avoiding a repeat. The finite bound just proved remains available
without this refinement.

\paragraph{Stationary law and exceptional positions.}
By the prefix identity,
$w_i Q(i,j)=w_{\max(i,j)}p_{\max(i,j)}=w_j Q(j,i)$.
Thus $\pi_j=w_j/(n\mu)$ is stationary. On the event
$\mathcal D_{\rm path}$ of Section~\ref{sec:probes} we have
$\mu\ge.49$ and $B_2^*\le(1+\sqrt{2.1})^2<6$.
Impose also $\max_j |w_j-(1-j/n)|=o(1)$ with a deterministic tolerance
tending to zero slowly enough. The order-statistic representation and
a finite grid show this still has probability tending to one. Consequently
$\max n\pi_j\le3$ and $q_n=n\sum_j\pi_j^2\to4/3$ on this event.

Fix $2\sqrt a<\rho<2/3$. Consider $b_n n\le m\le\delta n$
and $k\le\epsilon m$, with positive $\epsilon,\delta$ chosen below.
Use the preceding completion bound with unchanged starts or at most two
positions replaced by draws proportional to $p_i^2$. Call all $k$ starts
and these replacement positions exceptional. The combined prefactors are
at most $(6+36)/.49$ since at most $n$ cross terms occur. Drop the
distinctness requirement on the exceptional positions. Generate all
positions in order, drawing exceptional ones from their given laws and
ordinary ones by $Q$ from the last actual label, excluding earlier
\emph{ordinary} labels and renormalizing. The probability of distinctness
among ordinary labels is the expectation of the product of retained masses
in this modified process, without conditioning the exceptional draws on success.

\paragraph{Uniform empirical control.}
Let $Y_i$ be the generated labels, $g(i)=n\sum_jQ(i,j)\pi_j$, so $0\le g\le3$
and $\pi g=q_n$. For $f$ equal to $g$ or an initial interval indicator,
$u=\sum_{l\ge0}(Q^lf-\pi f)$ satisfies
$\|u\|_\infty\le 6/.49$ by \eqref{eq:annealed} and $u-Qu=f-\pi f$.
Each ordinary transition changes $Q$ by at most $\sqrt{6\delta}$ in total
variation by Cauchy--Schwarz. Each exceptional transition costs at most one.
For each prefix of length $i$ sum the Poisson equation up to $i-1$, adding and
subtracting the actual conditional expectation of $u(Y_{j+1})$. The error
besides the bounded martingale differences is at most
$3+2\|u\|_\infty(1+k+2+m\sqrt{6\delta})$. For each prescribed $\eta>0$
take $\epsilon,\delta$ small enough. By the bounded-difference martingale
inequality and a union bound over the $n+1$ tests and $i\le m$, except with
probability $\exp(-c_\eta m)$ we then have
\[
 \left|\sum_{l\le i}g(Y_l)-i q_n\right|\le\eta m,\quad
 \left|\sum_{\substack{l\le i\\l\ {\rm ordinary}}}\one_{\{Y_l\le j\}}
                  -i\sum_{v\le j}\pi_v\right|\le\eta m
\]
for all $i,j$. For the second estimate first target $\eta/2$ and then remove
at most $k+2$ terms. The polynomial union factor is absorbed since
$m/\sqrt n\to\infty$. These estimates are uniform bounds for each specified
list, so no simultaneous event over all lists is required.

\paragraph{Accumulated collision probability.}
Before an ordinary position $i+1$, truncate its decreasing row $Q(Y_i,j)$ at
$M/n$. The discarded row mass is at most $6/M$ by its square sum.
Summation by parts against the second discrepancy gives a lower bound on the
probability mass excluded at that step of
\[
 \frac i n g(Y_i)-(18/M+\eta M)\frac m n .
\]
Here the first error uses $\max n\pi_j\le3$. Sum over steps, bounding
the omitted exceptional terms by $3(k+2)m/n$. Partial summation of the first
discrepancy gives a total lower bound
\[
 \left(q_n/2-18/M-\eta M-2\eta-3\epsilon-O(1/m)\right)m^2/n.
\]
Choose $M$ large, then $\eta$ small, then $\epsilon,\delta$ small, so the
parenthesis exceeds $\rho$ for large $n$. Further require
$\rho\delta<c_\eta$. On the good event the product of the retained masses
is at most $\exp(-\rho m^2/n)$, and the exceptional probability is bounded
by the same expression. This proves the required path estimate with an
absolute prefactor for $k\le\epsilon m$.

For $k>\epsilon m$, use $v_{m,k}\le1$ in \eqref{eq:finitecode}. With
$b=a(m/n)^3$ the contribution is at most
$(\eu^2 a\delta^2/\epsilon^2)^k$. Take $\delta$ even smaller so the base
is below $1/2$. The double sum tends to zero since $m\ge b_n n\to\infty$.
For smaller $k$, the series calculation of \eqref{eq:finitefail} now gives
an upper bound on failure on this chart event of a constant times
\[
 \sum_{m\ge b_n n}\frac{m^3}{n^2}\exp\bigl(-(\rho-2\sqrt a)m^2/n\bigr)=o(1).
\]
For $m>\delta n$, the preceding all-distance estimate supplies the lower bound
$10^{-3}\delta^3$ with high probability. Taking
$d_a=\delta\min(1,(10^{-3}/a)^{1/3})$ proves~\eqref{eq:mesolower}.

Let $d=d(n)\to0$ with $d\sqrt n\to\infty$.
For the lower limit of $G_n(d)/d^3$ it suffices to consider subsequences
on which this ratio is bounded. Take assignments of expected disagreement
at least $d$ and expected excess at most $G_n(d)+d^3/n=O(d^3)$. Write $X$ for their disagreement.
For any fixed $0<\lambda<1$, the preceding proof with $b_n=\lambda d$
gives $R\ge aX^3$ simultaneously for $\lambda d\le X\le\delta$
outside an event of probability $o(1)$. Also $\Pr(X>\delta)=o(1)$
by the positive high-probability lower bound at $\delta$ and Markov.
Let $A$ be the union of these two exceptional events. As $Z=Z_{n,1}$
satisfies $\Pr(Z^{-1/2}>v)\le 40/v^2$ for $v\ge32$,
$\E[Z^{-1/2}\one_A]=o(1)$ by truncation. H\"older gives
\[
 \E[X\one_A]\le(\E R)^{1/3}(\E[Z^{-1/2}\one_A])^{2/3}=o(d).
\]
The remaining values $\lambda d\le X\le\delta$ outside $A$ carry
mean at least $(1-\lambda-o(1))d$. Jensen gives the lower bound
$a(1-\lambda-o(1))^3d^3$ for expected excess. Letting $\lambda\downarrow0$
and $a\uparrow1/9$ proves the assertion about expectations.

\subsection{A finite test using overlap penalties}\label{sec:finiteprice}
The lower bound has a useful interpretation for the penalized problem. For $s>0$ define
\[
 P_n(s)=\max_\pi\{s d_n(\pi)-R(\pi)\}.
\]
For each matrix this can be computed by adding $s/n$ to each edge of the original optimum
and solving another assignment problem. The new minimum is $E(\sigma)+s-P_n(s)$.
With $Z=Z_{n,1}$, maximizing $sx-Zx^3$ over $x\ge0$ gives
\[
  P_n(s)\le\frac{2s^{3/2}}{3\sqrt{3Z}},\qquad
  \E P_n(s)\le\frac{2\cdot34}{3\sqrt3}\,s^{3/2}.
\]
For an upper bound on $F_n$ one also needs a witness with enough disagreement.
The following deterministic criterion illustrates the missing information.

\begin{proposition}\label{prop:fourprices}
Fix $0<d\le1$ and $s>0$. If $P_n(4s)-P_n(2s)\ge2sd$, then
\[
 sd-P_n(s)\le F_n(d)\le P_n(8s)-2P_n(4s).
\]
\end{proposition}
\begin{proof}
Every feasible permutation has $R(\pi)\ge sd-P_n(s)$. Take an optimizer at $4s$, of
disagreement $x$ and excess $r$. Evaluating it at $2s$ gives
$2sx\ge P_n(4s)-P_n(2s)$, so $x\ge d$. Evaluating it at $8s$ gives
$P_n(8s)\ge8sx-r=2P_n(4s)+r$. Thus $F_n(d)\le r\le P_n(8s)-2P_n(4s)$.
\end{proof}
At $s=d^2$ this tests the cubic scale with four ordinary assignment solves after determining
$\sigma$. A failed test gives no converse. On every shrinking interval in Theorem~\ref{thm:all-window}
the condition holds simultaneously with probability tending to one.
Indeed apply its price statement with a fixed enlargement of the interval.
The increment divided by $d^3$ tends uniformly in probability to
$(2B/3)(8-2^{3/2})>2$.

\paragraph{An instance-wise test.}
For a finite set of nonnegative prices $s$ including zero, write $x_s,r_s$ for the
disagreement and excess of an optimizer at price $s$. For each integer $m\ge1$
with $m\le n$ and $(m-1)/n<d\le m/n$,
\[
  \max_s\{r_s+s(m/n-x_s)\}\le F_n(d)\le
  \min_{s:\,nx_s\ge m}r_s
\]
with an empty minimum interpreted as infinity. This follows by comparing
each penalized optimum with all feasible permutations, and using each
feasible optimizer as a witness. Checking the lower inequality against a
cubic at the right endpoint and the upper inequality at the left endpoint
certifies an entire interval, clipping the endpoints to the range of interest.

If the entries are perturbed by at most $\delta$ and the original gap exceeds
$2n\delta$, the optimum remains unchanged and the bounds remain valid after
subtracting $2n\delta$ on the left and adding it on the right. Indeed every
fixed excess changes by at most that amount. A sufficient test of the gap
is that the directed graph of off-diagonal arcs of reduced cost at most
$2n\delta$ be acyclic: any alternative of excess at most $2n\delta$
would contain a cycle in this graph.

%% file: parts/upper.tex
\section{Joining paths and the finite upper bound}\label{sec:wiring}

\subsection{The finite-size transition}\label{sec:newwindow}
\begin{theorem}[Finite-size cubic window]\label{thm:finiteupper}
Put $D_n(d)=\max\{d,1/\sqrt n\}$. For every $n\ge2$, with probability at least $0.95$,
\[
  10^{-3} D_n(d)^3 \le F_n(d)\le 2\cdot10^{12} D_n(d)^3
  \qquad\text{simultaneously for }0<d\le1.
\]
For every deterministic $0<b_n\le1$ with $b_n\sqrt n\to\infty$, the probability
that both inequalities hold throughout $[b_n,1]$ tends to one.
For every $n\ge2$ and $0<d\le1$,
\[
   \frac{d^3}{34^2}\le G_n(d)\le\E F_n(d)
   \le2\cdot10^{12}\max\{d,1/\sqrt n\}^3 .
\]
\end{theorem}
For simultaneous order bounds above the same cutoff and the
obstruction at fixed multiples of $\sqrt n$, see also
D'Ambrosio~\cite[Theorem~1 and Proposition~7]{DAmbrosio2026}.
The constants here are deliberately conservative. At $n<40\,960\,000$
or $d\ge1/6400$ the proof of the upper bound uses full disagreement.
The cubic ceiling improves on $7$ only at $d<(3.5\cdot10^{-12})^{1/3}$.
The extended edition gives additional finite bounds and a separate
construction using the number of distinct queried rows.

\subsection{The random assignment problem has bounded optimal cost}

The following domination is a consequence of Atashbar's Gamma-mixture representation~\cite[Section~18,
Proposition~18]{Atashbar2026}, which writes $\mathsf C_m$ as a mixture of $\Gam(2m-1,\Lambda)$ laws with random
rate $\Lambda\ge m$; the domination then follows from Lemma~\ref{lem:gammadom}. To keep the paper self-contained we
derive the mixture from Proposition~\ref{prop:chart}; the argument is the same as Atashbar's.

\begin{proposition}[Radial Gamma domination; Atashbar]\label{prop:radial}
Let $m\ge1$ and let $(E_{ij})_{i,j\in[m]}$ be independent $\Exp(1)$. Then $\mathsf C_m=\min_\tau\sum_iE_{i,\tau(i)}$ is
stochastically dominated by $\Gam(2m-1,1)/m$. In particular $\Pr(\mathsf C_m>3)\le\eu^{-0.18m}$.
\end{proposition}

\begin{proof}
For $m=1$, $\mathsf C_1=E_{11}\sim\Gam(1,1)$. Let $m\ge2$. Apply Section~\ref{sec:chart} with $n$ replaced by $m$
(unscaled coordinates). The optimal cost is $\sum_id_i$, the sum of the aligned diagonal, and is not affected by
the root $o$, which is independent of $E$; so we may work conditionally on $o=1$. By
Proposition~\ref{prop:chart}, after integrating out the residuals and summing over eligible trees rooted at $1$, the
vector $x=(d,q)\in(0,\infty)^m\times\R^{m-1}$ (with $q_1=0$) has a density proportional to
$G(x)\eu^{-\Lambda(x)}$, where $G(x)$ is the number of spanning in-arborescences rooted at $1$ all of whose arcs
satisfy $a_e>0$. Since $a_{ij}=d_i+q_j-q_i$ is linear in $x$, $G$ is invariant under positive scaling, and $\Lambda$ is
homogeneous of degree one. Writing $x_+=x+(-x)_+$ and using $\sum_{i\ne j}(q_j-q_i)=0$,
\[
  \Lambda(d,q)=\sum_id_i+\sum_{i\ne j}(a_{ij})_+=m\sum_id_i+\sum_{i\ne j}(q_i-q_j-d_i)_+\ \ge\ m\sum_id_i .
\]
Use radial coordinates $r=\sum_id_i$ and $\hat x=x/r$, parametrized by $(r,\hat d_1,\dots,\hat d_{m-1},\hat q)$ with
$\hat d_m=1-\sum_{i<m}\hat d_i$. The Jacobian matrix has columns $\hat x$, $r(e_i-e_m)$ and $re_{q_j}$; adding the
first $m-1$ diagonal rows to the $m$-th turns that row into $(1,0,\dots,0)$, so the Jacobian determinant has absolute
value $r^{2m-2}$. Hence the joint density of $(r,\hat x)$ is proportional to
$G(\hat x)\,r^{2m-2}\eu^{-r\Lambda(\hat x)}$, and a regular conditional law of $r$ given $\hat x$ is, for almost
every shape $\hat x$ with $G(\hat x)>0$ (which carries the whole law of $\hat x$), the $\Gam(2m-1,\Lambda(\hat x))$
law, with rate $\Lambda(\hat x)\ge m$. By Lemma~\ref{lem:gammadom} each of these conditional laws, hence their mixture, is dominated by $\Gam(2m-1,1)/m$. The tail bound
is Lemma~\ref{lem:gammatail}. No independence of cost and shape is used.
\end{proof}

\begin{lemma}[Full disagreement]\label{lem:fallback}
For $n\ge2$ let $m=\lfloor n/2\rfloor$. There is a measurable derangement
relative to the optimum with excess $F_n(1)$. This excess is stochastically
dominated by a sum of independent variables
\[
  \frac{G_1+G_2}{m}+
  \one_{\{n\text{ odd}\}}\frac{X}{n-1}
   +\sum_{j=1}^{n-1}\frac{Z_j}{\max(j,n-j)},
  \qquad G_i\sim\Gam(2m-1,1),\quad X,Z_j\sim\Exp(1).
\]
In particular $\|F_n(1)\|_2\le 6\sqrt2<9$ and
$\Pr(F_n(1)>7)\le\eu^{-n/100}$.
\end{lemma}
\begin{proof}
Use ranked, aligned coordinates. On every off-diagonal arc put
$X_{ij}=\xi_{ij}$ off the tree and independent auxiliary unit exponentials
on the tree. The whole array has a fixed independent product law given the
structure, hence is independent of it. By the chart,
\[
   R_{ij}\le X_{ij}+(U_i-U_j)_+/n .
\]
For any permutation moving at most $l$ labels, the number crossing the cut
after rank $j$ from left to right equals the number crossing back.
It is at most $\min(j,n-j,\lfloor l/2\rfloor)$. Thus the sum of all
potential charges is bounded simultaneously by
\begin{equation}\label{eq:cutcharges}
  \sum_{j<n} b_j(l)Z_j,\qquad
  b_j(l)=\frac{\min(j,n-j,\lfloor l/2\rfloor)}{j(n-j)},\qquad
  Z_j=\frac{j(n-j)}n S_j .
\end{equation}
The $Z_j$ are independent unit exponentials by Proposition~\ref{prop:spacings}.
For $l=n$ this is the final term in the display of the lemma.

For even $n$ partition the labels into two equal sets and minimize the
$X$-cost in each direction across the partition. For odd $n$ take a fixed
label $u$ and first send it to the minimizer $v\ne u$ of $X_{uv}$.
Partition the other $2m-1$ labels outside $\{u,v\}$ by rank into sets
$A,B$ of sizes $m-1,m$. Solve from $A\cup\{v\}$ to $B$ and from $B$ to
$A\cup\{u\}$. No diagonal is available, every label has one incoming and
one outgoing edge, and the two square arrays are independent with the same
product law even given the first row inspected. The extra edge costs
$\Exp(n-1)$ in $X$. Proposition~\ref{prop:radial} applied twice proves the
domination. A minimizer for $F_n(1)$, with deterministic tie breaking, costs
no more and does not require auxiliary randomness.

The dominating sum has the form $\sum c_i E_i$ for independent unit
exponentials, with $\max c_i\le3/n$ and
$\sum c_i\le 4-2/m+1/(n-1)+2(n-1)/n\le6$. Minkowski gives the claimed
second moment. For $0<t<1/\max c_i$, the log moment generating function
is at most $t\sum c_i/(1-t\max c_i)$ by $-\log(1-y)\le y/(1-y)$.
Take $t=n/50$ to obtain the stated tail since $(7-6/0.94)/50>1/100$.
\end{proof}

\begin{proposition}[Joining disjoint routes]\label{prop:routes}
Before revealing the independent residuals, choose $m$ disjoint regions. In each region
any designated input must have a tree path to any designated exit of that region, with at
least $\ell\ge2$ vertices, staying inside the region. For each ordered pair of regions, including a repeated one,
suppose there is a block of at least $N$ eligible off-tree nondiagonal arcs from exits of the first
to inputs of the second. Require disjoint arc blocks. Then, conditionally, there is a competitor moving
at least $m\ell$ rows whose excess is dominated by $\mathsf C_m/N$.
\end{proposition}
\begin{proof}
Let $W_{ij}$ be the minimum residual in the block of size $N_{ij}$. The $N_{ij}W_{ij}$ are independent rate-one exponentials.
Evaluate the unscaled block costs on an optimal permutation for these scaled costs.
The minimum unscaled assignment cost is at most $\mathsf C_m/N$ under this coupling.
Use one minimizing arc per selected block. Every region receives exactly one incoming and one
outgoing endpoint. Send the internal path along the tree from the input to the exit, then
use the selected arc at the exit. This is a permutation of all path vertices, also for a block
returning to its own region. Fix all other vertices. Only the selected jumps contribute to excess.
\end{proof}
\subsection{Sampling paths and measuring their supply}\label{sec:probes}

We now prove the estimates needed for Theorem~\ref{thm:finiteupper}. This construction
uses the chart, the map correspondence and the radial bound, bypassing the image estimate.
We sample disjoint paths, then probe them from new starts. Hitting many distinct paths
implies that many have large sets of possible incoming endpoints. The probes are used
only to establish supply. All sets for wiring will be chosen before exposing any residuals.

\paragraph{The chart event.}
Use $Q,w,p,B,\mu$ of Section~\ref{sec:finite} conditional on $U$ alone.
Let $N=\lfloor n/3\rfloor$, $b_0=1+4\log n$ and $n_0=64^2\cdot10^4=40\,960\,000$.
For $n\ge n_0$ let $\mathcal D_{\rm path}$ require
\[
 w_j\ge 1-(j-1)/n-0.01\quad(j\in[n]),\qquad
 np_1\le b_0,\qquad n^{-1}\sum_j(np_j-1)^2\le 2.1.
\]
Then
\begin{equation}\label{eq:pathchart}
  \Pr(\mathcal D_{\rm path}^c)\le 4/n^3.
\end{equation}
Indeed the uniform order statistics following~\eqref{eq:finitegood}
give the first condition except with probability at most
$n\exp(-n/6000)$, by Hoeffding on the count exceeding each positive
threshold (for $j\ge2$ its mean exceeds $j-2$ by at least $0.0099n$).
The scores $np_j-1$ are bounded by the decreasing order statistics
of $n-1$ independent unit exponentials $X_i$ and one zero as in
\eqref{eq:prefmom}. The maximum exceeds $4\log n$ with probability
at most $n^{-3}$. Truncate each $X_i^2$ at $16\log^2 n$. The truncated
variables have mean at most two and second moment at most 24.
Bernstein bounds the probability that their sum exceeds $2.1n$ by
\[
 \exp\left(-\frac{0.01n}{48+(3.2/3)\log^2 n}\right)\le n^{-3}.
\]
Both exponential estimates follow at $n_0$ using $\log n_0<18$,
and $n/(\log n)^j$ is increasing here for $j\le3$.

On this event $\mu\ge0.49$, $B\le1+\sqrt{2.1}<3$,
$n\sum p_j^2\le(1+\sqrt{2.1})^2<6$, and
$w_{\lceil n/3\rceil}\ge0.65$. For a fresh draw from any row $q$ of
$Q$ or the uniform law, the mean of the score $p_j$ is at most $4/n$.
Indeed $nq_j\le np_j$ gives $n^{-1}\sum(nq_j-1)^2\le 2.1+1$ by
separating positive and negative parts. Hence $n\sum q_j^2\le4.1$,
and $\sum q_j np_j\le1+\sqrt{4.1\cdot2.1}<4$.
The same mean is at most $4.1/n$ for a uniform draw from a subset
of at least $0.23n$ labels, using $1+\sqrt{2.1/0.23}<4.1$.

\begin{lemma}[One sampled scale]\label{lem:sampled}
Let $h\ge64$ be a multiple of 16 with $L=n/h^2\ge10^4$.
Given $U$ in $\mathcal D_{\rm path}$, except with probability at most $4\eu^{-0.09\sqrt L}$,
\[
  F_n(1/(100h))\le K/h^3,\qquad K=3\cdot24\cdot9000.
\]
\end{lemma}
\begin{proof}
We use the following elementary conventions for adapted trials. If observations are
in $[0,b]$ and their successive conditional means sum to at most $A$, the upper tail
at $x$ is bounded for $t>0$ by
\begin{equation}\label{eq:pathmgf}
  \exp\{((\eu^t-1)A-tx)/b\}.
\end{equation}
Indeed, bound $\eu^{t y/b}$ by its chord and multiply the conditional moment bounds
after compensating at each step by $\exp(- (\eu^t-1)\E[y\mid\text{past}]/b)$.
For indicators with conditional success probability at least $p$ for $r$ trials,
the lower tail at $x<rp$ is at most $\exp(-(rp-x)^2/(2rp))$, by the same argument
with negative exponent and $\eu^{-t}\le1-t+t^2/2$. We also use the additive
Hoeffding bound $\exp(-2(rp-x)^2/r)$ by conditional Hoeffding's lemma.
Whenever the relevant hypothesis is enforced only up to a stopping time, pad
with successes for a lower tail and zeros for an upper tail. The bounds then
control failure before stopping, without conditioning on future success.

We also use a simultaneous version of~\eqref{eq:pathmgf} for
successive scores. If they have conditional means at most $a/n$ and
range $[0,b_0/n]$, the probability that their sum ever exceeds
$c i/n+0.04/h$ at any prefix length $i$
is at most $\exp(-0.008n/(hb_0))$
for $(a,c)=(4,4.5)$ or $(8.1,9.2)$. Indeed stop the compensated
product at the first crossing, with $t=0.2$, using
$(\eu^t-1)a\le tc$. The product stopped by any fixed horizon has
expectation at most one by successive conditioning. We use
\begin{equation}\label{eq:pathscore}
 \exp(-0.008 Lh/b_0)\le\exp(-0.7\sqrt L)
\end{equation}
throughout, since $h\sqrt L/b_0=\sqrt n/(1+4\log n)\ge 87.5$
for $n\ge n_0$.

\emph{Step 1.} Make $A_0=\lfloor0.4L\rfloor$ attempts. Start each at
an independent uniform vertex and follow $f$ to obtain $h$ vertices
indexed $0,\dots,h-1$. Stop an attempt on any repeat, including a
vertex seen in an earlier attempt. Freeze every visited label,
including visits in failed attempts, in a set $D_0$. Reveal each row's
prefix length and image together on first query. Given $U$, unqueried
rows retain their independent laws. After $i$ attempts the sum of
scores over frozen labels is at most $(4.5 i/L+0.04)/h$ outside the
failure in~\eqref{eq:pathscore}, by padding each attempt to $h$ draws
with zero scores.

Keep a completed path if its first $3h/8$ vertices (its targets) have
total $w$ at least $0.115h$, and if at least $h/24$ vertices at indices
$3h/4,\ldots,15h/16-1$ have $k_x\ge\lceil n/3\rceil$ (its exits).
At attempt $i+1$, before the frozen score cutoff fails, the conditional
success probability is at least
\[
 \exp(-1.04(4.5 i/L+0.04))-0.021 .
\]
To see this, simulate a fresh walk resampling rows even at repeats,
agreeing until the first repeat. Each draw avoids earlier attempts
with probability at least $1-z/h$, $z=4.5i/L+0.04\le1.84$.
Thus avoidance throughout has probability at least
$(1-z/h)^h\ge\exp(-1.04z)$ by $-\log(1-x)\le x/(1-x)$.
Within-attempt repeats cost at most $2h^2/n=2/L$, by summing the
expected previous scores over the draws.

Before conditioning on avoidance, each label in this fresh walk has
a nonincreasing conditional distribution, so its weight stochastically
dominates a uniform variable on $[0,1]$ minus $0.01$, by the chart
event and the uniform rank coupling. Its negative exponential moment
at $t\ge0$ is at most $\exp(-0.49t+t^2/24)$ by the calculation in
Section~\ref{sec:finite}. Each fresh prefix is large enough with
conditional probability at least $0.65$. For the first estimate
reveal a transition jointly with its prefix, and for the second reveal
the prefix before the image. Successive conditioning and optimization
of the exponential bounds give total failure at most
\[
 2/L+\eu^{-6(0.49-0.115\cdot8/3)^2\,3h/8}
 +\eu^{-2(0.65-2/9)^2\,3h/16}<0.021 .
\]
The sum of the lower probabilities divided by $L$ is at least
$\int_0^{0.3999}\exp(-1.04(4.5x+0.04))\,dx-0.4\cdot0.021>0.164$.
Using conditional Hoeffding with these deterministic lower probabilities
and padding after a cutoff failure, shortage of
$m_0=\lfloor0.14 L\rfloor$ kept paths before cutoff failure costs
at most $\exp(-0.002L)$. Use the first $m_0$ kept paths.

\emph{Step 2.} The basin of a kept path consists of all starts in
$[N]\setminus D_0$ whose first visit to $D_0$ hits its targets.
These disjoint basins are defined by the full map, which has not yet
been revealed. Expose $T_0=\lfloor6n/h\rfloor$ additional rows outside
$D_0$. Launch a probe at a uniform unused label in $[N]\setminus D_0$.
Follow $f$ until reaching $D_0$ or a label already used as a probe row,
then launch again. Stop at the prescribed number of queries.
At least $0.23n$ labels are available at each launch since
$|D_0|+T_0\le6.4n/h$.

Take the history just after selecting a query label but before
drawing its image. The next query label is its image if fresh and a
new launch otherwise. Its expected score given this history is at most
$(4+4.1)/n$ by bounding the two contributions separately. The first
launch obeys this bound too. Thus the score of the first $i$ queried
labels is at most $9.2i/n+0.04/h$ simultaneously except for the second
failure in~\eqref{eq:pathscore}. Until either cutoff fails, the conditional
chance that query $i$ ends its probe is at most $1.88/h+9.2i/n$.
These bounds sum to at most $180L$, since
$1.88\cdot6+9.2\cdot18+27.6/(Lh)<180$.
Consequently more than $R_0=\lceil200L\rceil$ launches before failure
costs at most $\exp(-L)$ by~\eqref{eq:pathmgf} at $t=0.1$,
counting ends of probes.

Condition on a successful first step with its frozen score bound.
For any subset of $j$ kept paths the probability that all are missed
at their targets is at most
$(1-0.115jh/n)^{T_0}\le p^j$, where $p=\exp(-0.115\cdot5.99)<0.503$.
Indeed each queried row is fresh and~\eqref{eq:annealed} applies.
Thus the positive exponential moment of the number missed is at most
that of $\mathrm{Bin}(m_0,p)$, by expanding the product of one plus
$(\eu^t-1)$ times each miss indicator. Hoeffding shows that fewer
than $0.44m_0$ distinct hits costs at most $\exp(-0.0009L)$, since
$m_0\ge0.1399L$. Each hit certifies that the launch lies in that basin.

Now condition instead on the entire map and first step. A basin is
small if it contains fewer than $h^2/9000$ labels. At each launch the
chance of starting in any small basin is at most $5m_0h^2/(9000n)$,
even with adaptive exclusions. This uses the independent randomness
of the launch. By~\eqref{eq:pathmgf} at $t=0.35$, among the first
$R_0\le201L$ launches (padded by zeros), the chance of at least
$0.16m_0$ such starts is at most $\exp(-0.0012L)$. This remains true
after averaging out the map. Combining the two conditionings by a
union bound gives at least $0.28m_0$ distinct paths with nonsmall
basins outside the listed failures.

\emph{Step 3.} Couple the map to the tree using the explicit cycle concatenation
in Remark~\ref{rem:NPS}, conditionally on all prefixes.
One outgoing arc per cycle is cut or changed. Delete a path if any outgoing arc
at indices $0,\ldots,15h/16-1$ changes, or if a changed arc occurs on the route
from any of its basin starts up to first hitting $D_0$. A changed arc in the
first case lies on a cycle of length at least $h/16$, since the rest of the
sampled path stays on this cycle and has distinct vertices. In the second
case the cycle reaches a target and then follows the rest of its path, again
giving length at least $h/16$. Each changed arc can affect at most one path
of the first kind by disjointness and at most one of the second kind because
its forward orbit has a unique first frozen label if it reaches one.
The two cases are exclusive for each changed arc: its tail is in
$D_0$ in the first case and outside $D_0$ in the second (stop before
querying the first frozen label). Thus each cut deletes at most one path.

For clarity, consider an ordered list of $q$ cycle lengths with sum $s$.
The weight for the closing arc to starting label $j$ is at most $p_j$.
Thus the sum over distinct labels for these cycles (each written from a
chosen first vertex) is at most $B^q$ times the probability of no repeat
for fresh walks started with law $p/B$ and continued with transitions $Q$.
Every draw is nonincreasing in rank with mass at least $w_j/(3n)$ at $j$.
The shuffled-deck comparison of Section~\ref{sec:finite}, now with all
$s$ draws, bounds the probability by
$\E_J\exp(-\sum_i(s-i)w_{J_i}/(3n))$ at fixed $U$.
For completeness this expectation is at most the product of its
single-factor means. Indeed, given the first sampled weight, the
conditional expected product for the remaining draws increases in that
weight, by coupling the two remaining decks in sorted order. Its covariance
with the decreasing first factor is nonpositive. The remaining draws
marginally form a uniform sample, so induction proves the inequality.
Hoeffding's lemma and $\mu\ge 2/5$ therefore bound the probability by
\[
 \exp\left(-\frac{s(s-1)}{15n}
   +\frac{s(s-1)(2s-1)}{432n^2}\right)
 \le 1.01\exp(-s^2/(34n)).
\]
For the last step use $s\le n$ and $s\ge2$, with $s=1$ immediate
since $n\ge64^2\cdot10^4$.

For $q=\lceil 0.011L\rceil$ the conditional probability given $U$ of at least
$q$ such long cycles is at most
\[
 \frac{1.01}{q!}\left(3\sum_{j\ge h/16}\frac{\eu^{-j^2/(34n)}}j\right)^q
 \le 1.01\left(\frac{3\eu(2+\log(16\sqrt{34L}))}{q}\right)^q
 \le 1.01(0.84)^q.
\]
Indeed bound the expected number of unordered collections of $q$ long cycles
by summing over ordered lengths $j_i$, dividing by $q!\prod_i j_i$
for the ordering and starting positions, and using $B\le3$ and
$(\sum j_i)^2\ge\sum j_i^2$. For the sum use the first term
and the integral of the decreasing summand, splitting at $\sqrt{34n}$.
The tail integral is at most $\int_1^\infty u\eu^{-u^2}\,du<1$.
The final inequality uses $q\ge 0.011L$ and monotonicity of
$(2+\log(16\sqrt{34L}))/L$ for $L\ge10^4$. This estimate is unconditional
on the two sampling steps. Off its failure event fewer than $0.011L$ paths
are deleted, leaving at least $(0.28\cdot0.1399-0.011)L>L/36$
paths with nonsmall basins.

\emph{Step 4.} Select $m=\lceil L/36\rceil$ surviving paths by a fixed rule.
For each use its exits as outgoing labels and its basin as incoming labels.
Every route from a basin to an exit first enters $D_0$ at a target and then
follows the corresponding path, moving at least $3h/8$ vertices. Routes for
different paths cannot meet outside $D_0$ since a common vertex would have
the same first frozen image. Inside $D_0$ the path segments are disjoint.
Each exit has its tree parent inside $D_0$, whereas every basin is outside,
so every exit-to-basin arc is off-diagonal and off-tree. Every such arc
is eligible by the prefix and rank conditions.

The construction has the correct joint law: sample $U,D$, then the independent
prefix map and its auxiliary starts, construct the tree and mark by the
bijection, and finally draw residuals independently given the chart and tree.
The preceding exposures without $D$ fixed are just deferred sampling of
these same independent row pairs given $U$. No path selection uses residuals.
Thus the $m^2$ disjoint blocks have independent exponential minima with rates
at least $(h/24)(h^2/9000)$. Apply the assignment comparison and path wiring
of Proposition~\ref{prop:routes}, using the route properties just proved.
Except with probability $\eu^{-0.18m}$, the excess is at most $K/h^3$ and the
disagreement is at least $3mh/(8n)\ge1/(100h)$.

The sum of the eight failure bounds is at most $4\exp(-0.09\sqrt L)$.
Indeed the missed-path term is at most $\exp(-0.0009L)$.
The remaining seven terms are each at most $1.01\exp(-0.12\sqrt L)$
for $L\ge10^4$, since $0.84\le\eu^{-0.17}$.
\end{proof}

\subsection{A uniform finite-size upper bound}\label{sec:finup}
\begin{proof}[Proof of Theorem~\ref{thm:finiteupper}]
Write $d_h=1/(100h)$, $D=\max(d,1/\sqrt n)$ and $C=2\cdot10^{12}$.
Lemma~\ref{lem:fallback} gives $F_n(d)\le F_n(1)$ for all
$0<d\le1$, with mean at most 6, second moment at most 72 and tail
$\Pr(F_n(1)>7)\le\eu^{-n/100}$. We use this cycle estimate as the
coarsest scale.

If $n<n_0$ or $D\ge d_{64}$ then $CD^3\ge C/6400^3>7$.
This covers expectation by the mean bound. For $n\ge1000$ use
the derangement tail at 7. For $n<1000$ use the second moment at
$C/1000^{3/2}$. Both failure probabilities are below $0.001$.

Use the grid starting with $h=64$ and repeatedly replacing $h$ by
$16\lfloor 5h/64\rfloor$. Each ratio lies in $[8/7,5/4]$ since
$\lfloor k/4\rfloor/k\ge1/7$ for integers $k\ge4$.
For $D<d_{64}$ take the largest grid member $h$ with $D\le d_h$.
Then $D\le d_h<5D/4$ and $\sqrt n/h\ge100D\sqrt n\ge100$.
Success at this scale implies
\[
 F_n(d)\le F_n(d_h)\le K/h^3\le K\cdot125^3 D^3<1.27\cdot10^{12}D^3 .
\]
For simultaneous control, union over grid members with $\sqrt n/h\ge100$.
The sum of the conditional errors in Lemma~\ref{lem:sampled} is at most
$4\sum_{j\ge0}\exp(-9(8/7)^j)\le4\eu^{-9}/(1-\eu^{-9/7})<0.001$.
Adding~\eqref{eq:pathchart} and the derangement tail gives less
than $0.003$. Together with the $0.04$ from Theorem~\ref{thm:finite}
this proves the simultaneous assertion. For $d\ge b_n$ with
$b_n\sqrt n\to\infty$, only scales with $\sqrt n/h\ge100 b_n\sqrt n$
are needed eventually. The same geometric bound tends to zero, and the
lower bound follows from Theorem~\ref{thm:finite}.

For expectation, take $D<d_{64}$ and try the grid backwards from $h$
to 64 on $\mathcal D_{\rm path}$. Reaching a coarser scale requires
failure at the preceding scale. We may take success to mean the cost
inequality itself. Thus the contribution from the first success is at most
\[
 \frac K{h^3}\left(1+4\sum_{j\ge0} (5/4)^{3(j+1)}
       \exp(-9(8/7)^j)\right)<1.01\frac K{h^3}
\]
since the series ratio is at most $(5/4)^3\exp(-9/7)<0.55$.
The contribution from $\mathcal D_{\rm path}^c$ or failure through
scale 64 is at most
\[
  11\left(4/n^3+4\eu^{-0.09\sqrt n/64}\right)^{1/2}
  \le 7\cdot10^{10}n^{-3/2}
\]
by Cauchy--Schwarz with $F_n(1)$. For the last inequality put
$x=\sqrt n/64\ge100$ and use that $x^3\eu^{-0.045 x}$ decreases there.
Since $n^{-3/2}\le D^3$, the claimed bound follows. There is no independence
assumption between scales or between $F_n(1)$ and a failure event.
\end{proof}

\subsection{Changing only on cheap instances}\label{sec:rare}
\begin{theorem}[Two expectation constraints]\label{thm:twoforms}
For every $n\ge2$ and $0<d\le1$, writing $D=D_n(d)$,
\begin{align*}
  9\cdot 10^{-4}D^3 &\le \E F_n(d)\le 2\cdot10^{12}D^3,\\
  \frac{d^2 D}{34^2}&\le G_n(d)\le 2\cdot10^{13}d^2D .
\end{align*}
More precisely, $G_n(d)\ge d^2/(50\sqrt n)$ when $d\sqrt n\le1$,
and $G_n(d)\le 5d^2/\sqrt n$ when $d\sqrt n\le1/10$.
\end{theorem}
Thus the two expectations have different orders if $d\sqrt n\to0$.
A pointwise change always costs at least the gap to the second assignment.
An expected constraint allows changes to be concentrated on rare cheap instances.
Section~\ref{sec:rare} gives the proof. Allowing independent
randomization in $G_n$ leaves its value unchanged. For $0<d<1$ an
optimizer at a suitable deterministic penalty attains the infimum
(Section~\ref{sec:responses}), and at $d=1$ full disagreement is
necessary almost surely.

\begin{proof}[Proof of Theorem~\ref{thm:twoforms}]
The assertions for $\E F_n$ follow immediately from Theorem~\ref{thm:finiteupper}
and nonnegativity. Put $Z=Z_{n,1}$ as in Section~\ref{sec:finite}.
For $0<u=ns\le 1/20$ let $p=\Pr(T_n^*\le s)$. By
Theorem~\ref{thm:first}, $p\le u/2$. The penalized saving $P_n(s)$
is zero unless the first change has occurred. Integrating the joint
tail by Theorem~\ref{thm:finite} gives
\[
 \E[Z^{-1/2}\one_{\{T_n^*\le s\}}]\le32p+
 \int_{32}^\infty\min(p,40/v^2)\,dv
 \le32p+2\sqrt{40p}\le 13\sqrt u.
\]
The integral from zero splits at $\sqrt{40/p}$. Section~\ref{sec:finiteprice}
now gives $\E P_n(s)\le 26s^2\sqrt n/(3\sqrt3)<6s^2\sqrt n$.
Every assignment with expected disagreement at least $d$ has expected
excess at least $sd-\E P_n(s)$. Taking $s=d/(20\sqrt n)$ when $d\sqrt n\le1$ will
give a coefficient $1/20-6/400$ in units of $d^2/\sqrt n$.
This is greater than $1/50$. For $d\sqrt n>1$ use
Theorem~\ref{thm:finite}.

For the upper estimate the key is to exclude a first change made up
of too few rows. We show that for $0<u\le1$,
\begin{equation}\label{eq:rare}
 \E X_n(u/n)\ge u/(10\sqrt n).
\end{equation}
The probability of a change is at least
$1-\exp(-(n-1)u/(2n))$ by Theorem~\ref{thm:first} (ties have probability zero).
For $n\le15$ this is at least $0.22u$ by concavity, and at least two
rows change. For $16\le n\le25$ use $0.37u$ and again two rows.
Both give~\eqref{eq:rare}.

Suppose $n\ge26$, when the change probability is at least $0.381u$.
At price $u/n$ a winning competitor moving $m$ rows costs in excess at
most $um/n^2$. In~\eqref{eq:finitecode} take the path probability one
and take the series variable to be $y=um^2/n$.
The sum $\sum_{k\ge1}k y^k/(k!)^2\le y\eu^{y/2}$ since
$(j+1)!\ge2^j$. Hence for $b=0.4\sqrt n\ge2$ the probability of any
such competitor moving fewer than $b$ rows is at most
\[
 \frac{u\eu^{0.08}}n\sum_{1\le m<b}m
 \le 0.12\eu^{0.08}u<0.131u,
\]
using $b(b+1)/2\le3b^2/4$. Thus with probability at least $u/4$
the optimizer moves at least $0.4\sqrt n$ rows, proving~\eqref{eq:rare}.

The function $q(s)=\E X_n(s)$ is continuous by almost sure uniqueness
at each fixed price and bounded convergence. Also $\E P_n(s)=\int_0^s q(v)\,dv$
by integrating the slopes of the piecewise linear maximum. For
$t=d\sqrt n\le1/10$, choose $s\le1/n$ with $q(s)=d$, by
\eqref{eq:rare} and $q(0)=0$. The price optimizer is feasible, so
\[
 G_n(d)\le sd-\E P_n(s)\le sd-s^2\sqrt n/20\le 5d^2/\sqrt n .
\]
For $1/10<t<1$ instead choose a minimizer for $F_n(1/\sqrt n)$
with independent probability $t$, and the optimum otherwise.
Theorem~\ref{thm:finiteupper} bounds expected excess by
$2\cdot10^{12}d^2/(t\sqrt n)$. For $t\ge1$ use
$G_n(d)\le\E F_n(d)\le2\cdot10^{12}d^3$. These bounds imply the stated constant.
\end{proof}

\subsection{Why high probability stops at the square-root scale}\label{sec:sharp}
\begin{proposition}[Sharp window for fixed comparison constants]\label{prop:sharp}
For a deterministic sequence $0<b_n\le1$, there exist fixed $0<c<C<\infty$ with
\[
  \Pr\{c d^3\le F_n(d)\le C d^3\text{ for all }d\in[b_n,1]\}\longrightarrow1
\]
if and only if $nb_n^2\to\infty$. Necessity holds even for the upper inequality alone.
\end{proposition}
The obstruction is the upper tail of the gap to the second assignment
(Section~\ref{sec:sharp}). It concerns probability tending to one.
The fixed-confidence estimate in Theorem~\ref{thm:finiteupper} has a different quantifier.

\begin{proof}[Proof of Proposition~\ref{prop:sharp}]
Write $\Delta_n=\min_{\pi\ne\sigma}R(\pi)$. We show that for every fixed $A>0$,
\begin{equation}\label{eq:gaplarge}
   \liminf_{n\to\infty}\Pr(\Delta_n>A n^{-3/2})>0 .
\end{equation}
Take $t=A n^{-3/2}$. Given the full structure $(U,D,o,T)$, let
$p_\pi$ denote the conditional probability of $R(\pi)\le t$ in aligned labels,
for each nonidentity permutation, and put $S=\sum_{\pi\ne\mathrm{id}}p_\pi$.
The counting leading to \eqref{eq:finitecode} bounds an expected count,
since it sums probabilities over all valid codes. With threshold $t$,
the series variable is $tnm$.
Equations~\eqref{eq:finitecode} and~\eqref{eq:disjoint} and the series
estimate of Section~\ref{sec:finite} give for $n\ge70$
\[
 \E S\le 500 A\sum_{m=1}^n \frac{1}{\sqrt n}
 \exp\left(-2x_m^2/9+2\sqrt{Ax_m}\right)\le B_A,
 \qquad x_m=m/\sqrt n .
\]
For $m\le2$ the path bound is trivially true since its right side exceeds one.
Here $B_A<\infty$ depends only on $A$, since the integrand is bounded
on compact intervals and eventually dominated by $\exp(-x^2/480)$.

Given the full structure, the events $R(\pi)>t$ are increasing in the
independent residuals. They are positively associated by the product-measure
inequality of Harris: in one coordinate the covariance of increasing
functions is half the expected product of their differences at independent
copies, and induction by conditioning proves the general inequality.
Apply it successively to intersections. Since each nonidentity permutation
uses a jump, $p_\pi\le 1-\eu^{-t}\le1/2$ for all sufficiently large $n$.
Thus
\[
 \Pr(\Delta_n>t\mid U,D,o,T)\ge\prod_\pi(1-p_\pi)\ge \eu^{-2S}.
\]
Jensen's inequality gives at least $\eu^{-2B_A}$ after averaging,
proving \eqref{eq:gaplarge}.

If $b_n\sqrt n$ does not tend to infinity, there is an infinite subsequence
on which $b_n\le B/\sqrt n$ for some fixed $B>0$. For any fixed $C>0$ take
$A=CB^3$. On the event in \eqref{eq:gaplarge}, $F_n(b_n)\ge\Delta_n>C b_n^3$.
The upper bound alone therefore fails with probability bounded away from
zero along that subsequence. Sufficiency is Theorem~\ref{thm:finiteupper}.
\end{proof}

%% file: parts/response.tex
\section{Response to a price and transfer to other laws}
\begin{theorem}[Small budgets and penalties]\label{thm:smallregime}
For all $s,t>0$,
\[
 \E A_n(t)\asymp\min(1,t^{1/3},nt),\qquad
 \E X_n(s)\asymp\min(1,\sqrt s,s\sqrt n).
\]
The radius estimate also holds for the expected diameter. With $a_{2,n}$
given by the tree statistic in~\eqref{eq:intensities}, bounded above and
away from zero by absolute constants, we have the uniform expansions
\begin{align*}
 \E A_n(t)&=\tfrac{n-1}{2}t\bigl(1+O(n^{3/2}t)\bigr),&
   &n^{3/2}t\to0,\\
 \E X_n(s)&=a_{2,n}\sqrt n\,s\bigl(1+O(ns)\bigr),&
   &ns\to0,\\
 G_n(d)&=\frac{d^2}{2a_{2,n}\sqrt n}\bigl(1+O(d\sqrt n)\bigr),&
   &d\sqrt n\to0 .
\end{align*}
For $0<s_n,t_n\le1$, comparisons $X_n(s)\asymp\sqrt s$ and
$R(\pi_s)\asymp s^{3/2}$ hold simultaneously throughout $[s_n,1]$
for every optimizer with probability tending to one exactly when
$ns_n\to\infty$. The analogous statement for $A_n(t)\asymp t^{1/3}$
throughout $[t_n,1]$ holds exactly when $n^{3/2}t_n\to\infty$.
All comparison constants can be taken absolute.
\end{theorem}
The proof uses the first-change law of Section~\ref{sec:firstproof} and is completed in Section~\ref{sec:responses}.
The quadratic expansion for $G_n$ is below the transition. Its coefficient
is distinct from the limiting cubic coefficient.
The extended edition also gives the joint first-switch limit.
If $M_n$ is the number of changed rows of the first tying competitor,
then $(nT_n^*,M_n/\sqrt n)$ converges to a pair of independent variables
with respective survival functions $e^{-x/2}$ and $e^{-2x^2/3}$ for $x\ge0$.
In particular $a_{2,n}\to\sqrt{3\pi/2}/4$.
See Appendix M of the extended edition for the statement and proof.

\subsection{The contribution from one jump}\label{sec:intensity}
Let $\mathcal J$ contain all arcs from a strict ancestor to a descendant in $T$.
Each closes one cycle of $m_e$ vertices along the tree. They are precisely
the jumps that can alone complete a nonidentity permutation. Set $x_e=m_e/\sqrt n$,
and for $j=0,1,2$ put
\begin{equation}\label{eq:intensities}
 a_{j,n}=n^{-3/2}\E\sum_{e\in\mathcal J}\one_{\{a_e>0\}} x_e^j.
\end{equation}
For fixed $n$ these numbers can be computed by averaging over prefixes and
trees. We prove that, uniformly in $n$, for $0<u\le1$,
\begin{align}
 \sqrt n\,\E A_n(u n^{-3/2})&=u a_{1,n}+O(u^2),\label{eq:smallrad}\\
 \Pr(T_n^*\le u/n)&=u a_{1,n}+O(u^2),\label{eq:smallfirst}\\
 \sqrt n\,\E X_n(u/n)&=u a_{2,n}+O(u^2).\label{eq:smallpen}
\end{align}
All error constants below are absolute.

\paragraph{Moments of the available paths.}
Let $H_v$ be the number of vertices on the path from $v$ to the root,
including both endpoints. For a uniform independent $v$, the single-path case of
\eqref{eq:disjoint} gives $\Pr(H_v\ge m)\le500\eu^{-2m^2/(9n)}$
for $n\ge70$ (trivially for $m\le2$).
Thus $\sup_{n\ge2}\E(H_v/\sqrt n)^j<\infty$ for every fixed integer $j\ge1$,
by tail integration up to $n$ and the trivial estimate for smaller $n$.
Consequently the random variables
\[
 B_j=n^{-3/2}\sum_{e\in\mathcal J}(1+x_e)^j
 \le n^{-1}\sum_{v=1}^n (1+H_v/\sqrt n)^{j+1}
\]
have bounded second moments by Jensen for each fixed $j\ge0$.

\paragraph{Multiple jumps.}
For $m$ moved rows write $x=m/\sqrt n$ and $b_m=u(1+x)n^{-3/2}$.
In each of the three tests an alternative that contributes must have
$R(\pi)\le b_m$. The expected sum of $1+x$ over all such alternatives
using at least two jumps is $O(u^2)$. To see this, for $n\ge70$ use~\eqref{eq:finitecode} and
\eqref{eq:disjoint} with threshold $b_m$. At fixed $m$ the expected
count is bounded by
\[
 \frac{500}{m}\eu^{-2x^2/9}\sum_{k\ge2}\frac{k y^k}{(k!)^2},
 \qquad y=b_mnm=u x(1+x).
\]
The series is at most $y^2\exp(2\sqrt y)$ by removing two factors from
each factorial. After weighting by $1+x$ we obtain at most a constant times
\[
 \frac{u^2}{\sqrt n}x(1+x)^3
 \exp\{-2x^2/9+2\sqrt{x(1+x)}\}.
\]
The sum is uniformly bounded by a constant times $u^2$, since the function is
bounded on compact sets and eventually bounded by a decreasing Gaussian.
For the finitely many $n<70$ simply use $v_{m,k}\le1$.

\paragraph{Shifts and simultaneous candidates.}
Condition first on $U,o,T$, leaving $D$ random. Dividing the density of
$(U,D)$ by the number of eligible pairs in Proposition~\ref{prop:forest}(a)
cancels the prefix factors. Thus $D_i$ has density proportional to
$\exp(-\rh_i(z))$ on $z>l_i$, where $l_o=0$ and otherwise
$l_i=(U_i-U_{\parent(i)})_+$. This normalized density is at most one:
$\rh_i$ is nondecreasing with slopes at most one, so the integral is
at least $\exp(-\rh_i(l_i))$. For $e=(i,j)\in\mathcal J$ the conditional
probability that $0\le -a_e\le b_{m_e}$ is therefore at most $n b_{m_e}$.
A residual at most $b_{m_e}$ is also necessary. Averaging the independent
residual after fixing $D$ bounds the expected weighted contribution of
ineligible single jumps by
\[
 \E\sum_{e\in\mathcal J}(1+x_e)n b_{m_e}^2
 =u^2 n^{-1/2}\E B_3=O(u^2).
\]
Given the full structure, distinct single jumps have independent residuals.
The expected sum of $1+x_e$ over eligible single jumps passing their test
when another eligible single jump also passes is at most
$u^2\E[B_2 B_1]=O(u^2)$, by summing over ordered pairs.

\paragraph{Leading terms.}
Here a qualifying alternative is a nonidentity permutation with $R\le t$
in the radius test and $R\le s d_n$ in the other two tests, at the displayed
$t=u n^{-3/2}$ and $s=u/n$. For the radius test, a single eligible jump qualifies with probability
$1-\eu^{-u n^{-3/2}}$. For either penalty test the probability is
$1-\eu^{-u x_e n^{-3/2}}$. Weight a qualifying jump by $x_e$ for
the scaled radius or scaled disagreement, and by one for the first-change
indicator. The expectation of the sum of weights gives the right sides
of~\eqref{eq:smallrad}--\eqref{eq:smallpen}, by
$0\le z-(1-\eu^{-z})\le z^2/2$ and the moment bounds.

For precision about possible displacement by another optimizer, the sum of
eligible weights can exceed the actual statistic even when exactly one
eligible jump qualifies. Let $W$ be the sum of $1+x$ over all qualifying
alternatives other than eligible single jumps. We have $\E W=O(u^2)$.
For the radius the excess of the sum over the maximum is controlled by
the pair bound, and the reverse error by $W$. The same holds for the
indicator. For penalized disagreement, account also for a unique
qualifying eligible jump $e$ which loses to an exceptional competitor.
We must cover the weight $x_e$ even if the competitor moves fewer rows.

If the competing optimizer uses the same jump $e$ and moves a fraction $X$,
its excess $R$ satisfies $R\ge R_e$ by nonnegativity of all other jumps.
Optimality gives $s(X-x_e/\sqrt n)\ge R-R_e\ge0$.
As $s>0$, its own scaled movement already charged to $W$ covers $x_e$.
For a competitor with
a disjoint jump set we give the details next.

Given the full structure, let $p$ be the conditional probability of
any qualifying exceptional competitor. Then $\E p\le\E W=O(u^2)$.
For a fixed eligible $e$, existence of such a competitor avoiding $e$
is independent of its residual conditional on the structure, and has
conditional probability at most $p$. Thus the expected missed weight
from these pairs is at most
$u\E[B_2 p]\le u(\E B_2^2\,\E p)^{1/2}=O(u^2)$.
This completes the three expansions, including competitors selected after
the costs are seen.

Taking $u\downarrow0$ at fixed $n$ in~\eqref{eq:smallfirst} and using
Theorem~\ref{thm:first} gives the exact identity
\[
 a_{1,n}=\frac{n-1}{2n},\qquad
 \E\sum_{e\in\mathcal J}\one_{\{a_e>0\}}m_e=\binom n2 .
\]
Since $a_{1,n}^2\le a_{0,n}a_{2,n}$ and both factors are bounded above
by the moment estimates, both are also bounded away from zero.

\subsection{Response at all scales}\label{sec:responses}
\begin{proof}[Proof of Theorem~\ref{thm:smallregime}]
The two expansions for the means now follow directly. To invert the
penalty response, put $q(s)=\E X_n(s)$ and $\bar P_n(s)=\E P_n(s)$.
The convex piecewise linear function $P_n$ has slope $X_n(s)$ at each
point of uniqueness. For each fixed $s$ the maximizer is unique almost
surely by the finite hyperplane argument used for Theorem~\ref{thm:first}.
As the slopes lie in $[0,1]$, dominated convergence gives $\bar P_n'=q$ and
continuity of $q$. Also $q(0)=0$ and $q(s)\to1$ as $s\to\infty$
by availability of a derangement. For $0<d<1$ choose any $s$ with $q(s)=d$.
Every assignment with expected disagreement at least $d$ has expected
excess at least $sd-\bar P_n(s)$, with equality for $\pi_s$. In particular
\[
 G_n(d)=sd-\bar P_n(s)=\E R(\pi_s).
\]
As $d\sqrt n\to0$, one may take
$s\le 2d/(a_{2,n}\sqrt n)$, since~\eqref{eq:smallpen} gives $q(s)\ge d$
at that endpoint for all sufficiently small $d\sqrt n$, uniformly in $n$.
Hence $s=d(1+O(d\sqrt n))/(a_{2,n}\sqrt n)$. Integrating $q$ from $0$
to $s$ gives $\bar P_n(s)=a_{2,n}\sqrt n\,s^2(1+O(ns))/2$.
Substitution proves the expansion for $G_n$.

For global bounds on $q$, let $c,C$ denote the lower and upper constants
for $G_n$ in Theorem~\ref{thm:twoforms}. Then
$c\max(q^3,q^2/\sqrt n)\le\E R(\pi_s)\le s q$ when $q=q(s)>0$.
For the reverse inequality take $z=\eta\min(1,\sqrt s,s\sqrt n)$ with
$0<\eta<1$ sufficiently small that $C\eta\le1/2$.
Since $G_n(z)\le sz/2$, we have
$sq(s)\ge \bar P_n(s)\ge sz-G_n(z)\ge sz/2$, proving the comparison.

Write $r=\E A_n(t)$. A maximizer realizing the radius incurs cost at most
$t\one_{\{\Delta_n\le t\}}$. For $r>0$, Theorems~\ref{thm:finite}
and~\ref{thm:twoforms} therefore imply
\[
 c\max(r^3,r^2/\sqrt n)\le G_n(r)
 \le t\min(1,10^3 n^{3/2}t).
\]
This gives both upper bounds in addition to $r\le1$.
For $t\ge4\cdot10^{12}n^{-3/2}$ put
$z=\min(1,(t/(4\cdot10^{12}))^{1/3})$.
Theorem~\ref{thm:finiteupper} and Markov give $\Pr(A_n(t)\ge z)\ge1/2$.
For $t\le\epsilon n^{-3/2}$ use~\eqref{eq:smallrad} with a sufficiently
small absolute $\epsilon>0$. In between use monotonicity at
$\epsilon n^{-3/2}$, where $r\ge\epsilon/(8\sqrt n)$, and
$t^{1/3}\le(4\cdot10^{12})^{1/3}/\sqrt n$. The diameter lies between
the radius and twice the radius by the triangle inequality.

Finally take $c_*=10^{-3}$ and $C_*=2\cdot10^{12}$.
Suppose $ns_n\to\infty$. Put $z(s)=\sqrt{s/(2C_*)}$ for $s\in[s_n,1]$.
Apply Theorem~\ref{thm:finiteupper} throughout $[z(s_n)/2,1]$.
A candidate of disagreement at least $z(s)$ costs at most $s z(s)/2$,
so every optimizer satisfies $X_n(s)\ge z(s)/2$ and
$c_* X_n(s)^3\le R(\pi_s)\le s X_n(s)$. These inequalities prove the
claimed orders simultaneously. If $ns_n$ is bounded along a subsequence,
Theorem~\ref{thm:first} gives a probability bounded away from zero there
that $X_n(s_n)=0$. For the radius when $n^{3/2}t_n\to\infty$ take
$z(t)=(t/C_*)^{1/3}$ and apply Theorem~\ref{thm:finiteupper}, throughout $[z(t_n),1]$.
Then $z(t)\le A_n(t)\le(t/c_*)^{1/3}$ for all $t\in[t_n,1]$.
If $n^{3/2}t_n$ is bounded on a subsequence,~\eqref{eq:gaplarge}
gives a probability bounded away from zero of zero radius there.
\end{proof}
\subsection{Transfer to other cost distributions}\label{sec:transfer}\label{sec:transferintro}
For this subsection take independent copies of a nonnegative random
variable $Y$ with density $f$ and, for some $c>0$, $\gamma>1/2$,
\begin{equation}\label{eq:localclass}
 f(y)=c+O(y^\gamma)\quad (y\downarrow0).
\end{equation}
Use superscripts $Y$ and $E$ for this model and the rate-one exponential
model. The optimum used for disagreement is always that of the model in
question. A curve is determined by its values at the $n$ grid points $m/n$.

\begin{theorem}[Transfer of the whole constrained curve]\label{thm:transfer}
The total variation distance between the laws of
$(cF_n^Y(d))_{0<d\le1}$ and $(F_n^E(d))_{0<d\le1}$ tends to zero.
In particular, the sharp high-probability criterion of
Proposition~\ref{prop:sharp} holds for $cF_n^Y$ with the same comparison
constants. For $cF_n^Y$ the simultaneous event of Theorem~\ref{thm:finiteupper}
has probability at least $0.95-o(1)$. The laws of the first change and the radius transfer under
the corresponding rescaling of prices and budgets.
If $\E Y^\eta<\infty$ for some $\eta>0$, the first supremum below tends
to zero. If in addition $f$ is bounded, then
\[
 \sup_{0<d\le1}\left|\frac{c\E F_n^Y(d)}{\E F_n^E(d)}-1\right|
 +\sup_{0<d\le1}\left|\frac{c G_n^Y(d)}{G_n^E(d)}-1\right|\longrightarrow0.
\]
\end{theorem}
This includes uniform costs on $[0,1]$. The transfer is asymptotic.
It does not give the exponential model's numerical confidence guarantee at
a specified finite size. The proof in Section~\ref{sec:transfer} uses
a repair that never restores a match of the original optimum.

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
Replace $Y$ by $cY$ so that the density at zero is one. Costs and the
two excess functions scale by $c$. Write $P$ for the exponential law
and $Q$ for the rescaled law in this proof only. Set
\[
 r=500\log n/n,\qquad L=\lceil\log_2 n\rceil+1,\qquad
 b=(2L+2)r.
\]
All estimates below are for sufficiently large $n$. Censor each entry
above $b$ by replacing it by a common symbol. We first show why that
symbol suffices even for a constraint requiring every row to move.

\paragraph{Expansion.}
Join a row to a column if its entry is at most $r$. With probability
$1-O(n^{-30})$ under either law, after any deletions of at most three
edges at each vertex, every set of $a\le k=\lfloor n/4\rfloor+1$ vertices
on either side has at least $2a$ neighbours on the other side.
Indeed the edge probability is at least $r/2$. For any such set and any
$2a$ opposite vertices, the mean number of edges to the complement
is at least $100a\log n$ since $n-2a\ge0.4n$. Losing all of them by
the permitted deletions requires that the original number be at most
$3a$. The binomial lower tail from Section~\ref{sec:probes} bounds
this by $\exp(-0.4\cdot100a\log n)$ for large $n$. Sum over at most
$2n^{3a}$ choices for each $a$. Denote this robust expansion event by $B$.

\paragraph{Repair.}
Fix any permutation $\pi$ and any forbidden permutation $\sigma_0$.
Remove their edges from the cheap graph. Relabel columns by $\pi$,
so an arc $i\to j$ represents the edge $(i,\pi(j))$.
On $B$ every vertex reaches more than half the vertices in at most
$L$ steps: while fewer than $k$ are reachable the size at least doubles,
and from $k$ vertices one step gives at least $2k>n/2$.
The same holds in reverse. Consequently any vertex reaches any other
in at most $2L$ steps. Since loops are absent and every vertex has
an out-neighbour, there is a simple directed cycle through any specified
vertex of length at most $2L+1$, by taking one outgoing arc and a shortest
return. If a row of $\pi$ costs more than $b$, rotate its cycle along
the arcs. The new edges together cost at most $(2L+1)r<b$, so the total
cost strictly decreases. Every touched row now avoids $\sigma_0$.
Thus disagreement relative to $\sigma_0$ cannot decrease.

Taking any forbidden permutation first shows that an unconstrained
optimum uses only entries at most $b$. Then take $\sigma_0$ to be this
optimum. Every minimizer subject to any lower bound on disagreement uses
only entries at most $b$, by the same repair. This last step uses the
at-least constraint. It would not justify the same assertion at an
exact prescribed number of changed rows. On $B$, the whole function $F_n$
is therefore the same deterministic function of the censored matrix for
both laws. It also determines $A_n$, $T_n^*$ and $P_n(s)$, since
\begin{align*}
 A_n(t)&=\max(\{0\}\cup\{m/n:F_n(m/n)\le t\}),\quad
 T_n^*=\min_{1\le m\le n}\frac{F_n(m/n)}{m/n},\quad\\
 P_n(s)&=\max\left(0,\max_{1\le m\le n}\{sm/n-F_n(m/n)\}\right).
\end{align*}
Each identity follows by using a constrained minimizer in one direction
and testing a permutation at its own distance in the other.

\paragraph{Comparison of the censored laws.}
Write $\beta=\min(1,\gamma)>1/2$. Let $\ell$ be the single-entry
log likelihood ratio of censored $Q$ to censored $P$.
For $y\le b$ the ratio is $1+O(b^\beta)$, and for the censoring symbol
it is $1+O(b^{1+\beta})$ by integration. Under either law,
\[
 |\ell|=O(b^\beta),\qquad
 \E \ell^2=O(b^{1+2\beta}),\qquad |\E\ell|=O(b^{1+2\beta}).
\]
For the last estimate expand $\eu^\ell$ under $P$ and $\eu^{-\ell}$
under $Q$, each with mean one. For $\delta=(2\beta-1)/4$ set
$\epsilon=n^{-\delta}$. The total variance and absolute mean of
the log likelihood $Z$ for the $n^2$ entries are
$O(n^2 b^{1+2\beta})=o(\epsilon^2)$.
Bernstein applied to both signs gives
$\Pr(|Z|>\epsilon)=O(n^{-30})$ under either law. Indeed
$\epsilon^2/(n^2 b^{1+2\beta})$ and $\epsilon/b^\beta$
grow faster than $\log n$. The same conclusion holds with any one
entry omitted and threshold $\epsilon/2$.

On $H=B\cap\{|Z|\le\epsilon\}$ the censored density ratio lies
between $\eu^{-\epsilon}$ and $\eu^\epsilon$. The failure probability
of $H$ under each law is $O(n^{-30})$. Comparing any event of the curve
on $H$ proves the asserted total variation bound, indeed $O(\epsilon)$.
This proves transfer of both sufficiency and necessity in
Proposition~\ref{prop:sharp}, without any moment assumption.

\paragraph{Relative expectations.}
Assume any positive moment. Under either law $F_n(1)$ has second moment
$O(n^2)$ by the following robust cutoff argument. In raw cost units let $T$ be the smallest
threshold for which, after deletion of any one matching, a perfect matching
remains below threshold. Failure at $t$ implies by Hall's criterion an
$a$ by $(n-a+1)$ rectangle with at most one cheap entry per row after
transposing if necessary, $a\le(n+1)/2$. With $p_t=\Pr(Y>t)$, choose
the sets and the exceptional locations. Then
\[
 \Pr(T>t)\le2\sum_{a\le(n+1)/2,\ a\ge1}n^{4a}p_t^{a(n-a)}
 \le4p_t^{n/4}
\]
for $p_t\le1/2$ and large $n$, since $n^{4a}\le2^{an/8}$ and
$n-a-n/8\ge n/4$. Integrating using the positive moment gives
$\E T^2=O(1)$ for sufficiently large $n$, and $F_n(1)\le nT$.
Hence the contribution on $H^c$ is $O(n^{-14})$ uniformly.
Comparing the good-event integrals
and using the order $n^{-3/2}$ lower floor in
Theorem~\ref{thm:twoforms} gives the first relative estimate.

Assume now also that the density is bounded. The same additive error would be insufficient for arbitrarily small
expected disagreement. To handle it write $p_i(s)=\E_i P_n(s)$,
$i=P,Q$. We first claim
\begin{equation}\label{eq:transferprice}
 |p_Q(s)-p_P(s)|\le
 \begin{cases}
 O(\epsilon) p_P(s),&0<s\le1,\\
 O(\epsilon),&s\ge1 .
 \end{cases}
\end{equation}
For $s\ge1$ compare $s-P_n(s)$, between zero and $F_n(1)$,
using $\E_P F_n(1)\le6\sqrt2$ and the same exceptional contribution.
For $0<s\le1$ note that $0\le P_n(s)\le s\one_{\{\Delta_n\le s\}}$,
where $\Delta_n$ is the excess of the second assignment. For each entry
$e$, there is an event $H_e'$ depending only on the other entries
with probability $O(n^{-30})$ under either law and containing $H^c$.
Take failure of expansion allowing three deletions after removing $e$,
or absolute log likelihood excluding $e$ above $\epsilon/2$.
Failure of $B$ implies failure of this test by monotonicity, and the same
binomial calculation with $3a+1$ in place of $3a$ bounds its probability.
The likelihood containment uses $|\ell|=o(\epsilon)$.

If $\Delta_n\le s$, choose an edge belonging to the optimum but absent
from the second assignment. The best costs including and excluding that
edge then differ by at most $s$. With the other entries fixed, these two
costs are $Y_e+A$ and $D$ for fixed $A,D$. The event requires $Y_e$ in
an interval of length at most $2s$. Independence, the bounded density
and a union bound over $e$ therefore give
$\Pr(H^c,\Delta_n\le s)=O(n^{-28}s)$, and the exceptional contribution to
$p_i(s)$ is $O(n^{-28}s^2)$. The lower bound
$p_P(s)\ge c_0 s^2$ with absolute $c_0>0$ follows by taking $d=\eta s$
in $p_P(s)\ge sd-G_n^E(d)$ and using Theorem~\ref{thm:twoforms} for
sufficiently small fixed $\eta$. This proves~\eqref{eq:transferprice}.

\paragraph{From prices to disagreement.}
For both laws,
$G_i(d)=\sup_{s\ge0}\{sd-p_i(s)\}$, writing $G_P=G_n^E$ and $G_Q$
for the rescaled model. The argument of Section~\ref{sec:responses}
works for $0<d<1$ by absolute continuity. At $d=1$,
$s-P_n(s)$ increases to $F_n(1)$, as is seen by taking the minimum
of finitely many affine functions, so monotone convergence applies.

For clarity we give the uniformity argument. For $0<s\le1$ put
$q_0(s)=\min(\sqrt{s},s\sqrt n)$. Theorem~\ref{thm:twoforms} implies
$p_P(s)\asymp s q_0(s)$, by testing $d=\eta q_0(s)$ with small fixed
$\eta$ for the lower bound and maximizing $sd-G_P(d)$ for the upper
bound (or using $p_P(s)\le s\E_P X_n(s)$).
Thus for both laws $c_1s q_0(s)\le p_i(s)\le C_1^*s q_0(s)$ there,
with absolute positive constants for large $n$. For $s\ge1$ convexity
gives $p_i(s)\ge c_1s$. When $d<c_1/2$, a price with positive dual
value must satisfy $s<1$ and $q_0(s)\le d/c_1$, hence
$s\le C d\max(d,n^{-1/2})$ for an absolute $C$. On the union of these
prices for the two laws,~\eqref{eq:transferprice} bounds the difference
by $O(\epsilon)d^2\max(d,n^{-1/2})$. Taking suprema and including zero
proves the relative estimate by Theorem~\ref{thm:twoforms}. For
$d\ge c_1/2$ use the uniform additive $O(\epsilon)$ bound in
\eqref{eq:transferprice} and the positive constant lower bound on
$G_P(d)$. This completes the proof.
\end{proof}

\paragraph{Why a density restriction matters at tiny mean quotas.}
Even bounded support does not permit dropping the global density
assumption without replacement in the relative mean-quota result.
Take density one on $[0,1/4]$ and masses $p_j=(3/4)2^{-j}$ uniformly
spread over disjoint intervals of lengths $2^{-j^2-4}$ in $[1,2]$,
$j\ge1$. For fixed $n$, if all entries lie in interval $j$ use a
cyclic shift of the optimum's columns, otherwise use the optimum.
The mean disagreement is $d_j=p_j^{n^2}$ and the mean excess is at most
$nd_j2^{-j^2-4}=o(d_j^2/\sqrt n)$ as $j\to\infty$. Compare the
exponential lower bound of Theorem~\ref{thm:twoforms}.

%% file: parts/tails.tex
\subsection{Survival probabilities and moments at all scales}\label{sec:tails}
The upper bounds so far come from explicit competitors. A second
argument, using symmetry of the optimizing chamber, controls how much
rare expensive instances can add to an average. The symmetry matters:
a sum of log-concave functions need not be log-concave.

\begin{proposition}[Joint survival]\label{prop:survival}
For arbitrary positive quotas $d_1,\ldots,d_k\le1$, the function
\[
 (t_1,\ldots,t_k)\longmapsto
 \Pr\{F_n(d_i)>t_i,\ 1\le i\le k\}
\]
is log-concave. This holds for any absolutely continuous log-concave
input density invariant under column permutations. The analogous
statement holds for perfect matchings of an even complete graph under
vertex-permutation invariance, with at least four vertices.
For $X=F_n(d)$ and $p=\Pr(X>b)\in(0,1)$, $b>0$, we have
\begin{equation}\label{eq:tailcredit}
 \Pr(X>t)\le p^{t/b}\quad(t\ge b),\qquad
 \frac{b(1-p)}{\log(1/p)}\le\E X,\qquad
 \E(X-b)_+\le\frac{bp}{\log(1/p)} .
\end{equation}
In particular the $95$th percentile is at most
$(\log 20)/0.95$ times the mean.
\end{proposition}
\begin{proof}
Fix a candidate optimum $\sigma_0$. Impose $E_\pi-E_{\sigma_0}\ge0$
for every competitor, and $E_\pi-E_{\sigma_0}\ge t_i$ for every
competitor meeting quota $d_i$ relative to $\sigma_0$. These are
linear constraints jointly in the input entries and the thresholds.
Integrate their indicator times the density over the entries.
Pr\'ekopa's marginalization theorem~\cite[Theorem~6]{Prekopa1973}
makes this integral log-concave. Null hyperplanes remove ties and
fixed-threshold equalities. Each choice of $\sigma_0$ gives exactly
the same integral by transitivity and preservation of disagreement.
Multiplication by the number of possible optima proves the claim in
either model, also with a fixed positive cost normalization.
For the marginal survival $S$ we have $S(0)=1$. The chord from
$0$ to $b$ of $\log S$ bounds it below on that interval and its
extension bounds it above beyond $b$. Integrate the two bounds.
\end{proof}

\begin{proposition}[Uniform tails for the whole curve]\label{prop:integrable-window}
In exponential square assignment put
\[
 U_n=\sup_{0<d\le1}\frac{F_n(d)}{D_n(d)^3},\qquad
 V_n=\sup_{s\ge 1/n}\ \max_{\pi\ {\rm optimal\ at}\ s}
                 \frac{d_n(\pi)}{\sqrt s}.
\]
There exists $\theta>0$ such that
$\sup_{n\ge2}\E[\exp(\theta U_n)+\exp(\theta V_n^2)]<\infty$.
The same Gaussian tail bound as for $V_n$ applies to the suprema
of $P_n(s)/s^{3/2}$ and $R(\pi)/s^{3/2}$ at these prices.
\end{proposition}
\begin{proof}
Write $Y_n(d)=F_n(d)/D_n(d)^3$. At each deterministic $d$,
Theorem~\ref{thm:finiteupper} gives $\Pr(Y_n(d)>C)\le0.05$
for $C=2\cdot10^{12}$. By \eqref{eq:tailcredit} this gives a
uniform bound $C_0$ on $\E\exp(2\theta_0 Y_n(d))$, for example
with $\theta_0=(\log 20)/(4C)$. Zero tail at $C$ only helps.

For $n\ge n_0$ use the grid of Section~\ref{sec:finup} up to
$h\le\sqrt n/100$. At these heights $Y_n(d_h)=F_n(d_h)/d_h^3$.
Write $B_h$ for failure of the cost inequality in
Lemma~\ref{lem:sampled}. Then
\[
 \sum_h \Pr(B_h)^{1/2}
 \le\sum_h\{2n^{-3/2}+2\exp(-0.045\sqrt n/h)\}=O(1).
\]
Indeed there are $O(\log n)$ terms and the arguments $\sqrt n/h$
grow at least geometrically in reverse order from at least $100$.
On success $Y_n(d_h)\le100^3 K$ with $K$ from that lemma.
Thus the exponential moment of the grid maximum at $\theta_0$ is
bounded by $\exp(\theta_0 100^3 K)+C_0^{1/2}\sum_h\Pr(B_h)^{1/2}$
by Cauchy--Schwarz. No independence between heights is used.
For $D_n(d)<1/6400$ use the next larger grid distance, losing
at most a factor $(5/4)^3$. Otherwise $U_n$ on this range is bounded
by $6400^3 F_n(1)$. This latter argument covers all $d$ for $n<n_0$.
Decrease $\theta_0$ to obtain the assertion for $U_n$.

For $v\ge32$, any witness to $V_n>v$ moves $m>v\sqrt n$ rows and
has $R\le s(m/n)<v^{-2}(m/n)^3$. Summing \eqref{eq:finitefail}
from $m>v\sqrt n$ with $a=10^{-3}$ gives $C_1 e^{-c_1v^2}$
by the same decreasing integral estimate. This event already covers
the continuum of prices. Finally $0\le P_n(s),R(\pi)\le s d_n(\pi)$
at an optimizer. Integrating the tail and decreasing $\theta$ again
proves the claim.
\end{proof}

\begin{corollary}[A finite gap tail]\label{cor:finite-gaptail}
For every $n\ge2$, $\Pr(n^{3/2}\Delta_n>t)\le\exp(-a_{0,n}t)$
for $t\ge0$, with $a_{0,n}$ as in \eqref{eq:intensities}.
\end{corollary}
\begin{proof}
At fixed $n$ each eligible one-jump return has conditional rate one
in unscaled cost, and an ineligible arc has a strictly positive shift
almost surely. Conditional on the structure, the probability of two
distinct qualifying residuals, or a qualifying permutation with two
or more jumps, is $O_n(t^2)$ at threshold $t n^{-3/2}$ by the
independent residual law. Divide by $t$ and average using the finite
number of candidates and the bound $1-e^{-u}\le u$. The right derivative
of the log survival at zero is $-a_{0,n}$. Its tangent bounds it above
by Proposition~\ref{prop:survival}, since $\Delta_n=F_n(1/n)$.
\end{proof}

\subsection{A finite obstruction to precision}\label{sec:strip}
The common shift in the first-change proof gives a bound on the
probability of any short cost interval. It does not require
the limiting coefficient or any simulation.

\begin{proposition}[Cost intervals]\label{prop:strip}
In exponential assignment fix $0<d\le1$ and $w>0$. Set
$\delta=\max(2,\lceil nd\rceil)/n$ and $v=w/\delta$. Then
\begin{align*}
 \sup_{z\in\R}\Pr\{z\le F_n(d)\le z+w\}
 &\le 1-e^{-v}\Pr(T_n^*>v)\\
 &\le 1-\exp\{-(n+1)v/2-nv^2/8\}.
\end{align*}
For every one-sided budget $b>0$ we also have
$\Pr(F_n(d)>b)\ge\exp\{-(n-1)b/(2\delta)-n(b/\delta)^2/8\}$.
\end{proposition}
\begin{proof}
Partition by the optimizing permutation and its least selected entry,
ignoring null ties. In a cell set $t=n\min_iY_{i,\sigma(i)}$.
Hold fixed all unselected costs and all selected costs minus $t/n$.
The coordinate change has constant Jacobian. Positive coordinates
and optimality restrict $t$ to $[0,T)$ up to endpoints, since each
competing excess is an affine function with slope $-d_n(\pi)$.
The conditional density on this segment is proportional to $e^{-t}$.
As $t$ increases the minimum defining $F_n(d)$ decreases by at least
$\delta$ per unit, even at switches of its attaining competitor.
An interval of width $w$ therefore has preimage of length at most $v$.
Its conditional mass is at most that of the initial segment $t\le v$.
Average and apply the translation identity in the proof of
Theorem~\ref{thm:first}. Finally $F_n(d)\ge\delta T_n^*$.
\end{proof}

For $n=10{,}000$ and at least $500$ changes take
$z_0=\kappa(0.05)^3$. The interval $[0.9z_0,1.1z_0]$ has
$v<0.000266416$, so its probability is less than $0.737$.
Any symmetric interval about $z_0$ containing $95\%$ of costs must
have relative half-width exceeding $22.4\%$. Any one-sided budget
with $95\%$ coverage must exceed $0.00002995$. These are necessary
conditions. None gives a sufficient budget of that size.

%% file: parts/gap.tex
\section{The second assignment}\label{sec:runner}
Taking $d=1/n$ allows every assignment other than the optimum. Thus $\Delta_n=F_n(1/n)$.
This is not the first supporting price $T_n^*$, which minimizes excess \emph{per unit} of disagreement.

\begin{corollary}[Gap to the runner-up]\label{cor:runner}
For uniform $[0,1]$ or rate-one exponential entries, the difference $\Delta_n$
of the two smallest permutation totals satisfies $\E\Delta_n=\Theta(n^{-3/2})$.
In fact $\liminf_n n^{3/2}\E\Delta_n>0.962$.
\end{corollary}
The order follows by taking $d=1/n$ in Theorems~\ref{thm:twoforms}
and~\ref{thm:transfer}. Section~\ref{sec:runner} first proves a direct lower bound above $0.23$,
then improves it by translating the selected entries. Already the order conflicts with the upper bound on this same
gap stated by Frieze and Sorkin~\cite{FriezeSorkin2007}.
D'Ambrosio~\cite[Section~6.1]{DAmbrosio2026} also obtains this
expected gap order for both laws and identifies the problem with
the reduced-cost argument discussed below.
Section~\ref{sec:crt-new} further gives a limiting mean
$1.2578<\lim_n n^{3/2}\E\Delta_n<\sqrt{6/\pi}$ in both cases.

\paragraph{Comparison with an earlier bound.}
The published abstract of Frieze and Sorkin~\cite{FriezeSorkin2007}
states an upper bound $O((\log n)/n^2)$ on the expected gap between the two
least assignment totals. This is incompatible with Corollary~\ref{cor:runner}.
For the independent uniform model and the proof we refer specifically to the
\href{https://www.math.cmu.edu/~af1p/Texfiles/atsp.pdf\#page=19}{authors' manuscript}
of 16 November 2006, not to the journal text. Their Remark~10 gives
the conditional truncation argument for a fixed basis. The proof of
Theorem~3 (p.~19, footnote~8) additionally identifies the gap with
the least nonbasic reduced cost.
Adding an edge to a basis tree gives an undirected cycle, which need not alternate
with the optimum. After contracting the optimum the gap is the minimum
\emph{directed cycle sum} of reduced costs. Indeed, any single nontrivial cycle is feasible,
and the excess of a competitor is the sum over its cycles, each nonnegative.

For example take, in hundredths,
\[
 100Y=\begin{pmatrix}14&60&31\\55&38&83\\81&47&8\end{pmatrix}.
\]
The six totals in lexicographic order are $60,144,123,224,133,150$.
The gap is 63. The three transposition excesses are $84,63,90$, each less than twice the gap.
Any optimal spanning tree basis contains the three edges carrying flow and only two other
edges. One opposite pair therefore consists of two nonbasic edges. Their reduced costs
sum to the corresponding transposition excess, so the least nonbasic reduced cost
is at most 45. The strict separations persist on a neighborhood. This example
concerns a proof step. We next give an asymptotic contradiction separately, without
using distributional transfer or either cubic bound. The comparison
does not contradict their lower estimate or address their results on
the assignment--tour gap.

\begin{proposition}\label{prop:gapdirect}
For either law in Corollary~\ref{cor:runner} and fixed $a>0$,
$\limsup_n\Pr(n^{3/2}\Delta_n\le a)\le a+\eu^a-1$.
\end{proposition}
\begin{proof}
Put $m=\lfloor\sqrt n\rfloor$ and $t=an^{-3/2}$.
For each fixed edge $e$ let $A_e$ be the cheapest total requiring $e$ after setting its cost to zero
and $B_e$ the cheapest total avoiding it. Both are independent of $Y_e$.
If a competitor within $t$ uses $e$ outside the optimum, then
$0<Y_e+A_e-B_e\le t$. The density of $Y_e$ is at most one.
The expected number of edges passing this test is at most $n^2t$.
A competitor moving more than $m$ rows needs at least $m+1$ such edges,
an event of probability at most $n^2t/(m+1)\le a$.

Align the optimum with the diagonal and expose the in-tree to a fixed root, the
diagonal and the tree costs. As in Section~\ref{sec:chart}, the potentials
$q_i$ are minus the shortest distances and $a_{ij}=Y_{ii}+q_j-q_i$.
For these fixed data the remaining off-diagonal entries are restricted precisely
by $Y_{ij}>a_{ij}$ up to null sets. Indeed, tight tree paths certify the distances
and every cycle contains a strict jump. This also proves the assertion for uniform
input. The conditional densities factorize. For exponentials all reduced-cost densities
on jumps are bounded by one.

For uniforms let $u=n^{-1/3}$ and $b=\lfloor nu/2\rfloor$. Except with probability at most
$2n\exp(-nu/8)+\binom nb^2\exp(-ub^2)=o(1)$, every row and column has at least $b$ entries
at most $u$ and every $b$ by $b$ submatrix contains one, by a binomial lower tail and a union bound.
These conditions are invariant under column relabeling. They give directed paths of length at most
three in cheap entries between every pair of vertices, by joining an out-neighborhood to an
in-neighborhood. Hence $\max q-\min q\le3u$ by dual feasibility, and using one cheap entry per row
gives $\max a_{ij}\le4u$. Restrict only the exposed data by this last inequality.
Conditioning further on the cheap-edge event itself could destroy independence.
The remaining jump densities are at most $B=(1-4u)^{-1}$ for large $n$. Use $B=1$ for exponentials.

For a short competitor with $k$ jumps, the climbs of Lemma~\ref{lem:climbs}
admit at most $\binom nk\binom mk k!$ codes, by choosing the starts,
the positive vertex counts of sum at most $m$ in start order, and the wiring.
The conditional probability for a fixed valid code is bounded by $(Bt)^k/k!$
by simplex volume. The short contribution is thus at most
$\sum_{k\ge1}(nmBt)^k/(k!)^2\le \eu^{Ba}-1$. Adding the exceptional probability
and using $B\to1$ proves the proposition.
\end{proof}
Fatou's lemma for survival probabilities gives
\[
 \liminf_n n^{3/2}\E\Delta_n\ge
 \int_0^{.45}(2-a-\eu^a)\,da=.90-.45^2/2-(\eu^{.45}-1)>.23.
\]
Thus already for uniform entries the mean divided by
$(\log n)/n^2$ diverges, since $\sqrt n/\log n\to\infty$.

\subsection{A stronger survival comparison}
One can retain the independent contradiction above while improving the
mean constant using the first price. Put $J_*(z)=\sum_{k\ge1} z^k/(k(2k)!)$.
For either of the two input laws and any fixed $a,c>0$,
\begin{equation}\label{eq:gapsurvival}
 \liminf_n\Pr(n^{3/2}\Delta_n>a)\ \ge\
 \exp\{-a/(2c)-J_*(ac)\}.
\end{equation}

\begin{proof}
First take exponential input. On matrices whose selected entries exceed
$a/(cn^2)$, lower them all by that amount. This map is injective on
each optimum chamber and their images are disjoint, since the winner
is preserved. The probability mass is multiplied by $\exp(a/(cn))$.
The initial event has probability tending to $\exp(-a/(2c))$ by the
translation identity in Section~\ref{sec:firstproof} with $s=a/(cn)$
and Theorem~\ref{thm:first}. A competitor moving $m$ rows gains
$ma/(cn^2)$ in excess. It thus suffices before translation to exclude
single cycles moving $m<c\sqrt n$ rows with excess at most
$t_m=a n^{-3/2}(1-m/(c\sqrt n))$. Longer cycles are safe, since every
nontrivial cycle has strictly positive excess.

Condition on the chart and tree, including the diagonal test. For $k$
jumps there are at most $\binom nk\binom{m-1}{k-1}(k-1)!$ valid codes:
the wiring must be one cycle on the climbs. Each hit probability is at
most $t_m^k/k!$. The no-hit events are increasing in independent residuals.
Their intersection has conditional probability at least the product
of the individual probabilities by positive association. For completeness
the one-coordinate covariance of two increasing functions is nonnegative
by the independent-copy difference formula. Conditioning on one coordinate
and inducting proves the product-measure assertion, then iterate over
the events. The largest hit probability is $o(1)$ uniformly. Thus the
product is at least $\exp(-(1+o(1))\sum p_i)$ for hit probabilities $p_i$.
For fixed $k$ the sum over $m$ has limsup at most
\[
 \frac{(ac)^k}{(k!)^2}\int_0^1 z^{k-1}(1-z)^k\,dz
 =\frac{(ac)^k}{k(2k)!}
\]
by a Riemann sum. Dropping the discount and summing the binomials gives
the summable majorant $(ac)^k/(k(k!)^2)$. This proves
\eqref{eq:gapsurvival} for exponentials. Total variation in
Theorem~\ref{thm:transfer} gives the uniform case.
\end{proof}

A short rational bound suffices for the integral. Take $c=14/15$,
$\lambda=(c+1/c)/2$, $q=c^2/48$ and $v=J_*(ac)-ac/2-qa^2\ge0$.
Use $e^{-qa^2-v}\ge 1-qa^2+(qa^2)^2/2-(qa^2)^3/6-v$.
In the integral of $e^{-\lambda a}v$ the first term is
$c^3/(360\lambda^4)$ and subsequent ratios are
$ck/(\lambda(2k+2)(2k+1))\le3/56$ for $k\ge3$.
Fatou and integration of the polynomial therefore give
\[
 \liminf_n n^{3/2}\E\Delta_n
 \ge\sum_{j=0}^3\frac{(-q)^j(2j)!}{j!\lambda^{2j+1}}
 -\frac{56}{53}\,\frac{c^3}{360\lambda^4}>0.962 .
\]
This completes Corollary~\ref{cor:runner} without identifying a limit law.

%% file: parts/profile.tex
\section{A deterministic curve, including full disagreement}\label{sec:profile}
Write $\ell_{ij}=nY_{ij}$ and average lengths over $n$ rows. Define
$W_n(s)$ as the optimal average with $s$ added to each edge of $\sigma$.
Thus $P_n(s)=W_n(0)+s-W_n(s)$. We first prove Theorem~\ref{thm:uniform}
without identifying a solution of any penalized recursion.

\subsection{Uniform repair}
\begin{lemma}\label{lem:patch}
With probability tending to one, simultaneously for every partial matching missing
$un$ pairs and any forbidden permutation, it can be completed by changing the
prescription on at most $\omega(u)n$ rows, without adding a forbidden edge.
Existing forbidden edges may be removed.
The total added length divided by $n$, including arbitrary surcharges in $[0,s]$
per new edge, is at most $(1+s)\omega(u)$, where
$\omega(u)=C\int_0^u\log^2(e/v)\,dv$ on $[0,1]$ for an absolute $C$.
\end{lemma}
\begin{proof}
Put $k_0=\lfloor n/4\rfloor+1$ and $t_a=1000\log(en/a)$.
With high probability for every $1\le a\le k_0$, any $a$ vertices on one side
have at least $2a$ neighbors within length $t_a$, even after deleting two matchings.
Failure gives sets of sizes $a,2a$ with at most $2a$ original edges from the first
to the complement of the second at that threshold. Their binomial mean is at least
$150a\log(en/a)$ for large $n$, since $1-\eu^{-t_a/n}\ge t_a/(2n)$.
The lower tail is at most the exponential of minus one eighth the mean.
Sum against $2(en/a)^{3a}$, splitting at $\sqrt n$.

With $r$ free vertices per side, use the threshold at $a=\min(r,k_0)$.
Orient allowed cheap edges except the current matching from rows to columns
and the current matching backwards. Starting from the free rows, if a free column
has not been found, two steps at least double the reachable row set until size
$k_0$ is reached. This uses the threshold for the initial set, large enough at
each later step. From $k_0$ rows one more expansion reaches more than half the
rows via matched columns. Searching backwards from all free columns also doubles
until at least $k_0$ columns can be used, then reaches more than half the rows.
Intersection and loop deletion give an augmenting path of length $O(\log(en/r))$.
All new edges avoid the forbidden permutation. The event was simultaneous over the
two deleted matchings, so it applies again at the next step. Summing over decreasing
$r$ and comparing the decreasing summand with its integral proves both assertions.
\end{proof}

\subsection{Local optimization at fixed prices}
For related local methods see Salez and Shah~\cite{SalezShah} on approximate
assignment decisions and Nguyen and Onak~\cite{NguyenOnak} on local
improvements. We require an actual partial matching and a separate
completion argument for the marked problem.
A local rule uses a bounded radius in the bipartite graph of edges of length at most a fixed
constant, with both sides distinguished and optional independent random labels on the vertices.
The radius and threshold may depend on the desired accuracy, never on $n$.

\begin{lemma}\label{lem:local}
For any fixed radius and cutoff, empirical averages of bounded measurable local outputs
converge in mean to their expected value on the Poisson weighted infinite tree (PWIT).
Under the row or column root law, the root has the corresponding type, and each vertex
has children of the opposite type with lengths given by an independent rate-one
Poisson process. Only edges within the cutoff are observed.
On a graph with $n$ vertices per side, degree at most $D$ and benefits in $[0,R]$,
a local rule can achieve expected matching benefit within $\eta n$ of the maximum,
for any $\eta>0$.
\end{lemma}
\begin{proof}
For the first assertion ignore vertex names. At cutoff $K$ the edge probability is
$1-\eu^{-K/n}$. With exploration stopped at a fixed size the probability of any extra
edge or collision is $O(1/n)$, the new counts converge in total variation to
$\operatorname{Poi}(K)$ and the conditional length density converges in $L^1$ to
the uniform density on $[0,K]$. Thus the bounded explorations admit couplings with
identical observed lengths with probability tending to one. The expected number
reached through a fixed depth is uniformly bounded by summing expected simple-path
counts, so remove the size bound. The same argument for two uniformly sampled roots
gives a product limit and variance tending to zero. This also treats composed rules
by using the largest threshold and adding radii. Sums of bounded contributions over
incident edges are allowed by the uniform second moment of the cutoff degree.

For the second assertion begin with the empty matching. In each round enumerate all
feasible improving toggles on simple alternating paths or cycles of at most $2k+1$ edges.
Give each a fresh independent continuous priority and accept every one that beats
all intersecting candidates. This is local. For example assign a candidate to its
least-labelled vertex and use fresh independent entries of that vertex's random array
indexed by round and local order of candidates. Each wins with probability at least
$1/B$, for a finite $B=B(D,k)$ bounding the number of intersecting candidates including itself.
In the symmetric difference with an optimum, keep short components intact. In a
long path omit every $k$th optimum edge. In a long cycle of $l$ optimum edges
omit $\lceil l/k\rceil$ such edges with gaps at most $k$. This loses at most $2Rn/k$
benefit. The remaining pieces toggle feasibly since no current edge in the
difference was omitted. Thus the sum of all positive candidate gains is at
least the current gap minus $2Rn/k$. After $j$ rounds the expected gap divided by $n$
is at most $R(1-1/B)^j+2R/k$. Choose $k$ and then $j$.
\end{proof}

\begin{proposition}\label{prop:priceexist}
For each fixed $s\ge0$, $W_n(s)$ converges in $L^1$ to a deterministic $W(s)$.
\end{proposition}
\begin{proof}
For arbitrary edge marks in $[0,1]$, add $s$ times the mark and allow partial
matchings with a charge $R$ per missing pair in length units. The relaxed average
is $R$ minus the maximum average matching benefit with benefits
$(R-\ell_{ij}-s\,\mathrm{mark}_{ij})_+$. Ignore all edges with zero benefit.
For fixed $R$, first isolate vertices of degree exceeding $D$ in the cutoff-$R$ graph.
The loss in expected average benefit is at most
$2R\Pr(\operatorname{Bin}(n,1-\eu^{-R/n})>D)$, uniformly small for large $D$.
Apply Lemma~\ref{lem:local} to the remaining graph.

On the repair event and $W_n(0)\le4$, the relaxed optimum misses at most
$(4+s)/R$ of the pairs. Thus for large $R$ the full value exceeds it by at most
$(1+s)\omega((4+s)/R)$. Both optima lie between zero and $W_n(0)+s$,
a uniformly integrable bound by Proposition~\ref{prop:radial}.
All these estimates hold for arbitrary marks, including data-dependent marks.

In particular, with no marks at price zero this already gives convergence
in $L^1$: the local values have deterministic limits, with arbitrarily small
limiting error in $L^1$ by taking $R$, then $D$, then the local accuracy
large enough. No assertion about the disagreement of optimizers is needed
for this step.

To mark the true optimum, first run the local rule at zero price.
For every $\epsilon>0$ one obtains a fixed local partial matching disagreeing
with $\sigma$ on at most $\epsilon n$ rows in expectation for all large $n$, counting
unmatched rows as disagreements. Indeed, choose the expected average relaxation error
below $\eta$. Except with probability $\sqrt\eta$ the output is within $\sqrt\eta$
of the relaxed optimum. It misses at most $(4+\sqrt\eta)/R$ of the pairs on the stated
event, so patching changes at most $\omega((4+\sqrt\eta)/R)$ of the rows and leaves
excess at most $\sqrt\eta+\omega((4+\sqrt\eta)/R)$. Choose $\sqrt\eta<\epsilon/4$
and this last bound below $10^{-3}(\epsilon/4)^3$ for $0<\epsilon<1$.
Use the fixed-distance assertion of Theorem~\ref{thm:finite}, whose failure
probability tends to zero at fixed $\epsilon/4$. This
forces disagreement below $\epsilon/4$ after patching. The exceptional events
give the claim by boundedness.

Mark each row's local edge instead. For every candidate the resulting average
cost changes by at most $s$ times the row error fraction. With these local marks,
approximate the full value by the relaxation and the bounded-degree rule with new
random labels. For fixed accuracy its output value is a bounded local average.
The successive errors in limiting $L^1$ can be made arbitrarily small in the order
marking, relaxation, degree truncation, optimization. The deterministic approximating
limits are Cauchy by the triangle inequality. This proves the proposition.
\end{proof}

\subsection{Removing the convex envelope}
Put $p(s)=s+W(0)-W(s)$. Since $P_n$ are convex and 1-Lipschitz, so is $p$,
and a finite grid gives convergence in expected uniform norm on every compact
price interval. On a fixed matrix, let $J_n(d)$ be the minimum mean excess of
a mixture of permutations with mean disagreement at least $d$. Finite linear
programming duality and the two active constraints give
\[
 J_n(d)=\sup_{s\ge0}\{sd-P_n(s)\},\qquad
 \text{an optimal mixture uses at most two permutations.}
\]
This includes $d=0,1$ by the supporting lines of the finite polygon. This optimization
is performed separately on each matrix.

Work on the common repair event and $W_n(0)+F_n(1)\le K'$ with $K'=12$.
The latter holds with probability tending to one by Proposition~\ref{prop:radial}
and Lemma~\ref{lem:fallback}. Set $k=\lfloor\sqrt n\rfloor$ and $\eta=n^{-1/8}$.
Split the two permutations in an optimal mixture into cycles of their relative
permutation, including common edges as singletons. Leave cycles with at most
$2k$ rows intact. Divide larger cycles into consecutive blocks of $k$ to $2k$
rows. Choose one parent independently for each block or intact cycle with
the mixture probabilities. Before repair the expected average cost is
$M=W_n(0)+J_n(d)\le K'$, expected disagreement is at least $d$, and
its variance is at most $2k/n$ by the sum of squared block sizes.
The chance of cost at most $M+\eta$ is at least $\eta/(K'+\eta)$,
whereas that of a disagreement shortfall exceeding $\eta$ is at most
$2k/(n\eta^2)=o(\eta)$. A simultaneous success therefore exists.

Each duplicated column must come from a block boundary, since its two
potential rows are adjacent on a cycle. Delete one row per duplication, at most
$n/k$ in all. Delete further agreeing rows until at most $\lfloor n(1-d)\rfloor$
agreements remain, requiring at most $n\eta+1$ further deletions.
Complete the partial assignment forbidding the original optimum, using
Lemma~\ref{lem:patch}. No new agreements are introduced. This proves
\[
 0\le F_n(d)-J_n(d)\le\eta+\omega(1/k+\eta+1/n)
\]
uniformly, including $d=1$, for large $n$. The existence argument applies for
each quota on the same deterministic good event.

At price $S>K'$ the optimizer agrees with the original on at most a fraction
$F_n(1)/S$ by comparison with full disagreement. Delete those agreements and repair
as above. Hence $0\le F_n(1)-(S-P_n(S))\le\omega(K'/S)$.
For $s>S$ the improvement of $sd-P_n(s)$ over the line at $S$ is largest at $d=1$.
Consequently truncating prices at $S$ changes the transform uniformly by at most
$\omega(K'/S)$. The same bound holds for the deterministic transform by first
comparing two fixed caps, passing to their limits and then increasing the higher cap.
Thus $\mathcal F(d)=\sup_{s\ge0}(sd-p(s))$ is continuous, convex and nondecreasing.
We have uniform convergence in probability and, by domination by $F_n(1)$
with bounded second moments, in expected norm. For any randomized assignment,
$\E R\ge\mathcal F(\E d_n)-\E\|F_n-\mathcal F\|_\infty$ by Jensen.
The reverse comparison $G_n\le\E F_n$ completes the convergence.
Since $\mathcal F(0)=0$ and $\mathcal F(d)\ge d^3/34^2$ for $d>0$,
convexity gives strict increase. This proves Theorem~\ref{thm:uniform}.

\paragraph{Transfer.}
For the class of Theorem~\ref{thm:transfer}, $cF_n^Y$ converges to the same curve
uniformly in probability. Under its additional mean hypotheses both deterministic
mean curves converge uniformly after rescaling. Convergence of the nonnegative
endpoint in law and expectation gives uniform integrability, hence convergence
of $cF_n^Y$ in expected uniform norm as well.

%% file: parts/fields.tex
\section{Identifying the price limit on the Poisson tree}\label{sec:fields}
The next argument identifies the value from Proposition~\ref{prop:priceexist}.
A coupling between the old and the new optimizers is needed. Aldous and Percus~\cite{AldousPercus2003} give the three fields and the two
insertion tests. We use the update of Pagnani, Parisi and Ratiéville
\cite[eqs.~(19)--(22)]{PagnaniParisiRatieville2003}. The old winner contributes
$\xi_i+s-v_i$ because retaining that edge costs an additional $s$.
With $(X,Y,Z)=(x,f,v)$ the printed $\xi_i-(Z_i+\lambda)$ in
\cite[p.~3 of arXiv v2]{AldousPercus2003} and
\cite[eq.~(96)]{AldousBandyopadhyay2005} has the opposite multiplier sign.
Our sign agrees with the retention test $w+s<v_1+v_2$. See also
D'Ambrosio~\cite[Sections~12 and~14.2]{DAmbrosio2026} for the
two tree certificates and the sign comparison. We draw no
conclusion about the implementation of the earlier simulations.
In this section $\xi_i$ denotes a Poisson point and $f$ a scalar field. Neither
denotes the chart variable used in the finite proof.

\subsection{The original mark}
We recall the bivariate uniqueness property of the logistic recursion
\cite{BanLog}. Write $L(x)=(1+\eu^{-x})^{-1}$, $\ell(x)=1-L(x)$ and
$\mu(dx)=L(x)\ell(x)\,dx$. Applying $\min_i(\xi_i-x_i)$ to independent
logistic child marks at rate-one Poisson points preserves this law since
$\exp(-\E(t+x)_+)=\ell(t)$.
For completeness suppose two logistic fields solve the bivariate recursion
on the same Poisson points with independent child pairs. For their equal-threshold
joint survival $j(t)$ let $d(t)=\ell(t)-j(t)\ge0$.
Taking the void probability for the union of the two forbidden sets gives
\[
 j(t)=\ell(t)\exp\{-\int_{-t}^\infty d(y)\,dy\},\qquad
 d(t)\le\ell(t)\int_{-t}^\infty d(y)\,dy .
\]
Multiplying the inequality by $L(t)$ and integrating yields equal integrals,
since $\int_{-y}^\infty L(t)\ell(t)\,dt=L(y)$ and $d\le\ell$.
The inequality is strict wherever the inner integral is positive. Hence $d=0$
and the two coordinates coincide almost surely.

In a recursive tree realization the original message is therefore a
measurable function of the length tree. Indeed, make two conditionally independent
copies of all original fields given all lengths. The unconditioned descendant
branches with their upward fields are independent. Consequently this conditional
resampling factors over branches, and the two root messages solve exactly the
bivariate recursion just treated. Their conditional law must be a point mass.
Equivalently this is the endogeny assertion of \cite{BanLog}.

\subsection{Two further fields}
At a vertex let $(\xi_i)$ be a rate-one Poisson process on $(0,\infty)$ and attach independent copies $(x_i,f_i,v_i)$ of a triple, independently of the process. Set
\begin{equation}\label{rde}
 x=\min_i(\xi_i-x_i),\quad J=\arg\min_i(\xi_i-x_i),\quad
 v=\min_i(\xi_i-f_i),\quad
 f=\min\{\xi_J+s-v_J,\min_{i\ne J}(\xi_i-f_i)\}.
\end{equation}
Require equality in law with the input triple, $v\le f$, and $x$ standard logistic with law $\mu$ and CDF $L(x)=1/(1+e^{-x})$. All fields below have finite moments. Write $U=f-x$ and $V=v-x$ for \emph{unscaled} increments.

\begin{lemma}\label{exist}
For each $s\ge0$ there is such a solution with uniform exponential tail bounds on $f,v$, independent of $s$. Along any sequence of these solutions with $s\downarrow0$, $(U,V)\to(0,0)$ in probability.
\end{lemma}
\begin{proof}
First clip the outputs $v,f$ to $[-D,D]$ for $D>0$, leaving $x$ unchanged. The set of probability laws with the required first marginal and ordered clipped fields is compact convex in the weak topology. The map is continuous. For bounded marks only finitely many points can matter with arbitrarily high probability, the logistic minimum is a.s. unique, and the probability that a point beyond $K$ has $\xi_i-x_i$ below a fixed level tends to zero uniformly. The logistic marginal is fixed by the Poisson void formula. Apply Schauder--Tychonoff.

Put $I(t)=\E(t+f)_+$ and $a=I(0)$. The unclipped output $f$ lies between the first and second smallest $\xi_i-f_i$ since at most one candidate is raised. Hence for $|t|<D$,
\[
 e^{-I(t)}\le\PP(f>t)\le(1+I(t))e^{-I(t)},\qquad \PP(v>t)=e^{-I(t)}.
\]
As $I'(t)=\PP(f>-t)$ a.e., for $0<t<D$,
\[
 (e^{-I(-t)})'=e^{-I(-t)}I'(-t)\le I'(t)(1+I(t))e^{-I(t)}.
\]
Integration gives $1-e^{-a}\le(a+2)e^{-a}$, bounding $a$ uniformly. Now $I(t)\ge a+te^{-a}$ for $0<t<D$, giving a uniform exponential upper tail. The lower tail follows from $\PP(v\le-t)\le I(-t)$. Pass to a subsequence as $D\to\infty$. Uniform exponential tails justify removing distant Poisson points by a first moment bound, first cutting off the candidate scores at a large level. The integration above is over $[0,D]$ with $I(-D)=0$.
For the negative tail use $I(-t)=\int_t^\infty\Pr(f>v)\,dv$.
The same argument permits $s\downarrow0$.

Conditional on $x$, the winner has child type $y$ with kernel
\[
 K(x,\dd y)=\ind_{\{y>-x\}}\,\mu(\dd y)/L(x).
\]
Its other marks have their conditional law given $y$. The remaining points are independent with scores $x+r$, $r>0$, and type intensity $\ind_{\{y>-x-r\}}\mu(\dd y)\dd r$, with the same conditional marks. This follows by ordering the marked Poisson process by score. The measure $\nu(\dd x)=2L(x)\mu(\dd x)$ is reversible for $K$.

At $s=0$ we have $0\le f-v\le f_J-v_J$. Average with the parent type sampled from $\nu$ to get equality a.s. If $\PP(U>V)>0$, some real $a$ and bounded set of types have positive probability of $V<a<U$ with a fixed positive clearance. Sample a sufficiently large parent type, so both the winner and another point with a sufficiently small positive gap can independently have marks in this set with positive probability. Then the other point gives score $x+r-U_i<x-V_J$. This forces $f-v<f_J-v_J$, a contradiction. Thus $f=v$. Its marginal is logistic since its survival is $e^{-I(t)}$ and $I'(t)=e^{-I(-t)}$, so $e^{-I(t)}+e^{-I(-t)}=1$ by differentiation and the boundary values. Now $x,f$ solve the logistic bivariate recursion on the same innovations. The bivariate argument gives equality. Every subsequential limit is thus diagonal.
\end{proof}

\subsection{Symmetric matching and dual witnesses}
Use the usual recursive tree construction of Aldous~\cite{Aldous2001}. At a finite depth start with independent triples of the fixed law and compute towards the root. Adding a boundary generation preserves the joint
product law of the previous inputs by the fixed point and disjoint innovations.
Thus the retained coordinates are projectively consistent, giving all
child-to-parent messages without any assertion of convergence on a common
tree as the boundary recedes. Compute reverse messages from the other neighbours by the same recursion, omitting the receiving neighbour. In the intensity measure of a distinguished incident edge of length $w$, the two incoming half trees are independent copies with measure $\dd w$ times their product law. This follows from the Poisson insertion formula at the root. Reverse messages are determined recursively from these two copies and the joining edge. Taking a root of either color with equal probability, the edge-rooted law is invariant under interchanging endpoints. The countably many omitted-neighbour recursions are well-defined: along an outward path each update has at most one exceptional input from the parent, and the other candidate minima exist by local finiteness of the score process. These statements also hold for any finite collection of the induced marks, by finite-depth consistency. This exchange identity permits summing over all incident edges and then exchanging endpoints for nonnegative or integrable functions. It follows by applying the Poisson insertion formula to entire independently marked branches at the root, so no independence of overlapping rooted neighbourhoods is presumed.

Select the original matching by minimizing $w-x_{\rm in}$ at each vertex. Across a distinguished edge it is selected iff $w<x_1+x_2$, which is symmetric. Give the edge length $c=w+s$ if selected and $c=w$ otherwise. For each directed message use $v$ when the omitted edge is original and $f$ otherwise. These effective messages $m$ satisfy
\[
 m_{i\to j}=\min_{k\ne j}(c_{ik}-m_{k\to i}).
\]
Indeed, in the first case no other incident edge is original. In the second case the minimizing original neighbour in the deleted tree is still the original neighbour, and sends $v$. Hence the new minimizing choices for $c_{ij}-m_{j\to i}$ form a perfect matching by the same symmetric test. Ties have probability zero by the edge insertion formula since the edge length would have to equal one of two sums of independent-side marks, possibly shifted by $s$.

At each vertex let $a,b$ be the first two scores for the new length and let $\alpha=(a+b)/2$. These are integrable. Indeed, compared with the process $w-f_{\rm in}$, one point has been raised, so the first three of that process bound both scores. Poisson void probabilities and the field tails give integrability. For a selected edge $ij$, $c_{ij}=a_i+b_j=a_j+b_i$. For any other edge $c_{ij}\ge b_i+a_j$ and $c_{ij}\ge b_j+a_i$. Thus $\alpha_i+\alpha_j\le c_{ij}$ with equality on selected edges. The same construction applies to the original matching. In both constructions the selected length is integrable since it equals a sum of two integrable vertex potentials on a perfect matching, and edge exchange makes the root and its partner identically distributed. By edge exchange the mean new length at the root is $2\E\alpha$, and every invariant matching costs at least this, provided its coupling with the potentials is jointly invariant under incidence reversal. Projection below avoids any such extra coupling hypothesis.

Write $W_{\rm tree}(s)=2\E\alpha$, $q_s$ for the probability the root changes and $R_s$ for the increase in mean original length. Then
\begin{equation}\label{q}
 0\le R_s\le s q_s,\qquad
 q_s=\E\pl{f_1+f_2-(x_1+x_2)_+}\le 2\E U_+ .
\end{equation}
The inequalities use the old and new dual bounds, compared on the two matchings. The formula integrates the lengths of new edges absent from the old matching, using two independent triples.

In particular the last identity integrates over $w>0$ with $w\ge x_1+x_2$ and $w<f_1+f_2$.
The product law of the two halves holds before imposing either of these tests.

\begin{lemma}[Matching the two optimal values]\label{fixed}
For each fixed $s\ge0$ and each solution above, $W(s)=W_{\rm tree}(s)$
and $q_s$ is a subgradient of $p$ at $s$.
\end{lemma}
\begin{proof}
All projections below use the unmarked length tree, with its root color.
The original matching is observable from this tree by the bivariate argument.
No such measurability is assumed for the charged matching. It suffices
to transfer feasible potentials and fractional loads, in opposite directions.
For a bounded cutoff the intensity measure of a distinguished incident edge
is finite. A function of its doubly rooted tree may be approximated in $L^1$
of this measure by bounded local functions: increase the depth and length cutoff,
using conditional expectations on the increasing neighborhood sigma fields.
They generate the rooted length tree since every finite edge has finite length
and local orders can be recovered from the lengths. Symmetrize by averaging under
edge reversal if needed. Auxiliary labels, when needed, are sampled independently of the fields and lengths.
A local function is evaluated arbitrarily within its
bounds on finite neighborhoods containing cycles. Such neighborhoods disappear
in the local limit.

\paragraph{Dual projection.}
Clip $\alpha$ to $[-D,D]$. This preserves feasibility because costs are
nonnegative: if a coordinate is raised to $-D$, the other is at most $D$.
Write $a_o$ for the clipped value at the root and $\bar a_o$ for
its conditional expectation given the full observable rooted tree.
For any bounded observable doubly rooted test $\phi$,
\[
 \E\sum_{v:\,w_{ov}\le2D} a_o\phi(o,v)
 =\E\left[\bar a_o\sum_{v:\,w_{ov}\le2D}\phi(o,v)\right].
\]
The sum of tests is root-observable and integrable by the finite mean
cutoff degree. Thus $\bar a_o$ also gives the projection under incident
edge intensity: the degree bias is already in the sum, which runs over
all such edges before any partner selection. Apply exchange at the
other endpoint. The projected constraints follow by conditional
expectation, since the original matching and hence the penalized costs
are observable. Longer edges are automatic.

\paragraph{Original local marks.}
First take price zero and use the original potentials. Projected clipped
potentials can be approximated in rooted $L^1$ by bounded local functions
taking values in $[-D,D]$. The same holds in degree-weighted $L^1$ at
cutoff $2D$ by degree truncation. The finite optimal average is bounded
below by twice the empirical vertex mean of these functions minus the sum of
positive constraint violations divided by $n$. By Lemma~\ref{lem:local}
this loss can be made arbitrarily small, first fixing $D$, then choosing
the approximation. Let $D\to\infty$ to get $W(0)\ge W_{\rm tree}(0)$.

Conversely, for any fixed $K$ approximate the original matching indicator
on edges of length $\le K$ in edge $L^1$ by symmetric local zero-one tests
(threshold at $1/2$). Drop all candidate edges touching any vertex of
load greater than one. This is local and leaves a partial matching.
On the tree its expected number of deleted edges per root is bounded by a
constant times the indicator error: for load $l\ge2$, $l\le2(l-1)$
and the excess is bounded by the incident error count. Use exchange to count
both ends. The resulting tree rule misses an arbitrarily small fraction of
the original matching for large $K$ and sufficiently accurate approximation.
Its expected cost per root is at most $W_{\rm tree}(0)$ plus $K$ times
the expected number of false positives. Transfer to finite matrices by
Lemma~\ref{lem:local}. Complete by Lemma~\ref{lem:patch}, making the extra cost
arbitrarily small. This gives $W(0)\le W_{\rm tree}(0)$. Moreover, for each
tolerance, choosing the cost and repair errors sufficiently small forces
the finite partial rule to agree with the actual optimum on all but that
fraction of rows in expectation for large $n$, by the fixed-distance lower
bound as in Proposition~\ref{prop:priceexist}. We use the vanishing
failure assertion with a fixed positive endpoint, since a fixed confidence
level would not suffice. The same rule approximates
the tree indicator and the actual finite optimum.

\paragraph{Local convergence with the original marks.}
For bounded observed neighborhoods, mark errors on a vanishing fraction of
vertices affect only a vanishing fraction of roots in the approximation limit.
Count unmatched vertices as errors on both sides. If a uniformly rooted
vertex has error probability $p$, the probability of a neighbor with an error
is at most $\E[\deg_K(\mathrm{root})\one_{\{\mathrm{error\ at\ root}\}}]$
by edge exchange on the tree or double counting in the finite graph. Here
$\deg_K$ counts incident edges of length at most the fixed cutoff $K$.
This is $O_K(\sqrt p)$ by the degree second moment. Keep observation cutoff and radius fixed while the approximation
errors go to zero. Repeat with the enlarged error event a fixed number of times. Thus Lemma~\ref{lem:local} transfers
the marked local averages by approximation, including
edge sums by degree truncation. Applying the preceding dual argument
at price $s$ proves $W(s)\ge W_{\rm tree}(s)$.

\paragraph{Primal projection.}
For $w\le K$ project the perturbed matching indicator to the observed
doubly rooted tree under edge intensity. These are symmetric fractions.
Their sum at the root equals the conditional expectation of the truncated
matching load by the same root test argument. Thus the sum is at most one,
and the expected deficit is the tail probability of the selected length.
Before truncation the expected cost of this matching at any other
price $t\ge0$ is $W_{\rm tree}(s)+(t-s)(1-q_s)$, since the retained
fraction in expectation is $1-q_s$. Deleting long edges can only
decrease the $t$-cost, and projection preserves its truncated mean.
Approximate the fractions by symmetric local functions in $[0,1]$ in edge $L^1$.
The resulting errors in the mean overload and deficit are bounded by
the approximation error, and in the cost by $(K+t)$ times that error.
Transfer those statistics to the finite graph as above.

Trim at overloaded vertices in turn. Total mass lost is at most the initial
sum of overloads over both sides since later trimming can only reduce loads.
For every $\eta>0$, choosing $K$ large and approximation error sufficiently
small gives, with probability tending to one, mass at least $(1-\eta)n$
and average cost at most $W_{\rm tree}(s)+(t-s)(1-q_s)+\eta$.
Scale to mass $\lfloor(1-\eta)n\rfloor$. An integral matching of this
size costs no more by bipartite min-cost flow integrality (unit vertex
capacities and integral supply). Patch using Lemma~\ref{lem:patch}, with
surcharge bounded by $t$, then let $\eta\downarrow0$. Thus
$W(t)\le W_{\rm tree}(s)+(t-s)(1-q_s)$. Taking $t=s$ proves equality,
and subtracting from $t+W(0)$ gives the asserted subgradient.
\end{proof}

\input{parts/invariant}

%% file: parts/invariant.tex
\subsection{The whole-tree disagreement problem}\label{sec:invariant}
On the PWIT, spatial invariance means symmetry under reversal of the oriented
incidence measure, including the matching marks
\cite[Definition~10]{Aldous2001}. Write $M_0$ for the observable optimum
constructed above and $w(M)$ for the length of the partner edge at the root.
Allow any additional randomness compatible with spatial invariance.

\begin{theorem}\label{thm:whole}
For $0\le d\le1$, over spatially invariant perfect matchings whose root
partner differs from that of $M_0$ with probability at least $d$,
\[
 \min_M \E w(M)=\zeta(2)+\mathcal F(d).
\]
The minimum is attained at disagreement exactly $d$. In particular a matching
of disagreement $x$ has excess at least $x^3/81$.
\end{theorem}
\begin{proof}
Use colors independent of the marks, assigning the root a fair color and
alternating thereafter. The projected clipped potentials in Lemma~\ref{fixed}
depend only on this observable tree. Their inequalities hold simultaneously
on all edges at the root by restriction to successive bounded lengths.
The matching $M_0$ is an equivariant function of the lengths, so adding it
preserves the exchange identity. Test the projected inequalities on $M$,
exchange the ends of the matched edge and remove the clip by integrability.
For every $s\ge0$ this gives
$\E w(M)+s(1-x)\ge W(s)$, including the trivial infinite-mean case.
Take the supremum after subtracting $W(0)=\zeta(2)$. For each fixed $x>0$,
Theorems~\ref{thm:uniform} and~\ref{thm:finite} imply
$\mathcal F(x)\ge a x^3$ for every $a<1/81$.

For attainment root the finite bipartite instance uniformly among both sides.
Mark the edges of the optimum and of a least-cost assignment meeting quota $d$.
Their expected root costs are uniformly bounded by the radial and derangement
bounds. Pass to a joint subsequential limit on finite-depth neighborhoods at
integer length cutoffs. Indeed the unmarked neighborhoods converge by
Lemma~\ref{lem:local}, their sizes are tight, and each bounded-size neighborhood
allows finitely many binary markings. Use ordered lengths to label neighbors.
Ties and cutoff atoms have zero probability in the unmarked limit, so restrictions
are consistent and a diagonal subsequence gives marks on the whole tree.
Incidence reversal passes first for bounded continuous local tests at fixed
cutoff by the second moment of the cutoff degree, then for measurable tests by
generation. Each marking has root load at most one. The chance of no partner
by cutoff $K$ is $O(1/K)$ by Markov's inequality. Thus the root has a partner
almost surely. Reversal propagates this assertion to all neighbors at each
bounded cutoff and hence, by iteration, to every vertex.
The already established local convergence of the original marked marginal
at price zero (Lemma~\ref{fixed}) identifies its law along this subsequence
as well. Its mark is the measurable function $M_0$ of the underlying tree,
so this identity holds also in the joint limit. For local tests one may
first bound the neighborhood size, approximate on each shape by length
boxes with null boundary for the limiting incidence measure, and symmetrize. Agreement can be tested at cutoff $K$ with error $O(1/K)$, so the
second disagreement $x$ is at least $d$. Truncating root costs and passing to
the limit gives mean at most $W(0)+\mathcal F(d)$ by Theorem~\ref{thm:uniform}.
The lower bound and strict increase of $\mathcal F$ force equality and $x=d$.
\end{proof}

For the finite hard constraint, every minimizing assignment overshoots its
quota by $o(1)$ in mean, even taking a supremum over quotas and minimizers.
Indeed $F_n(d)=F_n(x)$ at its realized disagreement $x\ge d$, so
$\mathcal F(x)-\mathcal F(d)\le2\|F_n-\mathcal F\|_\infty$.
Use uniform continuity of the inverse and boundedness.

%% file: parts/asymptotic.tex
\section{The small-price limit}\label{sec:small}
\subsection{A bound from a close second choice}
Write $\delta=\sqrt s$, $b=\max(\delta,\E U_+)$ and $A=U/b$, $D=V/b$ for $s>0$. By Lemma~\ref{exist}, $b\to0$. This choice of scale will avoid assuming a square-root law.

\begin{lemma}\label{tail}
For absolute constants and all small $s$,
\[
 \PP_\nu(U>2t)\le C sb/t^3,\qquad 32b\le t\le1.
\]
Here the subscript changes only the marginal of the parent type from $\mu$ to $\nu$. Under $\mu$, the pairs $(A,D)$ are uniformly integrable as $s\downarrow0$ and hence tight. Every weak limit under $\nu$ has positive $A$ tail $O(z^{-3})$.
\end{lemma}
\begin{proof}
By the old dual bound, $R_s$ is exactly the expected original dual slack on the new edge, with the original potentials evaluated on the full tree. Insert an edge joining types $x,y$ with length $w=x+y+r>0$ and $r>0$. Write $G_x,G_y$ for the gaps between first and second original scores \emph{on the two sides before insertion}. This edge is absent originally. Its original dual slack after insertion is
\[
 r-\tfrac12(\min(r,G_x)+\min(r,G_y)).
\]
It is newly selected precisely when $r<U_x+U_y$.

Consider $U_x>2t$, $\max(1,1-x)\le y\le\max(1,1-x)+1$, $t/2<r<t$.
At the second endpoint, given its type $y$, we claim conditional probability at least $c t$ of $G_y\le t/4$ and $U_y\ge-t/4$. For the second inequality it suffices that $V_y\ge-t/4$. Require the winning child to have $U_i\le t/4$, which has probability at least $1-8b/t$ because $L(y)\ge1/2$. Among other children of score $y+a$, $a>0$, forbid all with $U_i>t/4+a$. Their intensity is at most $\E(U-t/4)_+\le b$. Require at least one with $0<a<t/4$ and $U_i\le t/4$. Their intensity is at least $(t/4)(1/2-4b/t)$. These Poisson restrictions are disjoint and independent of the winning child. The stated event follows from $v=\min_i(\xi_i-f_i)$.
On this event the new edge is selected and has slack at least $t/8$. The $y$ interval has $\mu$ mass at least $c L(x)$ also for negative $x$. Integrating the slack first over $r$ and then the endpoint marks gives
\[
 c t^3\PP_\nu(U>2t)\le R_s\le 2sb
\]
by \eqref{q}.

For any event with conditional probability $p(x)$, its $\mu$ probability satisfies
$\int p\dd\mu\le u+\int p\dd\nu/(2u)$ by splitting at $L(x)=u$.
Thus $\PP_\mu(A>z)\le C z^{-3/2}$ for $64\le z\le 2/b$, since $s\le b^2$.
For $U>2$, the probability is $O(b^{3/2})$ and the uniform fourth moment yields $\E[U_+\ind_{\{U>2\}}]/b=O(b^{1/8})$. This proves uniform integrability for the positive part.
For the negative tail, the winner and the remaining Poisson points give
\[
 \PP_\mu(D<-z)\le\PP_{\mu K}(A>z)+b\E_\mu(A-z)_+ .
\]
Here $\mu K$ has density $-\log(1-L(y))$ relative to $\mu$, so its integral on small probability events is uniformly small. In fact this density belongs to $L^4(\mu)$. By H\"older the
first probability is $O(z^{-9/8})$ up to $2/b$. For the part above $2/b$ we give a separate moment estimate.
The integral of the second term over $z>0$ is $b\E A_+^2/2=o(1)$.
Indeed for $z\le2/b$ use the $O(z^{-3/2})$ tail, giving $O(\sqrt b)$
after multiplication by $b$. For $U>2$, the eighth moment and
$\Pr(U>2)=O(b^{3/2})$ give $b^{-1}\E[U^2\ind_{\{U>2\}}]=O(b^{1/8})$.
For the first term above $2/b$ one can directly use H\"older with exponents
$16,16,8/7$ on the density, $U_+$ and the exceptional indicator:
$b^{-1}\E_{\mu K}[U_+\ind_{\{U>2\}}]=O(b^{5/16})$.
These bounds give uniform integrability along $s\downarrow0$ by the integrated
tail criterion. Use $A\ge D$ for the other two tails. The last tail statement follows from the displayed $\nu$ bound at fixed large $z$.
\end{proof}
\subsection{Projection on the stationary type measure}\label{projection}
Along any sequence $s\downarrow0$, pass to a weakly convergent subsequence for $(x,A,D)$ under $\mu$ with $s/b^2\to\theta\in[0,1]$. Let $h_s(x,z)$ and $g_s(x,z)$ denote the conditional survival functions of $A$ and $D$. Put $\eta=s/b$ and
\begin{align*}
 J_s(x,z)&=\int_0^\infty\PP_\mu\{y>-x-bt,\ A>t-z\}\dd t,\\
 T_s(x,z)&=\exp(-bJ_s(x,z)).
\end{align*}
Here $(y,A)$ is a fresh child. $T_s$ excludes competitors below the test level. With $K$ acting on the type coordinate, the exact identities for almost every $z$ are
\begin{equation}\label{surv}
 h_s(z)=T_s(z)K[1-g_s(\eta-z)],\qquad
 g_s(z)=T_s(z)K[1-h_s(-z)] .
\end{equation}
Using almost every $z$ bypasses any atoms at the winner. These identities follow by conditioning on the original minimum: the winning candidate contributes $\eta-D_J$ to $A$, or $-A_J$ to $D$. All other candidates contribute their scaled score gaps minus their $A_i$ to both.

\begin{lemma}\label{collapse}
In the weak limit the two conditional marginal laws are independent of the type. The limit of $A$ has survival $H$, and the limit of $D$ is its reflection. Moreover in distributions on $\R$,
\begin{equation}\label{theta}
 \theta H'(z)=\tfrac23[(1-H(z))M(z)-H(z)M(-z)],\qquad
 M(z)=\int_z^\infty H(t)\dd t .
\end{equation}
\end{lemma}
\begin{proof}
On compact $z$ ranges $J_s\le |z|+1$. For every continuity level of the limiting marginal, the corresponding conditional tails converge weakly against bounded continuous functions of $x$, and hence against all $L^1(\mu)$ tests by density and boundedness. This still holds for moving levels tending to a continuity point, by squeezing. Take a countable subsequence of prices and discard the union of the null sets of exceptional levels, including their translates and reflections as needed. In particular $K$ applied to those tails converges pointwise for each finite $x$. Any further use of $K$ after such a pointwise limit is justified by bounded convergence. Passing in \eqref{surv} for a.e. $z$ gives $h(z)=K^2 h(z)$ and $g(z)=K[1-h(-z)]$. In the coordinate $u=L(x)$ the kernel chooses a point uniformly on $[1-u,1]$. Thus $K^2$ dominates half of Lebesgue measure restricted to $[1/2,1]$, so bounded harmonic functions are constant by oscillation contraction. This proves the marginal assertion; independence of the two fields from each other is neither claimed nor needed.

By uniform integrability and the atomless type marginal, for every fixed $x,z$,
$J_s(x,z)\to L(x)M(-z)$, also along converging levels. Indeed truncate the integral at large $t$, apply weak convergence away from the at most countably many exceptional levels, and control the rest by $\E(A-T+z)_+$ for cutoff $T$. Substitute the second identity in the first and subtract $K^2 h_s(z-\eta)$ to obtain
\begin{align*}
 h_s(z)-K^2 h_s(z-\eta)
 &=(T_s(z)-1)K^2h_s(z-\eta)\\
 &\quad+T_s(z)K\{(1-T_s(\eta-z))(1-K h_s(z-\eta))\}.
\end{align*}
Integrate against $\nu$, divide by $b$ and test against a smooth compactly supported function of $z$. The left side converges to $\theta H'$ by stationarity and translation of the test function, since $\eta/b=s/b^2$. Dominated convergence applies on the right by the compact bounds, the pointwise kernel convergence and $(1-T_s)/b\le J_s$. Each rate averages to $\int L\dd\nu=2/3$, giving \eqref{theta}.
\end{proof}

\paragraph{Ruling out the wrong scale.}
If $\theta=0$, then $\E A_+=1$ eventually, so $M(0)=1$ by uniform integrability. The proof of Lemma~\ref{tail} gives $\PP_\nu(A>z)\le C(s/b^2)z^{-3}$ at any fixed $z>64$ for small $s$. Hence the positive support in the limit is bounded. Yet \eqref{theta} gives $H(z)=M(z)/(M(z)+M(-z))$ a.e. on $z\ge0$, where $M(-z)\ge1$. Thus $M'\ge-M$ there and $M$ cannot vanish at a finite point. This rules out $\theta=0$, proving $b=O(\delta)$ along all such sequences.

Consequently the projection proof applies directly with $b=\delta$ throughout (the compact bound becomes $|z|+O(1)$). It gives \eqref{ode} in distributions. Its right side is locally bounded, hence $H$ is absolutely continuous locally and then continuously differentiable. The limit cannot be concentrated at a point because its survival function is continuous. Both tails are $O(|z|^{-3})$ since the positive tail has this bound, $A\ge D$ and the limiting $D$ has the reflected law. In particular $M(0)>0$ because stochastic domination over its reflection excludes support wholly on the negative side except for a mass at zero.

\subsection{A first integral and a comparison argument}\label{sec:unique}
We now show uniqueness in the class of Theorem~\ref{thm:coeffmain}, without a tail
expansion. Write $r=2/3$, $t=\sqrt r\,z$ and, for $t\ge0$, put
\[
 X=\sqrt r M(z),\quad Y=\sqrt r M(-z),\quad h=H(z),\quad k=H(-z).
\]
Derivatives in this subsection are in $t$. We have
\begin{equation}\label{eq:four}
 X'=-h,\qquad Y'=k,\qquad h'=X-(X+Y)h,\qquad k'=(X+Y)k-Y.
\end{equation}
This is exactly D'Ambrosio's system~\cite[(40)]{DAmbrosio2026}
with $(P,Q,v)=(X,Y,t)$. The first integral and comparison below
are common to the two arguments.
By direct differentiation $(hk-XY)'=0$. The tails imply $X=O(t^{-2})$,
$Y=O(1+t)$ and $h\to0$, so
\begin{equation}\label{eq:integral}
 hk=XY,\qquad X(0)=Y(0)=h(0)=k(0)=a.
\end{equation}
Indeed $X(0)=Y(0)$ and $h(0)=k(0)$ and the values are nonnegative.
If $a=0$, uniqueness of the polynomial initial value problem forces the zero
solution, whereas $k(\infty)=1$. For every finite $t\ge0$, $X>0$:
a zero of $X$ forces $h=0$, and the linear subsystem in $(X,h)$ with coefficient
$X+Y$ fixed along the solution would vanish also at zero. Moreover $k\ge a>0$
and $Y>0$, so $h>0$ by \eqref{eq:integral}.

In fact $X'/X=-Y/k\le-Y$ and $Y(t)\ge a(1+t)$, so $X$ decays
at least at a Gaussian rate. The same is true of $h=XY/k$ since
$Y\le a+t$, $k\ge a$. The other tail satisfies
\[
 1-k(t)=\int_t^\infty X(v)\exp\Big(-\int_t^v(X+Y)(w)\,dw\Big)\,dv
\]
by the linear equation for $1-k$. These are tails of the limiting
solution only.

Put $u=k/Y$. The first integral gives
\begin{equation}\label{eq:cooperative}
 X'=-X/u,\qquad Y'=uY,\qquad u'=u(X+Y)-1-u^2,\qquad (X,Y,u)(0)=(a,a,1).
\end{equation}
On any common interval of positivity, increasing $a$ increases all three
variables in the weak order. Indeed the difference satisfies a linear system
with nonnegative off-diagonal entries by averaging the Jacobian on the
segment between solutions. On each compact interval add a scalar multiple
of the identity to make the diagonal nonnegative too, and apply successive
integration after the corresponding exponential rescaling.
For $a_2>a_1$, $Y_2/Y_1\ge a_2/a_1$ by integrating $u_2-u_1\ge0$.
In particular $k_2/k_1\ge a_2/a_1>1$, impossible as both tend to one.
This gives uniqueness. It also shows $k(t)/a$ is nondecreasing in the
starting value whenever the two trajectories remain positive.

\subsection{Response by addition and by replacement}
All subsequences now give the same limiting law of $(x,U/\delta)$, with independent coordinates. By \eqref{q}, uniform integrability and the absence of an atom at $x_1+x_2=0$,
\[
 \frac{q_s}{\delta}\longrightarrow
 \PP(x_1+x_2>0)\E(A_1+A_2)_+
 =\tfrac12\int_\R H(z)H(-z)\dd z=B.
\]
Here $A_i$ are independent with tail $H$. For negative $x_1+x_2$ the scaled positive part in \eqref{q} vanishes in the limit, whereas for positive sum it is $(A_1+A_2)_+$. The integral counts the length of the interval $(-A_2,A_1)$. 
As a check on signs and normalization, count removed old edges instead. Under
edge insertion an old edge has $0<w<x_1+x_2$. It is retained precisely for
$w<v_1+v_2-s$ within that interval. Thus
\[
 q_s=\E\left[(x_1+x_2)_+-(v_1+v_2-s)_+\right]_+ .
\]
Dividing by $\delta$ is justified by the negative-tail estimate in
Lemma~\ref{tail}, since the quotient is bounded by
$(-V_1/\delta)_++(-V_2/\delta)_++\delta$.
The limiting reflection for $V/\delta$ gives the same integral $B$.
This test charges the other old edges too. Changing just the tested edge
would miss the perturbation of both endpoint fields.

At almost every price $s$ the convex function $p$ has derivative $q_s$
by Lemma~\ref{fixed}. Since $p(0)=0$ and $p$ is Lipschitz, integration yields
$p(s)\sim(2B/3)s^{3/2}$. We have $B>0$ by positivity near zero.
For the dual formula of Theorem~\ref{thm:uniform}, $p(s)/s$ is nondecreasing.
For small $d$ the maximizing price is $O(d^2)$, since $p(s)\ge(B/3)s^{3/2}$
near zero and $p(s)/s$ stays bounded below away from zero thereafter.
Substituting $s=d^2 v$ gives uniform convergence of the scaled objective on
bounded $v$ to $v-(2B/3)v^{3/2}$, with maximum $1/(3B^2)$ at $v=B^{-2}$.
This proves the analytic assertion of Theorem~\ref{thm:coeffmain}.

\paragraph{Consequences for finite optimizers.}
The two observable responses have corresponding iterated limits. For the
set $\mathcal O_n(s)$ of all optimizers at price $s$,
\[
 \lim_{s\downarrow0}\limsup_{n\to\infty}
 \E\max_{\pi\in\mathcal O_n(s)}
 \left(\left|\frac{d_n(\pi)}{\sqrt{s}}-B\right|
 +\left|\frac{R(\pi)}{s^{3/2}}-\frac B3\right|\right)=0.
\]
Indeed every disagreement is a subgradient of $P_n$ at $s$, between the
two secant slopes with endpoints at $(1\pm\epsilon)s$ and $s$, for
$0<\epsilon<1$. At fixed $s$ the two slopes converge in $L^1$ to those
of $p$. Dividing by $\sqrt s$, then sending $s\downarrow0$, brackets the
normalized response by the two slopes of $(2B/3)v^{3/2}$ adjacent to
$v=1$ with the same step $\epsilon$. Both tend to $B$ as $\epsilon\downarrow0$.
Now use $R(\pi)=s d_n(\pi)-P_n(s)$.

For clarity about moving quotas, write
$e_n=\E\|F_n-\mathcal F\|_\infty+\|G_n-\mathcal F\|_\infty$.
If $0<b_n\le c_n\to0$ and $e_n=o(b_n^3)$, then
\[
 \E\sup_{b_n\le d\le c_n}|F_n(d)/d^3-\kappa|
 +\sup_{b_n\le d\le c_n}|G_n(d)/d^3-\kappa|\to0.
\]
The left side is bounded by $e_n/b_n^3+
2\sup_{0<d\le c_n}|\mathcal F(d)/d^3-\kappa|$.
This estimate loses a factor $b_n^{-3}$. Section~\ref{sec:collision-comparison}
avoids the need for a rate on $e_n$ by comparing the priced values directly.

\subsection{Integer enclosure of the coefficient}\label{sec:enclose}
Let $I(t)=\int_0^t X(v)Y(v)\,dv$. Then $B=I(\infty)/\sqrt r$ by
\eqref{eq:integral}. Thus $I(\infty)$ is $J$ in
\cite[Theorem~B]{DAmbrosio2026} and $1/(3B^2)=2/(9J^2)$.
The following bounds are obtained by the supplied
integer interval calculation \texttt{paper/checks/enclose.py}. The inputs
$a_- =0.7323228047900$ and $a_+=0.7323228047902$ are exact decimals.
Integrate \eqref{eq:four} from the common initial coordinate $a_\pm$
together with $I'=XY$, $I(0)=0$. The verified endpoints satisfy
\[
\begin{array}{c|c|c|c}
 &k(7)&Y(7)&X(7)\\\hline
 a_-&(0.37,0.39)&(7,8)&(0,10^{-12})\\
 a_+&(1.48,1.49)&(7,8)&(0,10^{-12})
\end{array}
\]
All four coordinates stay positive on both trials through time 7.
Since a survival solution satisfies $a\le k(t)\le1$, the comparison of
$k(t)/a$ at the lower end and of $k(t)$ at the upper end implies
$a_-<a<a_+$. Comparison of $X,Y$ now bounds the true integral through time 7.
For the true solution $XY=-kX'$ and $0<k\le1$, so the remaining integral
is at most $X(7)\le X_+(7)$, where the subscript indicates
the upper trial. This gives
\[
 .64580128546<I(\infty)<.64580128548,\quad
 .5328312353995162<\frac{2}{9I(\infty)^2}<.5328312354118709.
\]

For reproducibility, on a step of length $1/N$, $N=128$, expand all five
unknowns in powers of the fraction of the step elapsed. The coefficient
of order $j+1$ is the coefficient of order $j$ on the polynomial right-hand
side divided by $N(j+1)$. The script uses integer endpoints in units $2^{-200}$
and rounds outwards. It bounds every starting magnitude by $L=9$.
Inductively the absolute coefficients of every exact solution are bounded by
$L(3L/N)^j$: each right-hand side has at most two quadratic products and one
linear term, and each product coefficient has $j+1$ summands.
The geometric majorant proves convergence on a neighborhood of the step,
and the sum solves the initial value problem there by termwise differentiation.
The tail after degree 64 is bounded in each coordinate by
$L(3L/N)^{65}/(1-3L/N)$. A lower bound throughout a step is the starting
lower endpoint plus all negative lower coefficient endpoints minus the
tail. Positivity is checked with this bound at every step. The final
comparisons use integer cross multiplication. This calculation concerns
the differential equation only. The passage from assignments to this
equation was mathematical and is not machine verified.

%% file: parts/window.tex
\section{A comparison at the collision scale}\label{sec:collision-comparison}

Here we work first with square exponential assignment. Write
$P_n(s)=\max_\pi\{s d_n(\pi)-R(\pi)\}$ and put $A_*=2B/3$,
with $B$ as in the coefficient theorem. The two large parameters in this section
are independent: neither is required to exceed a logarithm of the other.

We prove Theorem~\ref{thm:all-window}. The price proof uses Section~\ref{sec:finite}, the fixed-price limit
and its small-price equivalent. The passage from probability to moments
for hard quotas uses Proposition~\ref{prop:integrable-window}.
We first sample enough map paths to see almost all vertices used by
any competitive solution. Opening a cycle costs a fixed amount, so a
small number of errors in the sampled graph is tolerable. Dual
potentials bound the advantage of the open ends. Finally we replace
short consecutive runs by bins whose random graph law has only one
size parameter.

The comparison will be between two \emph{finite} systems with the same real
$L=ns$ and possibly very different $n$. There is no infinite-volume assertion
about the auxiliary optimization below. Its concentration and its dependence on
$L$ alone suffice. The limiting value can then be read off along a slowly
shrinking reference sequence.

\subsection{Scales and a sampled map}\label{sec:sample-window}

Set $h=s^{-1/2}$, $H=n/h$, $L=n/h^2$; thus $H=hL$.
All estimates below concern $h,L$ sufficiently large. We work conditionally on
$U$ of Proposition~\ref{prop:spacings}. Given $U$, generate independent row packets, each consisting
of the diagonal $D_i$, its prefix and the auxiliary image $f(i)$ as in
Section~\ref{sec:probes}. The tree and the map coincide away from the cyclic
points of $f$ under the explicit correspondence of Lemma~\ref{lem:ferrers}.
Neither the tree nor the map has an outgoing step from these points to their
complement. Use independent Poisson processes on $[0,\infty)$, one of rate
$1/(nh)$ for every ordered pair, independently of the entire map construction.
The first point is $nh\xi_{ij}$, including unused dummy variables. A jump
off the tree costs this point plus $nh(-a_{ij})_+$; tree steps cost zero.
All edges in the cycle problem are nondiagonal. The exact value
\[
 V=nhP_n(s)
\]
is the maximum reward on vertex-disjoint directed cycles, allowing the empty
family, with reward $1/h$ per visited vertex minus the costs just specified.
In particular $V/L=P_n(s)/s^{3/2}$. Self arcs in the auxiliary map are not
edges of this problem.

For this section only, $H$ denotes the scale $n/h$, not the survival
function in Theorem~\ref{thm:coeffmain}.
We give some details of probability bookkeeping to make the moving supremum
unambiguous. For fixed tolerances we may exclude one event in $U$ of
probability $o(1)$, common to all prices under consideration. Conditional
on any remaining $U$, call an exception \emph{small} if its probability is
at most $C(L^{-1/2}+h^{-1/2})$. Constants and lower cutoffs on $h,L$ may
depend on all fixed tolerances. Statements with arbitrary fixed accuracy
below always allow such exceptions. Only finitely many parameters are chosen
for a given final accuracy. No rate in the common event is needed.

Use $w,p,Q,\mu$ of Section~\ref{sec:finite}, and $\pi_j=w_j/(n\mu)$.
We may assume $\sup_j|w_j-(1-j/n)|=o(1)$, $n^2\sum p_j^3\le C_0$ and
$n\sum p_j^2\le C_0$ for an absolute $C_0$. These hold on common events
by the uniform and exponential order-statistic bounds of that section and
the law of large numbers (take a deterministic vanishing tolerance).
We use
\[
 w_j/n\le Q(i,j)\le p_j,\qquad \pi Q=\pi,\qquad
 q_n=n\sum_j\pi_j^2\longrightarrow q=4/3 .
\]
In particular the oscillation contraction factor of $Q$ is at most $2/3$
eventually. The empirical mass of any interval of $U$-values of length
$K/h$ is $o(1)$, uniformly for fixed $K$ as $n,h\to\infty$.
Indeed $\log(w_i/w_j)=\sum_{r=i}^{j-1}r S_r/n\le U_i-U_j$ for $i<j$,
so the rank fraction in such an interval is at most
$1-e^{-K/h}+o(1)$. Also the number of cyclic vertices is $\le\epsilon H$
outside a small exception for each fixed $\epsilon>0$. To see this, sum the
probability that independent-row trajectories form simple cycles of length
$r$, counting each starting point. The chance of not repeating through
$r-2$ transitions is at most $C\exp(-c r^2/n)$, uniformly in the start:
at each step use the independent minorization draw from $\pi$ with
probability $\mu$, and apply the binomial lower tail and the uniform
birthday bound to those draws (no-repeat probability maximized by uniform
masses by pairwise averaging). The last return probability to $i$ is
at most $p_i$. Summing over $i,r$ gives $O(\sqrt n)$, as claimed.

\paragraph{Chronological exploration.}
Query distinct rows, following $f$ when the image is fresh and restarting
uniformly on unused labels at a repeat. We may force a fixed number of
additional restarts. Each query exposes the diagonal, prefix and image jointly.
It leaves the whole outgoing Poisson array hidden until the end of that
wave. Coordinates within a row packet need not be independent.
Write $S(t)$ for the first $\lfloor tH\rfloor$ queried vertices.
We record estimates, also valid for an initial interval of fixed length in
this clock followed by fresh restarts as specified below.

Before half the rows have been queried, the conditional mass of a next label
$j$, just before the preceding image is drawn, is bounded by $p_j+2/n$.
Consequently the first $m$ labels have sum of scores $p_j$ at most $C m/n$
except with probability $O(1/m)$: conditional first and second moments
are bounded by $C/n,C/n^2$, so use the martingale second moment.
These estimates apply before the draw, without conditioning on whether
it will cause a restart. Their sum
of $w_j$ is at least $c m$ with the same exception, since the conditional
mean is bounded below (for a uniform unused label any remaining half
suffices; for a followed image use the minorization, or its replacement
by a uniform unused label). More explicitly the unconditional-in-the-step
lower bound is $\sum_{j\ {\rm unused}}w_j^2/n$ before the next draw, with
the current label removed. Constants may be decreased at endpoints.
Stopping when the score bound for the entire block is exceeded, the
conditional chance of a repeat at each step is at most $Cm/n$.
Exponential Markov's inequality for adapted indicators gives at most
$C' m^2/n$ repeats for $m\ge H$, except with probability
$O(1/m)+\exp(-c m^2/n)$, in addition to forced restarts. Here and below
this bound follows by multiplying the conditional factors
$1+p(e^\lambda-1)$ with the indicated one-sided bound $p$; the lower
tail uses $\lambda<0$.

For later use, divide a fixed $O(H)$ run into bins of
$u=\lfloor\tau h\rfloor$ rows, $\tau>0$ fixed. Up to any prescribed
fraction of bad bins, the average in each bin of any finite list of
bounded row or row-prefix tests is within any prescribed tolerance of
its stationary mean, outside a small exception. For a test with conditional
mean $v$ given the row, solve $g-Qg=v-\pi v$ by the centered geometric
series, uniformly bounded by contraction. Add and subtract $g$ at the
observed image. The sum is a bounded-increment martingale plus telescoping
end terms and a bounded error per restart, including the prefix noise
in the martingale. Summing absolute bin errors and dividing by the run
length gives expected martingale contribution $O(u^{-1/2})$, and
$O(1/u+1/h)$ for the other terms on the repeat event. Use Markov's
inequality. This applies in particular to $n\pi_j$, of mean $q_n$, to
$w_j$, and to indicators that the prefix fraction lies in a given fixed
interval. The last means tend to the masses of density $2z$ on $[0,1]$:
the prefix survival at rank $j$ for $i\le j$ is $w_j/w_i$,
and one for $i>j$. Weighting by $\pi_i$ gives limiting survival $1-z^2$.

\begin{lemma}[Coverage]\label{lem:cover-window}
For any $a,e>0$ there is a fixed $A\ge1$ such that, outside a small
exception, \emph{every} family of $r$ disjoint simple $f$-paths has at
most $ahr+eH$ vertices outside $S(A)$. The sample is made with no forced
restart in its interior. The same conclusion holds for a longer sample.
\end{lemma}
\begin{proof}
Continue after the sample in doubling layers, from $xH$ to $2xH$,
$x=A2^j$, while $2xH\le n/2$, forcing a fresh restart at each boundary;
round sizes down. At the end the old set has at least $n/4-1$ labels.
At the end of layer $j$ at most $j+2$ arrows leave the entire queried
set: one possible interrupted $f$-step for the initial block and each
completed layer. The arrows of earlier interrupted steps need not
have been absorbed.
The score, mass and repeat bounds just proved hold at all these sizes
with total exception $O(1/H)+O(e^{-cL})$ by summation (there are only
$j+1$ extra cuts through layer $j$). With an enlarged absolute constant,
at most $N_x=\lceil C x^2 L\rceil$ independent uniform attempts on $[n]$
suffice for the restarts in this layer, discarding used labels. Indeed at
least half of the labels remain, and the adapted binomial bound applies.
To be explicit, first run the query clock until the prescribed number
of \emph{distinct rows} is exposed, with unlimited attempts. The repeat
bound on this record controls the number of \emph{accepted restarts}
it took, not just successes among a preset number of roots:
every accepted restart except the first follows a repeat. If that
bound holds and the first $N_x$ attempts were exhausted before the
layer ended, they yielded fewer than $N_x/4$ accepted restarts by
choice of $C$. Each conditional acceptance probability is at least
$1/2$ (continue by ones after the layer). Thus the claimed exception
bound follows without a separate length lower tail for one orbit.

Condition only on the past through the old set $S$ of size $\lfloor xH\rfloor$
with the indicated mass. Pre-sample these $N_x$ attempts. From each
run the full $f$-orbit until $S$ or its own first repeat, counting distinct
outside vertices, with length $Z$ (zero on $S$). These are tests on the
same remaining map. In the moment bounds we average over the attempts
as well as the unexposed map, not conditional on the attempted labels.
Each test has
$\Pr(Z>t)\le C\exp(-cxt/h)$ by fresh draws.
Let $a_j=c_a 2^{-j/2}$ with $\sum a_j<a/2$, and put
$Y=Z\mathbf1_{\{Z>a_jh\}}$. For $r=1,2,4$,
\[
 \E Y^r\le C_r(h/x)^r e^{-c'xa_j}.
\]
Two tests can be coupled to independent tests up to the second hitting
a vertex visited outside $S$ by the first. This probability is at most
$C(h/x)^2/n=C/(x^2 L)$. Indeed the first accumulates expected score
at most $C(h/x)/n$, by summing the bound on the next score conditional
before each draw, using the geometric survival to that draw; the uniform
initial draw also has this bound per draw. The independent second test
has at most $C h/x$ expected draws, each hitting a fixed visited set
with probability at most its total score. Resample the shared rows for
the independent copy. Cauchy--Schwarz, with the fourth moments for
both products, gives
\[
 \frac{\E\sum Y}{H}\le C x e^{-c'xa_j},\qquad
 \frac{\operatorname{Var}(\sum Y)}{H^2}
 \le C e^{-c''xa_j}\{1/L+x/\sqrt L\}.
\]
In these sums the index runs over all $N_x$ attempts, not a selected
subsequence. Choose $A$ large so the mean bounds sum to less than $e/4$.
By Chebyshev with tolerances proportional to $e2^{-j/2}$ the total
is at most $eH/2$ except with probability $O_{a,e}(L^{-1/2})$.

Every vertex of a layer is reached by one of its attempted orbits.
The length of the forward simple orbit from such a vertex before the old
set or a repeat is no greater than that of the discovering orbit
(the cyclic part, if any, is counted once). A path's intersection
with layer $j$ has at most $2j+3$ extra pieces, in aggregate over the
family, from the possible outgoing arrows of the two nested sets:
entry back from the inner set or departure from the outer set.
Thus all but at most $(r+2j+3)a_jh$ vertices in this layer on the paths
are covered by the counted long orbits. For the final unsampled layer
use all $n$ possible starts and the same threshold at the next index.
The expected number whose simple orbit exceeds that threshold is at
most $C n\exp(-c_a'\sqrt h)$, since $x$ is now comparable to $h$
with $A$ fixed. Every vertex of a path piece except the last
$\lceil a_jh\rceil$ has such a long continuation. Here the rounding
adds $O(r+\log h)$, absorbed using the strict slack in $\sum a_j<a/2$
and $H=hL$. Markov's inequality suffices. Summing, and absorbing
$O_a(h)=o(H)$ since $\sum_j(j+1)a_j<\infty$, proves the claim. Each conditional estimate was made
before exposing the layer, not conditional on successful coverage.
\end{proof}

\subsection{A bound on endpoint potentials}

By assignment duality there are $y_i\ge0$ and real $u_i$ with
\begin{equation}\label{eq:banddual}
 \sum_i y_i=V,\qquad
 y_i\ge h^{-1}-c_{ij}+u_j-u_i\quad (i\ne j),
\end{equation}
where $c_{ij}$ are the true jump or tree costs above. Indeed use zero
diagonal weights and off-diagonal weights $1/h-c_{ij}$ for maximization;
take the column potential to be $-u_i$ and the sum of the two potentials
at index $i$ to be $y_i$.

\begin{lemma}[Endpoint band]\label{lem:band-window}
Fix $D<\infty$ and $e>0$. Outside a small exception, for any
$y_i\ge0,u_i\in\R$ satisfying the inequalities of \eqref{eq:banddual}
and $\sum_i y_i\le DL$ (equality with $V$ is unnecessary), there is an
interval of length $W=W(D,e)$ containing the potentials $u_i$ on all
but $eH$ vertices of any disjoint family of at most $DL$ simple
$f$-paths. The interval may depend on the potentials but not the paths.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:cover-window} to leave out at most $eH/4$ such
vertices beyond $S(A)$. Choose the initial exploration with its fresh
uniform starts independent of the residuals. We establish a simultaneous
connection property on this sample. All choices in the next paragraph
are fixed before exposing unused map rows or Poisson points.

Divide the sample into bins of $\lfloor\tau h\rfloor$ rows. At most
$C_A L$ bins contain a repeat, outside a small exception. Discard those
and the incomplete last bin, choosing $\tau$ small enough to lose at
most $eH/16$ including the rounding. For a sufficiently small fixed
$\lambda\in(0,\tau/4)$ take the first and last $\lfloor\lambda h\rfloor$
rows of each bin. In all but bins of total length at most $eH/16$,
the first piece has total $w$ at least $c\lambda h$ and the last piece
has at least $c\lambda h$ rows with prefix at least $\lfloor n/2\rfloor$.
This follows from the bin averaging proof applied to these disjoint
pieces (their total fraction is fixed and positive). Take $\lambda$
so small that the sum of the first and last piece sizes over all bins
is at most $eH/16$. The estimates require only a small exception.
These bins, before any potential-dependent exclusions, are the options
for the following property.

For any disjoint sets of at least $\beta L$ such bins each, where
$\beta>0$ is a sufficiently small fixed constant, let $I$ denote the
specified high-prefix rows of the last pieces of the first set,
and $J$ the first pieces of the second set. Then
$|I|\ge c_1H$ and $\sum_{j\in J}w_j\ge c_1H$. With only a small
exception, simultaneously for these choices there exist at least
$\lfloor L\rfloor$ vertex-disjoint directed connections from $I$ to $J$,
each by a proposal of cost at most a fixed $W_0$ to the first half of
the ranks outside the sample, then by $f$ until the first hit of the
sample. Here the cost of a proposal means the Poisson point itself.

To prove this, we may also require on the common event that
$n^{-1}\sum_j(1+np_j)\exp(\theta n p_j)\le C$ for some absolute
$\theta>0$: use the exponential order-statistic envelope with, for
example, $\theta=1/4$. Condition only on the initial exploration, with
sample score at most $C_A/h$. For a fixed choice, try $\lceil B_0 H\rceil$
fresh queries outside the sample, restarting on a hit to the sample
or any previously queried row, including the current one. Starts are
uniform unused labels of the first half. The following estimates can
first be obtained using unlimited independent starts. Up to a failure
$\exp(-c B_0H)$ the sum of scores added is at most $C B_0/h$,
by multiplying the conditional exponential moments of $n p_j$
(the next-label bound is now $p_j+3/n$). Thus with probability at least
$1-\exp(-c'B_0^2L)-\exp(-cB_0H)$ at most $C'B_0^2L$ starts are
needed, for $B_0$ sufficiently large compared with $A$; stop on excess
score as before. Until $\lfloor L\rfloor$ successful hits of distinct
labels in $J$, the chance at each fresh step to hit a new such label is
at least $c_1/(2h)$, since $L=o(H)$. The chance of too few is at most
$\exp(-c_2 B_0 L)$ for large $B_0$, by the adapted lower tail.
Keep only the individual runs terminating at these hits; by the stopping
rule their interiors are disjoint.

To realize the starts, take at most the first proposal of cost at most
$W_0$ to the first half from each row in $I$. These independent tests
succeed with probability at least $W_0/(4h)$ eventually. Their destinations
are independent uniform labels in that half. Skip any used labels.
The chance of a usable destination at a request is at least $1/2$.
Hence choosing $W_0$ sufficiently large supplies all the starts except
with probability at most $\exp(-c_3 W_0 L)$, with $c_3>0$ depending
on $c_1$; use the binomial lower tail twice, extending tests after
success. Thus the unlimited experiment can be coupled up to exhaustion.
There are at most $3^{2AL/\tau}$ choices. Here $B_0 H$ counts \emph{map rows}, not launches: only the
$O(B_0^2 L)$ starts consume proposals.
Choose $B_0$ and then $W_0$
so all the exponential bounds beat this count. This proves the property
without conditioning on the dual variables, the completed map or which
queries succeed.

Now additionally discard bins meeting the cyclic set. In a bin with
no repeat, once on a cyclic vertex, subsequent rows stay cyclic. Within
each uninterrupted run at most one bin can be partially cyclic. The
total extra length lost is at most the cyclic count plus
$(C_A L+1)\tau h$, at most $eH/8$ by the cyclic bound and decreasing
$\tau$ at the outset. Discard bins of total $y$ exceeding $J_0$ per
bin, losing at most $D L\tau h/J_0<eH/16$ for large fixed $J_0$.
On remaining bins $u$ increases by at most $J_0$ from any earlier
point to any later one by \eqref{eq:banddual} on tree steps.

Ignore the first and last pieces for choosing quantiles. If two tails
of at least $eH/10$ vertices each on the remaining interiors are
separated by more than $2J_0+W_0+2D+1$, the bins containing a low and
a high witness, respectively, each number at least $eL/(10\tau)$.
The two sets may overlap. Take any $\lceil\beta L\rceil$ low
bins first, with $\beta<e/(40\tau)$. Deleting these from the high
set leaves at least $eL/(10\tau)-\lceil\beta L\rceil
\ge\lceil\beta L\rceil$ high bins for large $L$. This selection
does not assume a bound on downward jumps within a bin. The last pieces of low bins are low up to $J_0$;
the first pieces of high bins are high up to $J_0$. Use the simultaneous
connections. All following $f$-steps are tree steps since they lead
to noncyclic labels. The proposal is eligible, and its actual cost
is at most $W_0$, including if it is a tree step. Summing
\eqref{eq:banddual} along each connection costs more than $2D$
in $y$. This contradicts disjointness and the total budget.
Trimming the two quantiles therefore supplies the interval. If too few
interior points remain, simply discard them. The discarded fractions
including endpoints, rounding and coverage sum to less than $e$.
\end{proof}

\subsection{A finite open-path comparison}\label{sec:open-window}

Choose a large fixed $K$ and set
\[
 C=K^6,\qquad \alpha_0=C,\quad \alpha_1=100K,\quad
 \alpha_2=10^4K^2/C.
\]
Use three consecutive query waves of $\alpha_i H$ rows, to be rounded
down to whole bins of $\lfloor\tau h\rfloor$ rows as specified below.
Precisely, use $\lfloor\alpha_iL/\tau\rfloor$ bins, so the sizes
$m_i$ satisfy $m_i/ H\to\alpha_i$ for fixed $\tau>0$. Force a fresh
restart at each wave boundary. Within the first wave grow the ordinary
sample, independent of the residuals. All later waves have the same
marginal exploration rule, with restarts supplied as follows.

At the end of a wave consider all raw proposals up to $K$ from its rows,
including proposals for dummy pairs. Their count $N_i$ is Poisson of
mean $Km_i/h$, and given the count each has an independent uniform
source among the rows of this wave, uniform cost in $[0,K]$ and
uniform destination among all $n$ labels. For $i=0,1$ put
$R_i=\lfloor 2K\alpha_i L\rfloor$. Assign proposals uniformly without
replacement to the first $R_i$ \emph{attempts} at restarts of the next
wave and fill vacant slots with independent uniform labels. If there are
more proposals, use a uniform random ordering and allocate only its
first $R_i$ terms. The excess keep independent uniform destinations.
At a repeat or the beginning of the wave use the next attempt, skipping
used labels, with additional independent attempts as necessary.
This gives an i.i.d.\ uniform stream even given the allocation,
counts, source indices and costs at this stage.

Equivalently, start with two independent streams, independent also
of the map and prefixes given $U$. Run all three waves using these
streams. Only then draw the counts and uniform allocations, reading
each allocated destination from its original slot. To see the
equivalence, at the end of each sending wave its rows were chosen
without inspecting their outgoing Poisson processes. The count law
depends only on the deterministic wave size, and the stream just
described has the same law for every allocation. Apply this argument
successively, including to the middle wave. Complete unused rows and
the processes above $K$ independently. Given the map, diagonals, prefixes,
streams, counts, allocations and destinations, source positions and
costs are still independent with the stated laws. We have not
conditioned on eligibility or on any optimization.

Write $S$ for the union of the three waves. Form a directed graph on
$S$ with $f$-steps of cost zero, except at the last row of each wave,
and with links of the indicated proposal cost from the first two waves
to the next. Keep a link only if \emph{its own allocated attempt}
was used and successful and its destination belongs to the source
prefix. If two consecutive attempts draw the same label and the first
succeeds, a proposal on the second is omitted. Do not shift or refill
slots. This deletion affects only the sampled graph, not the original
costs. Omit loops; keep proposal indices distinct even for parallel
proposals, and allow a proposal on a map edge. On this graph use
vertex-disjoint directed cycles and simple directed open paths (including
singletons), reward $1/h$ per vertex, minus the link costs, minus $K$
per open path. Denote its maximum by $V_K$. In any such problem deleting
an edge costs at most $K$ in the optimal value: cut its component and
pay at most one additional path charge. This estimate does not involve
the length of the component.

\paragraph{Counts of links and exceptional edits.}
Outside a small exception $N_i\le2K\alpha_iL$, by the Poisson bound, and
the first $R_i$ attempts are used. For the latter claim, the initial wave
has $w$-mass at least $C H/3$ outside a small exception: the bin estimate
gives the limiting mean $2/3$. Each following fresh draw has probability
at least $C/(3h)$ of hitting this wave. The adapted lower tail proves
the claim since $C\alpha_{i+1}=100 K\alpha_i$. The expected number of
skipped attempts in these slots is $O_K(L/h)$ by the explored fraction.
Thus, for any fixed $\delta>0$, outside a small exception at most
$\delta L$ raw links are missed there. Even if one first included
links to earlier successes with the same label, deleting those links
would cost at most $K$ per skip. The last wave has at most
$2K\alpha_2 L$ proposals. Also at most $\delta L$ proposals on the
sample can be ineligible yet have true off-tree cost at most $K$,
outside a small exception. For each queried source expose its packet first.
An affordable ineligible destination must lie in the one-sided strip
of width $K/h$ just beyond its eligibility threshold in $U$, of uniform
mass at most $K/h+2\sup_j|w_j-(1-j/n)|+2/n$.
Conditional on the history before that wave's outgoing arrays, count
\emph{all} raw points through $K$ in these strips. Their conditional
Poisson mean is at most $Km_i/h$ times this mass bound. This dominates
the required count without conditioning on which point was first.
Use a Poisson upper tail on the common chart event, paying once for
the complement of the common event. Finally the number of proposals of cost at most $K$
from cyclic rows of the entire map is at most $\delta L$ outside a
small exception: the map is independent of the original array of
Poisson processes and the expected count is $O(K\sqrt L)$.

\begin{lemma}[Uniform tightness of the budgets]\label{lem:budgets-window}
There is an absolute $D$ such that, for every sufficiently large fixed
$K$, outside a small exception, in both optimizations every solution
of nonnegative value has jump count $k$ and normalized length $m=M/h$
at most $DL$, where $M$ counts visited vertices. In particular this
holds for the maximizers, since the empty solution is feasible.
In the second optimization such a solution has $Kp\le m$ for its
open-path count $p$.
\end{lemma}
\begin{proof}
In the second problem call a selected proposal a jump. In either problem
take a nonnegative-value solution. Its total jump cost is at most $m$.
In the first problem the climbs off the spine are $f$-paths; in the
second, remove pure map cycles, losing at most the cyclic count in
length for this estimate. Splitting at jumps and path ends and using
Lemma~\ref{lem:cover-window} with $e=1$ gives, for a fixed small $a>0$,
\[
 m\le C_a L+a(k+p).
\]
For the first problem $p=0$; a tree climb can leave the noncyclic
set at most once. In the second problem a path made entirely of map
steps is one of the counted stretches. The sample in the coverage
lemma is an initial part of the first wave for all sufficiently large $K$.
Thus $m\le 2C_a L+2ak$ and, if $k\ge D_0L$ for sufficiently large
$D_0=D_0(a)$, $m\le 3ak$. We now exclude the latter case with $k$
large. Write $m_*=3ak$.

For the first problem Lemma~\ref{lem:count}, conditional on the full
chart, and the exponential simplex bound give at most
$(2m_*^2)^k/(k!)^2$ for the probability of a witness with
$M\le h m_*$ and cost at most $m_*$. Here the proposal cost has
rate $1/(nh)$. The coverage event itself need not be conditioned upon.

For the second problem condition as in the deferred description, before
the source and cost tests. Ignore eligibility. Order the distinct
proposal indices in each component containing proposals, reading them
along the component. Put the $p'$ open lists first, then the cyclic
lists, choosing any cyclic origins. Separators and types cost at most
$8^k$ choices, and one may divide by $p'!$ since any permutation of
the open lists describes the same witness. There are $k-p'$ constrained
sources: all except the first of each open list. Each is obtained from
the preceding destination by following $f$ for $\ell-1$ steps with
$\ell\ge1$, including the closing constraint on cyclic lists. Their
lengths sum to at most $hm_*$, hence at most
$\binom{\lfloor hm_*\rfloor}{k-p'}$ length choices. There is no need
to specify either loose endpoint of an open list. We test only
necessary conditions for existence: omit the initial and final
map-only stretches of each open list, all map-only components, and
every disjointness test on the loose ends. The length and cost
bounds were already imposed on the \emph{whole} solution, so this
can only enlarge the union event. A successful code with $p'$ open
lists yields at least $p'!$ successful ordered codes even if some
of the ignored extensions are not unique. After fixing the
indices and lengths, every constrained label is fixed, so the source
test costs at most $1/m_i$ per constrained proposal in wave $i$.
For summing this product over distinct index lists, drop distinctness
\emph{after} applying the product bound. Each constrained slot then
contributes at most $\sum N_i/m_i\le 10K/h$ and a free slot at most
$10CKL$. Independently, the cost test is at most $(m_*/K)^k/k!$.
Consequently the probability for a given $k,p'$ on the count event
is bounded by
\[
 80^k\,\frac{m_*^k}{k!}\,
       \frac{m_*^{k-p'}}{(k-p')!}\,
       \frac{(CL)^{p'}}{p'!}.
\]
For $k\ge D_0L$, $D_0\ge1$, we have $r=p'/k\le 3a/K$.
Using $j!\ge(j/e)^j$, the $k$th root is at most
$80(3ea)(3ea/(1-r))^{1-r}(e C/r)^r$, with the last factor one at
zero. This is less than $1/2$ by choosing $a$ small and then $K$
large, since $\log C=6\log K$. The first problem has the same geometric
decay for this choice. Summing over $p'$ and $k$ proves the lemma,
increasing $D$ to cover the length bound. All constants in $D$ precede
the choice of the large price cutoff $K$.
\end{proof}

\begin{proposition}\label{prop:open-window}
For each $\epsilon>0$ and all sufficiently large fixed $K$, for every
fixed sufficiently small bin size parameter $\tau$, one has
$|V-V_K|\le\epsilon L$ outside a small exception.
\end{proposition}
\begin{proof}
Fix the absolute budget from Lemma~\ref{lem:budgets-window}.
Choose two loss tolerances first, $e$ for the endpoint band
and $\gamma$ for coverage, both small compared with $\epsilon$.
Use the band for the $O_D(L)$ path and stretch budgets below
and fix its width $W$. Next take $K>W+1$ sufficiently large for
coverage of all but $\gamma H$ optimal vertices in the first wave
(including the negligible spine loss) and for $K^2\alpha_2=10^4/K^2$
to be sufficiently small. Only then choose the exceptional edit
tolerance $\delta$ with $K\delta$ small compared with $\epsilon$. Cut every selected jump
of cost greater than $K$, paying for that cut from the deleted cost.
Other edges missing from the sampled graph cost at most $K$ per cut
when both ends are retained. To see the bookkeeping, first cut
the expensive jumps on the whole graph. Then cut cheap jumps from
cyclic vertices, and the exceptional cheap jumps from sampled rows
(skips, ineligible links, last-wave proposals), as well as the at most
three interrupted map steps. In detail, any remaining sampled
noncyclic tail either takes an uninterrupted $f$-step, whose
destination was already queried or is the very next row, or uses
a proposal sent to a successful restart of the following wave.
A proposal not assigned to a slot is either from the last wave
or on the count exception already excluded. Thus no bound on
\emph{incoming} jumps from the unexplored complement is needed.
From noncyclic sampled vertices no
retained edge now leads outside $S$ except possibly into the cyclic
set. On entering the cyclic set no remaining edge can leave it.
Thus restriction to noncyclic sampled vertices cannot split any
remaining path into two, or open any cycle meeting those vertices.
Discarding other vertices loses at most their gross reward.
This proves $V\le V_K+O(\gamma L+K\delta L+K^2\alpha_2 L+K)$.

Conversely cut the cheap proposals from cyclic vertices of an open
optimizer and discard cyclic vertices by the same rule. All its
remaining edges have actual cost no larger than the billed cost.
There are at most $(3D+3)L$ map stretches and $O_D(L)$ paths
after these cuts, taking the edit tolerance less than one.
Use the band of Lemma~\ref{lem:band-window} fixed above.
This is applicable because $V\le m\le DL$ in the true
problem. Trim every open path at each end up to the first vertex in
the band, deleting it if it never visits the band. At most $eH$
vertices are lost. Sum \eqref{eq:banddual} over the retained paths
and cycles. Each cycle is paid for by its $y$'s. Each retained path
costs at most its $y$'s plus $W+1/h$ in gross reward net of link
costs, allowing for the last vertex. Its $K$ charge covers this.
All discarded costs are nonnegative. This proves
$V_K\le V+eL+O(K\delta L+\delta L)$ and gives the claim.
\end{proof}

\subsection{Erasing the microscopic size}

Recall $L=ns$, $h=s^{-1/2}$ and the conditional exception bound
of Section~\ref{sec:sample-window}. We compare the open-path value
$V_K$ of Section~\ref{sec:open-window}, using the same slot counts
$R_i$, with the following experiment. Its law depends on $K,\tau,L$,
\emph{not} $h$. All bin numbers are global in chronological order, starting
at one. For $\tau$ sufficiently small depending on $K$ use the following
independent records, one per bin $i$. For each $j<i$ assign probability
$q\tau^2/L$ to outcome $j$ (mutually exclusive alternatives), and use
no contact with the remaining probability. This is a probability law
because the number of bins is at most $(\sum\alpha_i)L/\tau$.
A contact means a cut in $i$ with arrow to $j$. Use chains of three
vertices per bin, in sequence within each wave, with reward $\tau$ at
the first and zero at the other two. Without a cut the arrows follow
the sequence, stopping at the wave end. At a cut, replace the arrow
from the middle vertex by one to the middle vertex of the target bin.
The third vertex of the cut bin is a restart. The first vertex of
a wave is also a restart. All these arrows are free.

For each of the first two waves $i$, take the first $R_i$ restarts
of wave $i+1$ (pad by null slots if short). Choose a uniform subset
of size $\lfloor K\alpha_i L\rfloor$ without replacement. For each
chosen real restart independently draw a uniform source bin in wave $i$,
a cost uniform on $[0,K]$, and allow the arrow from the source middle
vertex to this restart with probability $2/3$, all independently.
Apply the same open-path optimization with charge $K$. Write $Z_{K,\tau,L}$
for its value. No integrality or local convergence result for sparse
graphs will be needed.

\begin{lemma}[Comparison and concentration]\label{lem:erase-window}
For fixed $K$ as above and any $\epsilon>0$, one may choose fixed $\tau>0$
so that a coupling satisfies
\[
 |V_K-Z_{K,\tau,L}|\le\epsilon L
\]
outside a small exception. For each such fixed $K,\tau$,
$\operatorname{Var}(Z_{K,\tau,L})=O_{K,\tau}(L)$.
\end{lemma}
\begin{proof}
A single mismatched restart could shift all later links if we paired
by position. The following order separates the conditional estimates
from the calculation of the ideal law.

\begin{center}
\fbox{\begin{minipage}{0.93\linewidth}
\small
\textbf{Which draws are shared?}
\begin{enumerate}[leftmargin=*,nosep]
\item Given $U$, couple the contact records bin by bin, before
reading the first row packet in each bin. On a common cut share
the fresh restart mark. Keep rejected attempts in the actual stream.
\item Given both histories and the proposal counts, pair raw slots
by common restart names first. Draw one priority per pair, shared
within it and independent across pairs and sending waves.
\item Couple source positions and costs on paired successes.
Use fresh draws even on repeated source bins. Test eligibility
only after drawing the attributes.
\item To recover the ideal law, integrate out the actual history,
then the ideal restart marks. Only at this stage do the acceptance
tests have the independent Bernoulli law of parameter $2/3$.
\end{enumerate}
\end{minipage}}
\end{center}
Before assigning the proposals to slots, the chronological process uses
only independent fresh restarts, with rejected uniform attempts. Counts
and uniform allocations may be sampled independently of this process.
At a successful restart an independent uniform variable on $[0,1]$
can generate its label by the quantile of the unused set. Its normalized
rank differs from that variable by $O_K(1/h+1/n)$, since only $O_K(H)$
labels have been used. Rejected attempts are retained separately; this
is the same independent stream law. Indeed, given the used set of
size $b$, first draw the number of failures before a success of
probability $1-b/n$, fill them independently and uniformly from
the used set, and draw the success uniformly from its complement.
Indeed any specified admissible word of $j$ failures and one success
has probability $(b/n)^j(1-b/n)b^{-j}/(n-b)=n^{-j-1}$ for $b>0$;
at $b=0$ there is just one uniform draw. Complete the unused tail with
fresh attempts.

\paragraph{First conditional estimate (contact vector).}
Let $\mathcal H_i$ be generated by $U$ and both histories through the first label in bin
$i$, including previous marks but excluding this label's row packet.
Let $a_i$ be the law given $\mathcal H_i$ of the first repeat category (each earlier
bin, internal, or none), and $b_i$ the ideal law ($q\tau^2/L$ per earlier
bin, zero for internal). For any fixed $\eta>0$, outside a small exception,
\[
 \sum_i\|a_i-b_i\|_{\rm TV}\le C_K\tau L+\eta L .
\]
At wave ends omit the last outgoing arrow, allowing a bounded number of
edits. The estimate concerns the sum of conditional probabilities along
the exploration. We never condition the draws on success of this estimate.

\emph{Proof and conversion to edits.}
For each bin couple its first repeat to a previous bin with the ideal
contact, keeping the uniform variable of the ensuing restart as a mark.
If its first repeat is internal to the bin, count a mismatch. Ignore the
outgoing arrow at a wave end as in the construction. We claim that
the total number of edits of cut arrows and associated restarts needed
is at most
\[
 C_K\tau L+\eta L
 \tag{*}
\]
outside a small exception, for any fixed $\eta>0$ and sufficiently
large $h,L$ depending also on $\tau,\eta$. An edit can replace a repeat
by a chronological step or conversely. A missing final restart at a wave
boundary costs at most a constant number of edits. For matched cuts the
restart marks can be identical. Records in the ideal experiment,
with their independent uniform marks, have the prescribed product law.

For precision, reveal a bin through its first label but before drawing
any component of its packet. The outcome to couple is the target bin
of the first repeat, with separate outcomes for an internal repeat and
for no repeat. Conditional on this past one can draw the pair of outcomes
by maximal coupling, then draw the actual path up to and including that
image from its conditional law. Only at this point is a new restart
uniform used. Complete the bin and, if needed, generate the next first
label. At a last row of a wave omit its outgoing draw from the comparison,
with an $O(1)$ total edit allowance. Give unmatched ideal contacts and forced ideal starts fresh
independent marks. For every past, including previous marks, the next
ideal record and mark have the same prescribed product distribution.
This induction is the independence used below. It does not assert
independence of a real restart rank and the later real trajectory.

In particular, within a bin we use the actual exploration law given
$\mathcal H_i$, \emph{not} the law given either coupled outcome.
Indeed, summing the conditional path kernel over the pair of outcomes
first gives the original mixture with weights $a_i$. In that marginal
one can stop on the score bound and use the fresh-row kernel at each
draw. We return to the joint filtration at the next bin boundary.

Here are bounds proving the claim. Stop estimates on exceeding total
score $C_K/h$, a small exception with a suitably chosen constant.
In a bin of $u=\lfloor\tau h\rfloor$ steps, conditional on its beginning,
a repeat to a previous bin has probability at most $C_K/h$ per draw,
by the initial score bound. To evaluate its first-hit distribution, run
$Q$ without stopping from the first queried label of the bin. Up to
the first repeat these are the actual transitions. Sum the probabilities
of hits to each previous bin $D_j$ over the $u$ transitions. The resulting
vector differs in total absolute mass from
$(u\pi(D_j))_{j<i}$ by at most $C_K/h$: at offset $r$ the total
variation mixing bound is $O((2/3)^r)$ and the vector of one-step
hit probabilities has $\ell^1$ norm at most $C_K/h$ at every label.
Specifically for $A(v,j)=Q(v,D_j)$ the error at draw $r+1$ is
\[
 \|(\delta_{v_1}Q^r-\pi)A\|_1
 \le \|\delta_{v_1}Q^r-\pi\|_1\sup_v\sum_j A(v,j)
 \le 2(2/3)^r C_K/h.
\]
We use the distribution \emph{before} the last transition; merely
taking the minimum of two bounds on the terminal hit law would lose
a logarithm.
Counting only the first hit instead of all hits costs $O_K(\tau^2)$
by the conditional pair bound $(C_K/h)^2$. The probability of a
within-bin repeat before this hit is at most
\[
 u p_{v_1}+C u^2/n
\]
given the first label $v_1$, by summing the one-step expected scores
of unrestricted $Q$ draws. Summed in expectation over the bins this
is $O_K(1)$ since $\E p_{v_1}\le C/n$, including forced starts.
This argument also bounds the expected total number of actual
within-bin repeat arrows: each earlier label in the bin has expected
score $O(1/n)$ and bounds the hit probability to that label at a later
step. Markov's inequality permits $\eta L$ such errors. The first label
here is known before applying the conditional comparison; its
unconditional score bound does not presume fresh sampling given its
value.

Replace $u\pi(D_j)$ by $q\tau^2/L$. The sum of absolute errors for
all preceding bins at a given bin is at most
\[
 \frac{u^2}{n}\sum_j
 \left|u^{-1}\sum_{v\in D_j}n\pi_v-q\right|
 + O_K(1/h),
\]
where the sum may include all bins. The bin averaging estimate, or
its summed absolute-error proof, makes the sum of these bounds over
bins at most $\eta L$ outside a small exception. Indeed $n\pi_v$ is
bounded, and for fixed $K,\tau$ the mean absolute bin error can be
taken arbitrarily small. The common difference $q_n-q$ tends to zero.
The discrepancy in no-contact probability is bounded by the sum of
the other absolute discrepancies. The sum of conditional
mismatch probabilities has the asserted bound with adjustable $\eta$.
Indeed there are $O_K(L/\tau)$ bins, the per-bin terms
$O_K(\tau^2)$ total $O_K(\tau L)$, and $O_K(1/h)$ contributes
$O_{K,\tau}(L/h)$. The sum of predictable internal-repeat errors
has expectation $O_K(1)$. Bound it by Markov before using the
martingale estimate.
For the maximal couplings, the conditional mismatch probabilities
are exactly $\|a_i-b_i\|_{\rm TV}$. The difference between the
mismatch count and their predictable sum has
second moment at most the number of bins, $O_{K,\tau}(L)$.
For additional actual repeats in a bin, while the score bound holds
the count is conditionally dominated by a binomial with parameters
$u,C_K/h$ up to stopping. The excess over one has conditional mean
and second moment $O_K(\tau^2)$ by factorial moments. The same
martingale argument over bins proves (*) including these repeats:
for $r$ stopped repeats, $(r-1)_+^2\le r(r-1)$.
Stopping is used only for estimates; it is not conditioning the
kernel on subsequent nonfailure.

\paragraph{Second conditional estimate (allocation and eligibility).}
Given both histories, including restart marks and counts, we couple the
two uniform allocations and then the source and cost draws. Except on
a small event, at most $O_K(\tau L)+O_K(\eta L)+O(1)$ links fail to
match in their restart name, source bin, cost or eligibility. The
probability assertion includes the histories. Conditional uniformity of
each allocation holds for every history, even a bad one.

\emph{Proof.}
Keep the first $R_i$ \emph{raw} slots in each receiving wave.
A skip or unused attempt is a distinct placeholder for link purposes;
it still takes part in the uniform allocation. Name a successful
restart by its generating cut, not by its rank or label. Name matched
cuts alike. Pair common names in the two prefixes first, then pair
the remaining slots arbitrarily. The number not paired at common
successful restarts is at most
$O_K(\tau L)+O_K(\eta L)+O(1)$ outside a small exception.
Indeed, in comparing lists only, each insertion or deletion changes
prefix membership by at most two names. Use (*) and the bound on
skips; charge forced starts, unmatched cuts, skips and ideal nulls
as exceptions. The real stream supplies $R_i$ attempts except on a
small event, so any shortfall on the ideal side is covered by these edits.

Fix the bijections before drawing priorities. For each sending wave
independently, give every pair of raw slots one fresh continuous
priority, shared by its real and ideal members. Use independent uniform
priorities across pairs. Take the same ordering on the paired sets and
use its prefixes of lengths $N_i$ and $\lfloor K\alpha_i L\rfloor$
respectively (capped at $R_i$). Their size difference
is at most $\eta L$ outside a small exception by Poisson concentration
and $m_i/H\to\alpha_i$. With common priorities, the smaller set maps
into the larger. This preserves both conditional uniform laws even
though the bijection uses the trajectories. In particular, if $b$
pairs lack a common name and the two subset sizes differ by $a$, at
most $a+2b$ selected slots in total have no selected partner of the same
name. This deterministic bound holds for every ordering. Randomly order
the allocated indices. A discrepancy in the middle wave can change all
its subsequent labels, but the next allocation pairs \emph{last-wave}
restarts. Its sources in the middle wave are fresh uniform positions,
not labels inherited from the preceding allocation.

For proposals paired at common successes use the same source bin and cost.
For every unpaired draw use fresh attributes of the required marginal
law, even when the link will be discarded. Given the
actual trajectory the source position is uniform inside the bin.
Couple its prefix fraction with a fresh draw of density $2z$:
partition $[0,1]$ into finitely many intervals of width at most $\rho$,
couple the interval labels maximally, then choose the source uniformly
among the positions of the specified class, with the corresponding
conditional continuous draw. Use independent couplings per proposal,
including when a source bin is repeated. By bin averaging, for any
fixed $\rho$ the mean mismatch probability over uniform source bins
is arbitrarily small outside a small exception. Hence by conditional
independence and the second moment bound, at most $\eta L$ proposals
need fail this test, with the averaging accuracy chosen correspondingly.
In the ideal marginal, the slot permutation remains uniform even
conditional on both cut lists and their marks, because the priorities
were generated only after choosing the bijection. For every source
bin and given this same information, the continuous prefix fraction
has the same density $2z$ and uses an independent draw per proposal.
The ideal arrow is accepted when the independent uniform restart
mark lies below the new prefix fraction. The actual test can disagree
on a successfully coupled proposal only within $\rho+O_K(1/h+1/n)$
of the threshold. The continuous prefix draw has density at most two,
conditional on the trajectories and restart marks, before conditioning
on class agreement. Choose $\rho$
sufficiently small and apply the same count bound. This estimate retains the real
trajectory. For the product law integrate it out. In the ideal
marginal the distinct restart marks are independent uniforms,
independent of the unmarked cut records and fresh source draws.
At a fixed mark $v$ the success probability is $1-v^2$, not $2/3$.
Conditional on the ideal unmarked records, slots and
source bins, distinct tested slots use distinct independent marks
$U_i$. With the independently coupled continuous prefix draws $Z_i$,
the joint probability of acceptance on any such $k$ slots is
$\prod_i\Pr(U_i<Z_i)=(2/3)^k$. Conditioning instead on the actual
trajectory at this final integration would be invalid.
This argument would not be valid for destinations
chosen after testing source eligibility.

\paragraph{Locations inside a bin.}
Mark a bin occurrence for each cut source, its target, and each
allocated proposal source, before eligibility. The arrival at the
restart created by a cut is part of that cut, not a second independent
occurrence. In the ideal records the total number of occurrences in
bins with two or more is $O_K(\tau L)+O(\eta L)$ outside a small
exception. Indeed in each bin the sum of mean incidences is
$O_K(\tau)$: each earlier or later pair has probability $q\tau^2/L$,
and proposal sources are uniform within the sending wave. The two ends
of a cut are distinct. The expected number in multiply occupied bins
is bounded by summing second factorial moments, $O_K(\tau L)$.
One can generate the list of raw uniform source bins independently
of the cut records, pairing them randomly with the chosen slots
(including nulls). Changing one independent cut or source changes
the total in multiply occupied bins by at most a constant, since
$j\mathbf1_{\{j\ge2\}}$ has bounded first differences. The variance
is $O_{K,\tau}(L)$ by the bounded-difference variance inequality.
The same conclusion transfers to the coupled records by (*)
and the proposal edits.

Actual contacts at the first or last row of a bin can be discarded
at negligible additional cost. The expected number of such cut
sources is $O_{K,\tau}(L/h)$ by expected cumulative score at a
fixed step, and that of cut targets has the same bound by summing
expected scores of earlier boundary labels over later queries.
The uniform proposal sources satisfy this too. This estimate concerns
actual positions, not the reset destination immediately following
a cut. Delete unmatched or conflicting contacts, including boundary
contacts, on both sides, restoring chronological steps at deleted
cuts and dropping the possible proposal to each deleted restart.
Also drop a proposal to a forced wave start on either side, at
most one per receiving wave on that side by injective allocation.
Keep only the common matched arrows. Each changed occurrence costs
$O(K)$ in optimum by the edge-edit bound. In particular one need
not reassign later slots after deletion. If a proposal but not its
cut is discarded the restart is simply left free of that proposal.
The number of affected occurrences is bounded as above: a dropped
cut removes at most one incoming proposal to its reset, and deleting
a proposal never requires another cut deletion.

The remaining bins have identical incidence patterns with at most
one special position per bin. Split an actual bin into nonempty
before, middle (the special position), and after pieces, using
any interior position for an untouched bin. If the middle is a cut,
the restart is exactly the first row of the after piece. Otherwise
no arrival enters the interior of a piece and no exit leaves it.
Contract each unbranched piece to a single vertex of summed reward.
This preserves the optimum: along such a chain an internal zero-cost
edge with only that outgoing option at its tail and only that incoming
option at its head can always join occupied pieces, including into a
cycle, or extend one piece for free. Nonnegative rewards and a
nonnegative path charge allow this without loss. Expanding gives
the converse. For untouched bins one may contract the entire chain
on either side. Redistributing the reward within a touched bin costs
at most $2\tau$; there are $O_K(L)$ touched bins outside a small
exception, by the Poisson and repeat bounds. The rounding
$|u/h-\tau|\le1/h$ costs $O_{K,\tau}(L/h)$ in all.
We have therefore lost at most $O_K(\tau L)+O_K(\eta L)+o(L)$.
First choose $\tau$ small and then $\eta$ small. This proves the
coupling assertion.

\paragraph{Concentration.}
Given the ideal cuts, sample independent priorities on the $R_i$
slots and independent proposal attributes at each slot, using the
integrated acceptance tests. Changing one priority swaps at most
one pair across the selection boundary; changing one other variable
costs at most $2K$. The expected conditional variance is $O_{K,\tau}(L)$.
The conditional mean is a bounded-difference function of the
independent cut records: changing one changes only a bounded number
of free arrows and the restart prefix set by at most a bounded
number of members. Couple uniform allocations by a bijection fixing
common members, as above. The conditional means differ by $O(K)$,
not by a bound proportional to the number of subsequent restarts.
Applying the same variance inequality and total variance finishes
the proof.
\end{proof}

\subsection{Identification and the moving supremum}

\begin{proof}[Proof of Theorem~\ref{thm:all-window}]
Fix a positive error tolerance $\epsilon$. Select $K$ by
Proposition~\ref{prop:open-window}, then $\tau$ by
Lemma~\ref{lem:erase-window}. By Chebyshev and those comparisons,
\[
 \left|P_n(s)/s^{3/2}-z(L)\right|\le 3\epsilon,\qquad
 z(L)=\E Z_{K,\tau,L}/L ,
\]
except on the common chart exception and a conditionally small exception.
No convergence or regularity of $z$ is assumed. Set
$e_m=\E\sup_{0\le s\le1}|P_m(s)-p(s)|\to0$ by
Theorem~\ref{thm:uniform}. Choose $j(L)\to\infty$ so slowly that
$j(L)^3\sup_{m\ge\lfloor L\rfloor}e_m\to0$. Given a real $L\to\infty$,
take $n'=\lceil L j(L)^2\rceil$, $h'=\sqrt{n'/L}$ and $s'=L/n'$.
The same comparison applies to this second system with \emph{exactly}
the same $z(L)$ since $n's'=L$ and $h'\to\infty$. Yet
\[
 \E\frac{|P_{n'}(s')-p(s')|}{(s')^{3/2}}
 \le (j(L)^2+1/L)^{3/2}\sup_{m\ge\lfloor L\rfloor}e_m\to0 .
\]
By Theorem~\ref{thm:coeffmain} the normalized price therefore converges
in probability to $A_*$. Consequently $|z(L)-A_*|\le4\epsilon$
eventually, or two events of probabilities tending to one would
be disjoint along a sequence. This argument requires no quantitative
rate on the reference problem.

Take a geometric grid of prices of fixed ratio $1+\lambda>1$ covering
$[b_n^2,c_n^2]$, including at most one additional step at each end.
The two terms in the conditional failure bound are $(ns)^{-1/2}$
and $s^{1/4}$. Summing the first from the left and the second from
the right, the probability of any failure is bounded by
\[
 \Pr(U\text{ outside the common chart event})+
 C_{\epsilon,\lambda}\{(n b_n^2)^{-1/2}+c_n^{1/2}\}=o(1).
\]
Here the law of the actual price conditional on $U$ is the same in
every comparison; auxiliary couplings need not be simultaneous.
Count the common chart exception only once. In particular there is
no factor proportional to the number of grid points, however slowly
$n b_n^2$ diverges. Monotonicity between grid
points, then arbitrarily small $\epsilon,\lambda$, gives convergence
in probability uniformly on the price interval and on every fixed
multiplicative enlargement.

For any optimizing permutation its distance $x$ is a subgradient of
$P_n$ at $s$. Divide its two bounding secants at $(1\pm t)s$, $0<t<1$,
by $\sqrt{s}$. The two limiting bounds are
$A_*[1-(1-t)^{3/2}]/t$ and $A_*[(1+t)^{3/2}-1]/t$;
letting $t\downarrow0$ gives $B$. Since $R=sx-P_n(s)$ the claimed
excess follows. The lower endpoint of each enlarged price interval
exceeds $1/n$ eventually. Proposition~\ref{prop:integrable-window}
therefore upgrades all three conclusions to $L^r$ for every finite
$r\ge1$ by uniform integrability.

At the tangent price $s=d^2/B^2$ we have
$F_n(d)\ge sd-P_n(s)$ and $G_n(d)\ge sd-\E P_n(s)$,
giving lower coefficient $1/(3B^2)=\kappa$ uniformly.
At $s=(1+t)^2d^2/B^2$ every optimizer meets the hard quota on
the uniform good event, and its excess divided by $d^3$ tends
uniformly in probability to $(1+t)^3\kappa$. This gives the desired
hard upper bound in probability as $t\downarrow0$. In particular we
have not substituted the per-instance convex envelope for the hard
quota, even at a price jump.

Since $b_n>n^{-1/2}$ eventually, each hard ratio is bounded by
$U_n$ of Proposition~\ref{prop:integrable-window}. Its exponential
moment gives convergence of the supremum error in $L^r$.
Finally $G_n(d)\le\E F_n(d)$ gives the other upper bound.
\end{proof}

\begin{corollary}[Local density only for the mean quota]\label{cor:extra-transfer-window}
Under \eqref{eq:localclass} the same hard assertion for $cF_n^Y$ holds
in probability, and in $L^1$ if any positive moment exists. The assertion
for $cG_n^Y$ holds even without that moment and without a global
density bound. Here the mean quota concerns expected \emph{excess}.
\end{corollary}
\begin{proof}
Use cost units $cY$. Theorem~\ref{thm:transfer} transfers hard events.
For the expected supremum, on the censored good event in its proof
compare the nonnegative integrands by the likelihood bound
$e^{o(1)}$. On the complement use the endpoint second moment $O(n^2)$
and probability $O(n^{-30})$, so division by $b_n^3$ costs at most a factor $n^{3/2}$
eventually. For normalized prices the
same comparison in mean requires no moment: $0\le P_n(s)\le s$,
so the bound on the exceptional integrand is $1/b_n=O(\sqrt n)$.
Thus we have the mean price equivalent on every fixed multiplicative
enlargement. The tangent lower bound applies as before. At the upper
price use a measurable optimizer, for example the first in a fixed
ordering. The expected distance bounds the price secants from the
appropriate sides by taking expectations of the subgradient
inequalities, so its ratio to $\sqrt s$ tends uniformly to $B$.
Hence its expected distance meets the quota eventually, and its
expected excess is $s\E x-\E P_n(s)$, finite and giving the upper
coefficient by $t\downarrow0$. This argument does not extend the
claim to arbitrarily small quotas at fixed $n$.
\end{proof}

%% file: parts/crossover.tex
\section{A limiting random optimization at the birthday scale}\label{sec:crt-new}

At the scale $d=x/\sqrt n$ the cost remains random after rescaling.
For a numerical precedent for the square-root size of a low-energy
loop in a different matching model, see Houdayer and
Martin~\cite{HoudayerMartin1998} and Section~\ref{sec:literature}.
Put $q=4/3$ and $r=2/3$ in this section. The tree below is a rescaled
Brownian continuum random tree, in the reduced-tree convention of
Aldous~\cite{AldousCRT1993}. For related Poisson constructions of
surplus edges in random graph limits see
\cite{ABGcritical,GSdirected}. Here the cost order, the directions of
the shortcuts and the disjoint path constraint are part of the optimization.
We derive the reduced trees and their marks directly from the chart.

Start at the root. Take the successive points $S_j$ of a Poisson process
of intensity $q t\,dt$ on $(0,\infty)$, with $S_0=0$. Grow the first
segment from the root, then attach the segment of length $S_j-S_{j-1}$
to a uniform point of length on the preceding tree, independently at
each step given the lengths. Label the new tips. Arrows on the tree
lead towards the root. On each new segment independently put proposals
of intensity
\[
 r\,d\ell\,dz,\qquad 0<z<\infty ,
\]
where $\ell$ is arc length and $z$ is cost. A proposal leads from its
position to a fresh sampled leaf. Here is a precise meaning not requiring
a continuum of independent labels. Use a countable exchangeable system
of sampled tips with the above finite reduced trees. Reserve one sequence
for growing the base tree; reserve disjoint further labels for the
proposals on each new segment in increasing cost order. Use independent
Poisson processes on length and cost, restricting them to the base
segments. Only the increasing union of base segments carries source
processes; extending a finite observation to include a destination
does not generate further proposals on its new pendant edge. Its
intersections with later base segments are covered at their base
discovery times. Paths involving reserved labels are read in the
joint reduced tree. Conditional on a finite base tree, any fixed number of fresh
labels extend it by the same line-breaking rule. This follows from
consistency and exchangeability as proved below. More explicitly, prescribe one infinite sequence of base
labels and one disjoint sequence for each positive integer segment
index, all before sampling. Use the projective law on finite subsets
of this countable set. For each index restrict an independent Poisson
measure on the positive quadrant to its base length, measuring position
from attachment towards the new tip. Assign the $j$th point in order
of cost to the $j$th reserved label of that index. Restrictions to
fewer base segments and a smaller cost cutoff then agree exactly.
No proposal label is reused.

A configuration uses finitely many distinct proposals, joined in
directed cycles by tree paths from their destinations to the next
sources. Require these upward paths to exist and to be vertex-disjoint,
including between cycles. Its pair $(X,Z)$ is the total length of the
tree paths and the sum of the proposal costs. Include $(0,0)$ for
prices. With the nonempty configurations define
\[
 D_*=\min Z,\qquad
 C(x)=\min_{X\ge x} Z\quad (x>0),\qquad
 Q(y)=\max_{(X,Z)}(yX-Z)\quad(y\ge0).
\]
The last maximum includes the empty configuration.
Here $Q(y)$ is a saving, distinct from the transition matrix $Q$
used in the proof below.

\begin{theorem}\label{thm:crossover-new}
In exponential assignment, jointly at any finite list of fixed $x>0$,
and locally uniformly in $y\ge0$ for the price process,
\[
 (n^{3/2}\Delta_n,\ n^{3/2}F_n(x/\sqrt n),\
 n^{3/2}P_n(y/n))\ \Longrightarrow\ (D_*,C(x),Q(y)).
\]
The corresponding means converge, and
\[
 n^{3/2}G_n(x/\sqrt n)\longrightarrow
 g(x)=\sup_{y\ge0}\{xy-\E Q(y)\}.
\]
In particular $n^{3/2}\E\Delta_n\to c_*=\int_0^\infty\Pr(D_*>z)\,dz$
with $1.2578<c_*<\sqrt{6/\pi}$, and
\[
 \Pr(D_*\le t)=\sqrt{\pi/6}\,t-\tfrac14t^2+O(t^3)
 \qquad(t\downarrow0).
\]
Thus the gap law is not exponential. The assertions about $D_*$,
$C(x)$ and $Q(y)$ do not require the small-price tree recursion or
Theorem~\ref{thm:all-window}.
\end{theorem}

\subsection{Reduced paths in the chart}

For $k$ independent uniform labels sampled with replacement, span them
and the root by paths of the chart tree $T$. Give each edge length
$1/\sqrt n$, suppress degree-two vertices, and retain the root, labels
and branching points. We show convergence to the first $k$ segments
above, jointly with the following marks. The sampled ranks divided by
$n$ converge to independent uniforms independent of the limiting reduced
tree. On each macroscopic edge, prefix fractions of its vertices,
with counting measure divided by $\sqrt n$, converge in position and
mark to length times the law of density $2z$ on $[0,1]$.
All these statements hold jointly when further independent labels
are sampled.

Work conditionally on typical $U$ as in Section~\ref{sec:collision-comparison},
also taking $\max_i np_i\le b=1+4\log n$. Here $p$ is a column
vector of the row maxima, and $\pi$ is the stationary probability column.
To spell out the normalization used below, by the first subsection of
Section~\ref{sec:collision-comparison}, $\pi_j=w_j/(n\mu)$ and
$w_j=1-j/n+o(1)$ uniformly. Thus $\mu\to1/2$ and
$\pi^\top g=n\pi^\top Q\pi=n\sum_j\pi_j^2\to(1/3)/(1/2)^2=q$
for $g=nQ\pi$.
Write $A=I-Q+p\mathbf1^\top$. It is unit upper triangular. If a prescribed
subtree with $m=O(\sqrt n)$ vertices $S$ is directed to its specified
root $o\in S$, its probability is
\begin{equation}\label{eq:crtminor}
 n p_o\prod_{i\in S\setminus\{o\}}Q(i,\parent(i))\
       \det(I-Q_{S^c,S^c}).
\end{equation}
Indeed all outside rows must eventually enter $S$; apply the cycle
expansion of Section~\ref{sec:finite}. Conditional on the transitions in
the product, the prefixes at those sources are independent with the
row laws biased by their respective transition. This follows by
integrating the product $n\prod k_i^{-1}$ with the edge restrictions;
the determinant involves only outside rows.

We claim, uniformly for such $S$,
\[
 \det(I-Q_{S^c,S^c})=(1+o(1))\,\pi(S)/(n\pi^\top p).
\]
In fact $A^{-1}=I+O(b^2/n)$ entrywise. For $v=A^{-1}e_j$,
$\mathbf1^\top v=\pi_j/(\pi^\top p)=O(1)$, and
$(I-Q)(v-e_j)=Qe_j-p\mathbf1^\top v$ is centered with sup norm
$O(b/n)$. Sum its iterates by contraction and adjust the constant
to give the required sum. With $B=(A^{-1})_{S,S}$ we have
$\det A_{S^c,S^c}=\det B=1$ by triangularity. The row sums of
absolute entries of $B-I$ are $O(mb^2/n)=o(1)$, whence
$\|B^{-1}\mathbf1-\mathbf1\|_\infty=o(1)$.
For clarity, the rank-one determinant factor is exactly
\[
 1-\mathbf1_{S^c}^\top A_{S^c,S^c}^{-1}p_{S^c}
 =(\mathbf1^\top A^{-1})_S B^{-1}(A^{-1}p)_S
 =\frac{\pi_S^\top B^{-1}\mathbf1_S}{n\pi^\top p}.
\]
The first equality is block inversion using
$\mathbf1^\top A^{-1}p=1$, the second uses $A^{-1}p=\mathbf1/n$.
This proves the claim.

Fix a labelled binary shape with a stem at the root and its $2k-1$
positive integer edge lengths, divided by $\sqrt n$ tending to
strictly positive numbers of sum $z$. The first sampled tip gives a
path to the root; the $j$th subsequent tip attaches to a specified
point of the tree of earlier tips, by the fixed final shape and lengths.
These attachment points are distinct internal points, separated from
one another and all tips and root by macroscopic distances.
Generate the new labels in this order, with independent uniform initial
draws and $Q$ transitions, excluding all previous labels and renormalizing.
On later paths omit the final transition to the previously specified
attachment. There are $k-1$ such missing transitions. The product
of the excluded-mass normalizers, denoted $J_n$, satisfies
\[
 J_n\ \longrightarrow\ \exp(-qz^2/2),\qquad
 \sqrt n\,\pi(S)\ \longrightarrow\ qz
\]
in probability. Here $m=1+\text{sum of the integer lengths}$.
To verify the first assertion write $Y_i$ for the new labels in order,
$g(i)=n\sum_jQ(i,j)\pi_j\le3$. At each step the transition
differs from $Q$ by at most $mb/n$ in total variation, except at
the fixed number of starts. Solving the bounded Poisson equation as
above and applying the bounded-increment tail bound simultaneously
to the $n$ initial rank intervals and $g$ gives maximal prefix
discrepancies from the stationary sums of order
$O_{\Pr}(\sqrt{m\log n}+m^2b/n+1)=o_{\Pr}(m/b)$.
This uses at most $nm+m$ tests and bounded Poisson solutions.
Partial summation against the decreasing row $Q(Y_i,\cdot)$ therefore
gives excluded probability $i g(Y_i)/n+o_{\Pr}(m/n)$ uniformly
at regular steps. Summing by parts once more and using $\pi^\top g=q_n$
gives total hazard tending to $qz^2/2$; maximum hazard tends to zero.
The uniform starts cost $O(km/n)$. The second assertion follows by
the same argument with $n\pi_i$. Generate each prefix jointly with
the new label it sends to, conditioning the pair on avoidance.
The same martingale argument for finitely many interval tests on
prefix fractions, with the same $O(mb/n)$ one-step error, gives
the asserted empirical position and prefix limit, first on subintervals
and then by approximation. Omitted transition sources, root and
branch points cost only $O(k/\sqrt n)$ in this statement.

The unweighted endpoint samples in this construction have a joint
product approximation in total variation: independent uniforms at
the starts, and independent $\pi$ labels at the root, the attachment
points and the last sources of the omitted transitions. Indeed all
these specified observation positions other than fresh starts have
a preceding stretch of $\lceil\log^2 n\rceil$ regular draws disjoint
from the others, for all large $n$. Couple each such stretch to $Q$
at cost $O(mb\log^2 n/n)$ and use contraction. Fresh starts incur
only $O(km/n)$. This estimate is $o((\log n)^{-a})$ for any fixed $a$.

By \eqref{eq:crtminor}, the probability of the shape with these
integer lengths equals the expectation in this sampling scheme of
\[
 (1+o(1)) J_n \,\pi(S)\,
 \frac{n p_o}{n\pi^\top p}
 \prod_{l=1}^{k-1}Q(i_l,j_l),
\]
where the omitted transitions are $i_l\to j_l$. There is no ordering
factor: the tip order is fixed and each ordered set of distinct labels
constructs just one spanned subtree. The product of the root ratio and
the $k-1$ factors $nQ(i_l,j_l)$ is uniformly integrable. Indeed it
is bounded by $b^k$, and the product approximation gives bounded
second moments since $n\sum p_j^2=O(1)$, $\max\pi_j\le3/n$,
$Q(i,j)\le p_j$ and $n\pi^\top p\ge1$. Its expectation under the
product approximation is $q_n^{k-1}$, by stationarity, even when
multiplied by an independent test of the starting labels (with the
corresponding test mean as a factor). Since $\sqrt n\,\pi(S)$ is
bounded on bounded length ranges, the probability multiplied by
$n^{(2k-1)/2}$ tends to
\[
 q^k z\exp(-qz^2/2).
\]
The same holds jointly with the indicated uniform tip and empirical
prefix limits. The calculation is uniform on compact interior
length boxes by the sequential criterion.

This density for each nonplane shape is exactly that of the stated
line-breaking rule: $qS_1 e^{-qS_1^2/2}$ for the first tip, then
$q S_j e^{-q(S_j^2-S_{j-1}^2)/2}/S_{j-1}$ for each increment and
attachment position. The length splitting has unit Jacobian, and
removing the last tip recovers the previous shape. Hence the densities
sum and integrate to one. Riemann sums on compact interior boxes
and exhaustion leave no mass for degenerate shapes, long tails,
coincident samples or other configurations. This also proves
exchangeability and consistency, either by restriction of the
finite sampled trees or directly by the densities. Thus the countable
label construction used above exists.

\subsection{From reduced trees to the optimization}

\begin{proof}[Proof of Theorem~\ref{thm:crossover-new}]
First restrict the jump sources to the subtree spanned by $a$ independent
uniform base tips and the root, and restrict the total scaled cost to
$T<\infty$. Use independent residual proposals as before, now with point
cost $n^{3/2}\xi$. On this subtree there are conditionally Poisson
$T|S|/\sqrt n$ proposals in mean, with independent uniform source in
$S$, destination in $[n]$ and cost in $[0,T]$. These counts are tight
at fixed $a,T$ by reduced-tree convergence. Ignore loops, tree pairs
and repeated pairs; the chance any occurs tends to zero, since
destinations are independent uniforms and the conditional count can
first be bounded. The chance of any ineligible proposal of true cost
at most $T$ tends to zero by the uniform interval bound on $U$ with
width $T/\sqrt n$. The limiting source positions are uniform in
length, the independent prefix fractions have density $2z$, and
destination ranks are independent uniforms. Indeed, first sample
any fixed number of extra independent destination tips; the joint
reduced-tree convergence applies also to the base segments subdivided
by the extra tips. Then sample the source positions independently
on the base subtree and use the empirical marked measures there.
Conditionally on this marked finite tree and the extra destination
labels, uniform sources are sampled with replacement. Hence their
conditional joint law is a product of normalized empirical measures.
The convergence of these measures on each subdivided segment to
length times the same deterministic prefix law proves independence
of the limiting prefix tests from positions and destination ranks;
there is no independence assumption on marks at nearby fixed vertices.
Biasing by the probability of a specified Poisson count uses only
a bounded continuous function of the base length. This order of
argument avoids conditioning a destination to be eligible before
growing its path. The resulting independent thinning probability is
$\int_0^1 2z^2\,dz=r$.

For fixed cuts $a,T$ the list of all nonempty configurations and their
pairs (moved vertices divided by $\sqrt n$, excess times $n^{3/2}$)
therefore converges in law to the corresponding finite list in the
construction. Indeed every selected link has one path from its head to
the next tail, with the combinatorial tests made on the enlarged finite
tree. Distinct positions of sampled sources avoid branch points and
edge endpoints almost surely. Ancestor relations and intersections
are constant under sufficiently small changes of these positions and
positive segment lengths. Counting path vertices rather than edges
changes the normalized length by at most the proposal count divided
by $\sqrt n$. No nonempty configuration has a specified fixed length
or cost with positive probability: condition on the shape and allocation
of positions to edges, and vary one continuous tail position, or one
continuous cost. The length test uses each source exactly once.
The same null assertions apply to the countable union.

Here and in passing to the full list it is enough to count configurations
as permutations of the selected jumps, not ordered cycles with an
extra choice of origins. A given finite permutation determines the
next source for every destination by following the tree steps.
Conversely, disjoint upward paths and intervening jumps give exactly
that permutation. The same uniqueness holds for a fixed valid set
of continuum proposals: on each upward path the first encountered
selected tail has to be used. In particular no multiplicity is needed
in taking minima.

We next justify removal of both truncations. At fixed cost cap $T$,
the expected number of finite configurations of $m$ vertices with
$k$ jumps is bounded by
\[
 C e^{-2z^2/9}\frac{k}{m}\frac{(Tz)^k}{(k!)^2},
 \qquad z=m/\sqrt n ,
\]
by \eqref{eq:finitecode} and \eqref{eq:disjoint}, enlarging $C$
for $m=2$. Thus the count is tight, and uniformly little probability
is lost by restricting $k\le k_0$, $m\le M\sqrt n$ with sufficiently
large fixed $k_0,M$. Indeed the sum in $k$ after division by $z$
is bounded by $T\exp(2\sqrt{Tz})$ by removing one factor of each
factorial, and the resulting Gaussian envelope is summable on these
meshes with mesh weight $1/\sqrt n$. In particular summing the
envelope for $m\le\delta\sqrt n$, $0<\delta\le1$, costs at most
$C_T\delta$ in expectation. No nonempty runner-up witness of bounded
cost escapes in a zero-length limit. On compact $z$ intervals use
the uniformly convergent series.

Given the tree and the base sample, the number of possible lengths
of a climb from a start $v$ whose top lies outside the base subtree
is at most the number $d_a(v)$ of vertices on its path before first
hitting that subtree. For fixed $k,M$, count ordered starts and
lengths as above, choosing one exceptional climb. The probability
of any missed witness is bounded, for this $k$, by
\[
 k\, k!\, n^k(M\sqrt n)^{k-1}
       (T n^{-3/2})^k\ \E d_a(V_0)
 = O_{k,M,T}\big(\E d_a(V_0)/\sqrt n\big),
\]
where $V_0$ is an extra uniform tip. This loose upper bound even
drops both factorial savings. The normalized expectation tends to
$\E(S_{a+1}-S_a)$ by the joint tree limit and uniform integrability:
the height to root of a uniform tip has Gaussian upper tails in
these units by \eqref{eq:disjoint} for one prescribed climb.
Now $\E(S_{a+1}-S_a)\to0$ by the Poisson construction, since
$S_{a+1}^2-S_a^2$ has mean $2/q$ independently of $S_a\to\infty$.
This bound is essential: it deals with solutions selected
\emph{after} seeing the residuals.

On the limiting side the lists increase with the number of base
segments. Their counts under a fixed $T$ have bounded expectations
by the finite count bound, first truncating the counts in the
finite-list convergence and then using monotone convergence.
Therefore the full list under each fixed cost is finite almost surely,
and the base restriction eventually misses none. The two approximation
arguments give joint convergence of the finite-cost lists, in the
sense of bounded tests continuous on each space of finite unordered
lists. One may equivalently order by cost. Conditional on the tree,
counts and cost-ordered source positions for finitely many base
segments below a fixed cost cutoff,
the proposal costs have a joint density on a product of ordered
simplices. They need not be independent in this order. Distinct
configurations differ in at least one proposal by uniqueness of the
wiring, so equality of their sums is a null hyperplane. Take a
countable exhaustion in the number of segments and the cost cutoff.

For a bounded price interval $[0,Y]$ all maximizing nonempty
configurations have $Z\le Y X$. In the finite counting estimate one
may replace $T$ by $Yz$ for each $m$; the resulting bound still has
an integrable Gaussian envelope, this time with the extra factor at
most $\exp(2\sqrt Y z)$. Thus arbitrarily large $X$ can be excluded
uniformly in probability, in both models by finite-list convergence
and monotone exhaustion. This proves existence of the limiting
maximum and convergence in the compact uniform topology by the
continuous maximum of finitely many affine functions. At a fixed cap $Y$ its
supremum is at most $Y\sqrt{\max(1,Y)}\,V_n$ in the finite model:
for $y<1$ use monotonicity up to price $1/n$ if $Y\ge1$,
and if $Y<1$ use convexity and the zero value at the origin.
For hard costs,
\[
 n^{3/2}\Delta_n\le n^{3/2} F_n(x/\sqrt n)
 \le \max(1,x)^3 U_n
\]
for all sufficiently large $n$. Hence all these variables have
uniformly bounded moments of every fixed order by
Proposition~\ref{prop:integrable-window}.
Passing first to the bounded-cost
list, then increasing its cap, gives finite attained minima a.s.,
the distributional limits, and convergence of means. Countably many
integer $x$ suffice for simultaneous finiteness by monotonicity.
The finite mean-quota conjugacy gives the stated formula for $g$:
at fixed $x$, the hard witness with threshold $2x/\sqrt n$
gives $\E n^{3/2}P_n(y/n)\ge 2xy-O_x(1)$ for all large $n$.
This restricts the supremum to a common compact interval. The
mean price curves converge uniformly there by the compact process
convergence and uniform integrability (or by monotonicity and
continuity of the mean limit).

Section~\ref{sec:runner} gives a lower bound without any continuum
calculation. We now use the configuration geometry to sharpen it and
to distinguish the distribution from an exponential law.

\paragraph{Two terms at the lower end.}
For distinct proposals a useful factorial integration rule is to
sample the same number of fresh destination tips and integrate their
source positions against $r$ times length and their costs against
Lebesgue measure. For a finite base this is the ordinary Poisson
factorial formula with fresh labels: conditional on the base,
the labels assigned to any fixed number of points are exchangeable
in the extension, independently of the Poisson locations.
When sources are restricted to the ancestral paths of those tips,
letting the base increase gives integration on the entire paths.
Indeed each missing terminal length has expectation
$\E(S_{a+1}-S_a)\to0$, and products are uniformly integrable
by the Rayleigh marginal for a tip and H\"older. The rule also holds
for a finite union of such paths by the same argument.

Let $N$ count single-proposal cycles of cost at most $t$. Let $U,V$
be the two pendant lengths and $W$ the common stem of a two-tip sample.
The factorial formula gives
\[
 \E N=rt\,\E S_1,\qquad
 \E\binom N2=\tfrac12 r^2 t^2\E[(U+W)(V+W)] .
\]
A two-proposal cycle of total cost at most $t$ with neither proposal
usable alone must have each source on the other tip's exclusive
branch. Conversely this suffices, up to null endpoints. Its expected
count is $r^2 t^2\E[UV]/4$, including the unordered-pair and cost
simplex factors. No inclusion correction beyond these terms is
needed at second order. The third factorial moment of $N$, the
overlap of one single with such a pair, and two distinct such pairs
all cost $O(t^3)$, since they involve three or four distinct points,
each source in the union of the ancestral paths of those tips,
with all the required length moments finite. Configurations with
at least three jumps cost $O(t^3)$ in probability by the preceding
finite count estimate for $T=t\le1$ and passage to the limit.
Thus adding the pair term to $\E N-\E\binom N2$ gives the expansion
up to $O(t^3)$. Now $\E S_1=\sqrt{\pi/(2q)}$, and given $S_2$
the lengths $(U,V,W)$ are uniform on the simplex of that sum,
with $\E S_2^2=4/q=3$. Hence $\E UV=1/4$ and
$\E[(U+W)(V+W)]=5/4$. Substitution gives the asserted coefficients;
an exponential with that initial slope would have quadratic
coefficient $-\pi/12$ rather than $-1/4$.

\paragraph{The gap mean.}
By Proposition~\ref{prop:survival}, the survival function of
$n^{3/2}\Delta_n$ is log-concave. The limiting law is atomless
because the minimum is attained and the countable list has no
fixed cost atoms. Thus log-concavity passes to the limit pointwise.
The right slope of the log survival at zero is $-\sqrt{\pi/6}$.
Writing $a=\sqrt{\pi/6}$ gives
\[
 \Pr(D_*>t)\le e^{-at},\qquad
 \Pr(D_*>t)-e^{-at}=(1/4-\pi/12)t^2+O(t^3).
\]
The comparison is strict on a right neighborhood of zero. Integrating
proves $c_*<1/a$. This bound uses no marked first-change result.

\paragraph{Survival from cycles without shortcuts.}
Fix a finite base and keep proposals of cost at most $t$. Draw an
arrow $i\to j$ between proposals if the destination of $i$ can climb
to the source of $j$, allowing loops. In the vertex set of any
nonempty feasible configuration take a directed cycle with the fewest
vertices. Its cost is no larger. There can be no extra arrow between
its vertices, since following such an arrow and returning along the
cycle would use fewer vertices. Conversely, on a cycle without extra
arrows each successor source lies on the part of its predecessor's
path exclusive to that tip among the selected tips. Otherwise a
second tip could reach the source. These exclusive parts are the
pendant edges of their reduced tree (the entire path for one tip),
up to null endpoints. The climbs are disjoint, so the cycle is
feasible. Only arrows internal to the selected set matter.

For $k$ tips let $U_1,\ldots,U_k$ denote these pendant lengths. The
expected number of such cycles of total cost at most $t$ on the finite
base is bounded by $b_k t^k$, where
\[
 b_k=\frac{r^k}{k\,k!}\E\prod_{i=1}^k U_i
     =\frac{6^{-k/2}\Gamma(k-1/2)}
             {k\,k!\,\Gamma((3k-1)/2)} .
\]
Indeed in the factorial rule the $(k-1)!$ cyclic orders on $k$
labels give a factor $1/k$ after removing labels. The cost simplex
gives $t^k/k!$. Dropping the base restriction bounds the volume for
the sources by the product of the full pendant lengths. The marginal
tree on the tips is unchanged. Conditional on $S_k$ and shape, its
$2k-1$ lengths are uniform on the simplex, giving conditional mean
product $S_k^k\Gamma(2k-1)/\Gamma(3k-1)$. Now $qS_k^2/2$ has the
shape-$k$, rate-one gamma law. Substitution and duplication of the
gamma function give the formula.

Put $\mu(t)=\sum_{k\ge1}b_kt^k$. We claim
\[
             \Pr(D_*>t)\ge \exp(-\mu(t)).
\]
Multiply the finite-base intensity by an integer $m\ge2$, assign
destination tips, then retain each point independently with probability
$1/m$. Given the base, exchangeability of the reserved tips restores
the original joint law on retention. Given the enlarged list and its
tree, each qualifying cycle $J$ without extra arrows is broken with
probability $1-m^{-|J|}$. The breaking events are decreasing in the
independent bits, hence positively associated (condition on the last
bit and apply induction, using nonnegative covariance of two decreasing
functions of one bit). The property of having no extra internal arrow
is unchanged when outside vertices are deleted. Thus the conditional
probability of no feasible competitor through $t$ is at least
\[
 \prod_J(1-m^{-|J|})
 \ \ge\ \exp\left\{-\frac{\sum_J m^{-|J|}}{1-1/m}\right\}.
\]
The expected weighted count is at most $\mu(t)$, since the order-$k$
factorial intensity acquired the factor $m^k$. Apply Jensen, let
$m\to\infty$, then increase the base. Absence events decrease and
every finite configuration eventually appears. This proves the claim
without assuming independence of overlapping cycles.

\paragraph{Numerical lower bound.}
Here $b_1=\sqrt{\pi/6}$, $b_2=1/36$ and
\[
 \frac{b_{k+2}}{b_k}
 =\frac{k(4k^2-1)}{3(3k-1)(3k+1)(3k+3)(k+1)(k+2)^2}
 <\frac{1}{3k^3}\quad(k\ge1).
\]
For $0\le t\le12$ the term ratio is below $1/400$ for $k\ge27$.
Let $P$ retain terms through 28 with the last two multiplied by
$400/399$. A decreasing integrand gives
\[
 c_*\ge\int_0^{12}e^{-\mu(t)}\,dt
 \ge\frac{1}{4000}\sum_{j=1}^{48000}e^{-P(j/4000)}>1.2578 .
\]
The last inequality is integer arithmetic in
\texttt{paper/checks/critical.py}. Bound $\pi$ by alternating sums
in $16\arctan(1/5)-4\arctan(1/239)$, round the coefficients and
Horner evaluation upward in units $10^{-54}$, and for the resulting
$u$ use $(1-u/2^{32})^{2^{32}}\le e^{-u}$. The base is positive
on the grid. Round down initially and after every squaring. The
certified lower sum exceeds $1.25782538$.
\end{proof}

The single-tip calculation also gives the limit of the finite
intensities in \eqref{eq:intensities}. Sample a uniform destination
$v$ and follow its path to the root. Sum over strict ancestors
whose prefix contains $v$. Each such return is a possible jump.
The sampled normalized rank is uniform and independent of the limiting
path and its empirical prefix distribution. The boundary of the
eligibility test has zero mass. Using the one-path moment bounds
of Section~\ref{sec:intensity} to remove length truncation gives
\begin{equation}\label{eq:tipmom}
 a_{j,n}\longrightarrow
 r\,\E\int_0^{S_1} t^j\,dt
 =r\int_0^\infty t^j e^{-qt^2/2}\,dt,\qquad j=0,1,2 .
\end{equation}
Indeed the expectation of the sum on this path with weight $x_e^j$,
divided by $\sqrt n$, is exactly $a_{j,n}$. Replacing path vertex
counts by edge counts changes each normalized length by $1/\sqrt n$.
For $j=0,1,2$ the limits are $\sqrt{\pi/6},1/2,\sqrt{3\pi/2}/4$.
This gives a second route to the tangent bound via
Corollary~\ref{cor:finite-gaptail}.

An explicit finite-integral specification of the mean is as follows.
For base size $a$ and cutoff $z$, draw the base by line breaking.
Given its length $S_a$, sum over $j\ge0$ with weights
$e^{-rzS_a}(rzS_a)^j/j!$. For each $j$ extend by $j$ fresh tips,
choose $j$ independent uniform base positions and costs uniform
on $[0,z]$, and integrate the indicator that no directed cycle
with disjoint ascents has total cost at most $z$. Call the result
$H_a(z)$. Then
\[
 c_*=\lim_{T\to\infty}\lim_{a\to\infty}\int_0^T H_a(z)\,dz .
\]
The inner limit is bounded convergence, the outer one monotone.
Reversing them is not justified by this formula. It is not a
numerical enclosure of $c_*$.

\begin{corollary}[Joining the two scales]\label{cor:cross-large}
With Theorem~\ref{thm:all-window},
as $a\to\infty$,
\[
 \E\sup_{x\ge a}|C(x)/x^3-\kappa|
 +\sup_{x\ge a}|g(x)/x^3-\kappa|
 +\E\sup_{y\ge a}|Q(y)/y^{3/2}-A_*|\longrightarrow0 .
\]
Each random tail supremum tends to zero in every finite $L^p$,
and the random ratios converge almost surely.
\end{corollary}
\begin{proof}
For each integer $a$ use the countable set of rationals above $a$
together with $a$. This gives the full suprema by continuity for
$Q$ and $g$ (finite convex functions in the interior), and by
left continuity for $C$. Indeed on a bounded interval there are only
finitely many feasible alternatives up to the cost of attaining its
right endpoint. Monotonicity also suffices, by squeezing values at a
jump between the two limits. If the assertion fails along a sequence
of integers, monotone convergence gives finite deterministic subsets
at each such integer on which at least a fixed positive error remains.
For each subset choose $n$ so large that its largest argument divided
by $\sqrt n$ (respectively $n$ for prices) tends to zero and its
finite-set errors differ from the corresponding scaled finite problem
by at most $1/a$. This is possible by joint convergence and uniform
integrability at each of finitely many arguments. Apply
Theorem~\ref{thm:all-window} along these sizes: the lower endpoints
$a/\sqrt n$ and $a/n$ have diverging birthday parameters. This is a
contradiction. Monotonicity extends the result to real $a$ and the
decreasing random tail suprema have almost sure limit zero.
For some $\theta>0$ Proposition~\ref{prop:integrable-window} gives
\[
 \E\exp\left(\theta\sup_{x>0}\frac{C(x)}{(1\vee x)^3}\right)
 +\E\exp\left(\theta\sup_{y\ge1}\frac{Q(y)^2}{y^3}\right)<\infty .
\]
Indeed, first use a finite set of arguments and pass the truncated
exponentials to the limit by Theorem~\ref{thm:crossover-new}.
The finite suprema before taking limits are bounded by $U_n$ and
$V_n^2$, respectively. Increase the truncation and the finite sets
through the rationals, using the continuity conventions above. This
gives domination for every finite power. The argument is one-way; a large-argument
asymptotic of the limiting process alone would not give that theorem.
\end{proof}

%% file: parts/forecasts.tex
\section{One approximation across all positive quotas}\label{sec:all-quotas}

The hard-quota mean, the cost at a specified reliability level and
the cost with a quota imposed only in expectation need three different
corrections near the scale $n^{-1/2}$. The next result gives a single
form of approximation for all three. It uses Sections~\ref{sec:collision-comparison}
and~\ref{sec:crt-new}, independently of the uniqueness and undirected
results. There is no rate in this assertion.

For a random variable $X$, write $q_u(X)=\inf\{z:\Pr(X\le z)\ge u\}$,
$0<u<1$. With $C(x),D_*,g(x)$ from Section~\ref{sec:crt-new}, put
\[
 C(0)=D_*,\qquad H_*(x)=\E C(x),\qquad H_u(x)=q_u(C(x)).
\]
The value $C(0)$ denotes the right limit through positive quotas.
The actual problem at zero quota has cost zero.

\begin{theorem}[Uniform relative approximation]\label{thm:composite}
Fix $0<\delta<1/2$. For $0<d\le1$ put $x=\sqrt n\, d$ and
$A_n^{\rm sc}(d)=\mathcal F(d)/(\kappa x^3)$. In exponential square
assignment, the following equivalents hold with relative errors tending
to zero uniformly over all such $d$:
\begin{align*}
 \E F_n(d)&\sim A_n^{\rm sc}(d)\, H_*(x),\\
 q_u(F_n(d))&\sim A_n^{\rm sc}(d)\,H_u(x)
                       &&(\delta\le u\le1-\delta),\\
 G_n(d)&\sim A_n^{\rm sc}(d)\, g(x).
\end{align*}
The quantile assertion is uniform also in $u$. The limits of the first
two correction functions at zero are $c_*$ and $q_u(D_*)$, respectively,
whereas $g(x)\sim 2x^2/\sqrt{3\pi/2}$ there. All three functions
are equivalent to $\kappa x^3$ at infinity. Under \eqref{eq:localclass}
the quantile result holds for $cF_n^Y$, the hard mean for $c\E F_n^Y$
if any positive moment exists, and the last line for $cG_n^Y$ if
also the density is bounded.
\end{theorem}

\begin{proof}
On a compact interval of $x$ the limiting hard curve is the minimum
over finitely many choices almost surely, by the finite-list argument
with the random cap $C$ at the right endpoint (bound it first by
integers). No nonempty configuration has length zero or a given
deterministic positive length with positive probability. Thus $C$ is
continuous at $x$ with probability one for each deterministic
$x\ge0$, from the right at zero. The null set may depend on $x$:
the cost can jump just after a random attainable length is passed.
Domination by the integrable cost
at a larger argument gives continuity of $H_*$. Each $C(x)$ is
positive, finite and atomless. Its survival is log-concave by
Proposition~\ref{prop:survival} and convergence in distribution,
using the gap at zero. Consequently its distribution is strictly
increasing where its values are strictly between zero and one:
a flat interval there contradicts concavity of the log survival
and its value zero at the origin. Hence $H_u(x)$ is jointly
continuous in $(x,u)$ for $u\in(0,1)$, by bracketing the quantile
with two strict CDF inequalities.

If $x_n=\sqrt n\,d_n\to x<\infty$ with $d_n>0$, monotonicity
sandwiches the scaled hard cost between those at fixed neighboring
arguments. Use $n^{3/2}\Delta_n$ as the lower bound at zero.
Theorem~\ref{thm:crossover-new} and the continuity just proved
give convergence in law to $C(x)$, convergence of means and
convergence of quantiles at every $u_n\to u\in(0,1)$.
For the mean quota use the same sandwich at $x>0$: $g$ is finite
convex there and $g(x)\ge x^3/34^2$ by Theorem~\ref{thm:finite}.
At zero use the uniform expansion of Theorem~\ref{thm:smallregime}
and \eqref{eq:tipmom}. They give
\[
 n^{3/2}G_n(t/\sqrt n)=\frac{t^2}{2a_{2,n}}(1+O(t)),
 \qquad a_{2,n}\longrightarrow\sqrt{3\pi/2}/4
\]
for small positive $t$. First fixing $t$ and sending $n$ to infinity
gives the small-$t$ equivalent for $g$. Using the same display at
$t=x_n\downarrow0$ gives relative convergence even though $g(x_n)$
tends to zero. In all these cases
$n^{3/2}A_n^{\rm sc}(d_n)\to1$ by Theorem~\ref{thm:coeffmain}.

Now take $x_n\to\infty$. Corollary~\ref{cor:cross-large} implies
$H_*(x_n),g(x_n)\sim\kappa x_n^3$, and convergence in probability
of $C(x_n)/x_n^3$ gives the same equivalent uniformly for the indicated
quantiles. If $d_n\to0$, use Theorem~\ref{thm:all-window}; if
$d_n\to d>0$, use Theorem~\ref{thm:uniform} and positivity of
$\mathcal F(d)$. In either case $F_n(d_n)/\mathcal F(d_n)$ tends
to one in probability and mean, and $G_n(d_n)/\mathcal F(d_n)\to1$.
Any sequence of violations admits one of the preceding subsequences,
which proves uniformity. For other laws use Theorem~\ref{thm:transfer}
for both expectation ratios. For quantiles its total variation bound
preserves all the convergence-in-law and convergence-in-probability
arguments, including those with varying $d_n$.
\end{proof}

\subsection{When can one number predict the cost?}\label{sec:prediction}
A forecaster knows $n,d$ and the cost law, but cannot inspect the
realized matrix. For a positive random variable $X$ define
\[
 J(X,u)=\sup_{z>0}\Pr\{(1-u)z\le X\le(1+u)z\},\qquad 0<u<1.
\]
The supremum allows a different prediction at every quota.
Independent randomization cannot improve it, by conditioning on the
prediction. Relative error measured against $X$ instead gives the
same supremum, since the family of intervals has the same endpoint ratios.

\begin{corollary}[Predictability threshold]\label{cor:predict}
Under \eqref{eq:localclass}, for every $0<u_0<1$,
\[
 \sup_{0<d\le1,\ u_0\le u<1}
 \big|J(F_n^Y(d),u)-J(C(\sqrt n\,d),u)\big|\longrightarrow0 .
\]
For every fixed $0<u<1$ and every deterministic $0<d_n\le1$,
$J(F_n^Y(d_n),u)\to1$ if and only if $nd_n^2\to\infty$.
\end{corollary}
\begin{proof}
The functional is invariant under positive rescaling. Along any
subsequence with $x_n=\sqrt n\,d_n\to x<\infty$, both $n^{3/2}cF_n^Y(d_n)$
and $C(x_n)$ converge in law to the atomless $C(x)$ by the preceding
proof. The two distribution functions therefore converge uniformly to
the same continuous function (use a finite grid of quantiles).
Probabilities of intervals then differ by $o(1)$ uniformly in both
endpoints. If $x_n\to\infty$, both successes tend uniformly to one
by using centers $\mathcal F(d_n)/c$ and $\kappa x_n^3$ respectively.
This proves uniformity by subsequences.

For fixed $x<\infty$, $C(x)>0$ almost surely and $\Pr(C(x)<t)>0$ for each $t>0$. Indeed the first segment
can have length greater than $x+2$. A proposal of cost below $t$
on its first unit from the root can have a destination whose attachment
to that segment lies farther than $x+1$ from the root. These joint
events have positive probability by line breaking and the Poisson law,
and one such return supplies the required cycle. The interval probability
is continuous in its center and tends to zero at zero and infinity.
Its maximum is attained and strictly below one since every interval
misses a positive lower tail. This excludes any bounded subsequence of $x_n$
if success tends to one. This necessity uses only the bounded-argument
limit, not Lemma~\ref{lem:erase-window}. Sufficiency for $x_n\to\infty$
with $d_n\to0$ is where the moving-window assertion is essential.
\end{proof}

For exponentials the necessity alone also follows from
D'Ambrosio~\cite[Theorem~1 and Section~6.1]{DAmbrosio2026}.
If $\sqrt n\,d_n$ stays bounded, monotonicity and his fixed-multiple
obstruction give $\liminf_n\Pr(n^{3/2}F_n(d_n)<a)>0$ for every
$a>0$. His gap bound gives $\liminf_n\Pr(n^{3/2}F_n(d_n)>b)>0$
for some $b>0$. For $a/b<(1-u)/(1+u)$ no
admissible interval can meet both tails.

\paragraph{Quotas chosen after seeing the matrix.}
Suppose $0<d_n\le1$ is random, possibly selected from the costs,
$d_n\to0$ and $\sqrt n\,d_n\to\infty$ in probability. Then
$F_n(d_n)/d_n^3\to\kappa$ in probability. Indeed choose deterministic
integers $j_n\uparrow\infty$ sufficiently slowly, with $j_n\le n^{1/4}$,
so that $d_n\in[j_n/\sqrt n,1/j_n]$ with probability tending to one.
Apply Theorem~\ref{thm:all-window} on this deterministic interval.
If $d_n\ge n^{-1/2}$ almost surely, domination by $U_n$ from
Proposition~\ref{prop:integrable-window} gives every finite moment.
Without such control even convergence in mean may fail. With independent
probability $1/n$ take $d_n=1/n$ and otherwise take $n^{-1/4}$.
The rare choice alone contributes $n^2\E\Delta_n$ to the mean ratio,
which diverges by Corollary~\ref{cor:runner}.

\paragraph{What a finite budget means.}
A two-sided prediction tests closeness to one number. A budget asks only
that the cost be below a ceiling. At $n=10{,}000$ and $d=0.05$,
Proposition~\ref{prop:strip} rules out $95\%$ accuracy within $10\%$
of the bare cubic value, using no simulation. The asymptotic theorems
give no numerical error for this matrix size. Appendix O of the extended
edition studies both questions statistically at this and one other quota.

%% file: parts/literature.tex
\section{Relation to the literature and limitations}\label{sec:literature}

\paragraph{Exponential matching and assignment.}
The overlapping results presented here were obtained independently
of D'Ambrosio~\cite{DAmbrosio2026}. We became aware of his preprint
during the final preparation of this manuscript.

The normalizations agree: on $K_{n,n}$ divide the sum of mean-$n$ lengths by $n$,
and count the fraction of changed rows. His $D_n^{\rm bip}$ and
$E_n^{\rm bip}$ are $F_n$ and $G_n$. Theorems A and~2 give uniform
absolute convergence to a common profile for both exponential graph
families in mean root units, with almost sure convergence as well
for the hard profile. His Theorem~B takes the size limit first.
The differential systems are equivalent and give the same leading
coefficient $\kappa$; Section~\ref{sec:unique} gives the change of
variables. His Theorem~1 gives simultaneous
high-probability order bounds for $\lceil w_n\sqrt n\rceil\le k\le n$
in square assignment for every $w_n\to\infty$, and shows why the
lower bound cannot extend to a fixed multiple of $\sqrt n$ with
probability tending to one. Proposition~7 bounds the corresponding
expectations. Section~6.1 treats the expected runner-up gap.
We additionally identify the uniform relative equivalent for the
hard quota throughout $\sqrt n\ll k\ll n$, with the supremum error
tending to zero in every fixed $L^r$, $1\le r<\infty$
(Theorem~\ref{thm:all-window}), and the random limit at the
square-root scale (Theorem~\ref{thm:crossover-new}).

\subsection{The Aldous--Percus scaling exponent}
Aldous and Percus~\cite{AldousPercus2003} considered random combinatorial optimization problems on $n$ points, with
edge lengths given either by Euclidean distances between random points or, in the mean-field (random-link) model, by
independent continuous random variables. For a feasible solution $\mathbf x$ with optimum $\mathbf x^\ast$ they set
$\delta_n(\mathbf x)=n^{-1}\#\{\text{edges in }\mathbf x\text{ but not in }\mathbf x^\ast\}$ and
$\varepsilon_n(\mathbf x)=(\text{cost of }\mathbf x-\text{cost of }\mathbf x^\ast)/s(n)$, where $s(n)$ is the
deterministic rate at which the optimal cost grows; in their mean-field and Euclidean models $s(n)=n$. In the
mean-field model of pseudo-dimension $\mathsf d$ the pair lengths are independent and distributed as $n^{1/\mathsf
d}\ell$ with $\ell$ of density $\sim\ell^{\mathsf d-1}$ at $0$, so that nearest-neighbour distances are of order one.
They studied $\varepsilon_n(\delta)=\min\{\varepsilon_n(\mathbf x):\delta_n(\mathbf x)\ge\delta\}$ and its limit
$\varepsilon(\delta)$, proposed that $\varepsilon(\delta)\sim\delta^{\alpha}$ as $\delta\to0$ with a problem-dependent
exponent, argued for $\alpha=2$ for the minimum spanning tree, and gave numerical evidence, from Monte Carlo solution
of recursive distributional equations, for $\alpha=3$ for mean-field minimum matching on the complete graph and for
the mean-field travelling salesman problem; they presented the universality of these exponents as a conjecture, not
a theorem. The excess is normalized by $s(n)$, not by the optimal cost. Their $\varepsilon_n(\delta)$ is defined
instance by instance, with no expectation, and they anticipate that for typical instances it converges, as
$n\to\infty$, to a deterministic function $\varepsilon(\delta)$; the mode of convergence is not specified.

The survey of Aldous and Bandyopadhyay~\cite[Section~7.6.1]{AldousBandyopadhyay2005} uses an explicitly averaged
formulation instead. For a near-optimal matching $M^{(n)}$ it sets $\delta_n(M^{(n)})=n^{-1}\E[\#\text{edges of
}M^{(n)}\setminus M^{(n)}_{\mathrm{opt}}]$ and $\varepsilon_n(M^{(n)})=n^{-1}\E[\mathrm{cost}(M^{(n)})-
\mathrm{cost}(M^{(n)}_{\mathrm{opt}})]$, defines $\varepsilon_n^\ast(\delta)=\min\{\varepsilon_n(M^{(n)}):\delta_n(M^{(n)})\ge
\delta\}$, and anticipates a limit $\varepsilon(\delta)=\lim_n\varepsilon_n^\ast(\delta)$. In the transcription below,
$F_n(d)$ is the bipartite analogue of the Aldous--Percus $\varepsilon_n(\delta)$, and $G_n(d)$ of
Section~\ref{sec:intro} is the bipartite analogue of the Aldous--Bandyopadhyay $\varepsilon_n^\ast(\delta)$. The infimum defining $G_n$ can equivalently be taken over functions
of $Y$ alone, by the penalty argument in Section~\ref{sec:responses}.
Theorem~\ref{thm:finiteupper} concerns a single random matrix simultaneously
at all distances. Theorem~\ref{thm:twoforms} compares the two expectations.

In the square bipartite assignment problem a permutation $\pi$ shares with $\sigma$ exactly the edges $(i,\sigma(i))$
with $\pi(i)=\sigma(i)$, so $\delta_n(\pi)=d_n(\pi)$ when $n$ is taken to be the number of vertices on each side
(normalizing by the total number $2n$ of vertices would halve the distance). Transcribing the pseudo-dimension-one mean-field normalization to
the bipartite model gives edge lengths $nY_{ij}$ with $Y_{ij}\sim\Exp(1)$, and then
$\varepsilon_n(\pi)=nR(\pi)/s(n)=R(\pi)$ with $s(n)=n$. Thus $F_n(d)$ is \emph{exactly} the finite-$n$ Aldous--Percus
function $\varepsilon_n(d)$ transcribed to the square exponential assignment model (a transcription of the
definition, not an identity of the underlying random models), and it is an absolute excess in the
normalization in which $\E\min_\pi E(\pi)\to\zeta(2)$. (The bipartite model is not the one simulated
in~\cite{AldousPercus2003}, whose mean-field matching is on the complete graph.) 
In complete-graph matching both coordinates double on passing from new
edges and total excess divided by the vertex count to changed vertices and
mean root excess. Thus the coefficient $\kappa$ in root units corresponds to
$4\kappa$ with a common vertex divisor. This conversion applies to the definitions. The rate-one
insertion integrals later in~\cite{AldousPercus2003} instead count
incidence at a root, counting each edge at both ends.
A check independent of the exponent is available. If each retained
edge costs an extra $\lambda$, comparison with the original matching
bounds the excess by $\lambda$ times the number of replaced edges.
Thus $\varepsilon\le\lambda\delta$ in either common convention, also
after averaging. The matching row at $\lambda=0.20$ in Table~1
reports $\delta=0.340$ and $\varepsilon=0.089$, whereas
$0.20\cdot0.340=0.068$. Display rounding cannot account for the
difference. We cannot infer the implementation from these figures.
We use the fit $2.3\delta^3$ as historical evidence for the exponent
only. D'Ambrosio~\cite[Section~14.2]{DAmbrosio2026} gives a more
detailed comparison, bounding the possible fit using the reported
prices and disagreements.
\subsection{Rigorous exponent results for other problems}
Aldous, Bordenave and Lelarge~\cite{AldousBordenaveLelarge2008} proved the exponent $2$ for near-minimal spanning
trees in certain lattice and Euclidean models, in expectation form (bounds of order $\delta^2$ on the limsup and
liminf of the normalized expected excess). The same authors~\cite{AldousBordenaveLelarge2009} proved the exponent $2$
for a specific dynamic-programming model. In the list of previous evidence in that paper (item~(i)), the exponent
$3$ is attributed, for the travelling salesman problem and the minimum matching problem in the random link
(mean-field) model, to a non-rigorous cavity analysis, citing~\cite{AldousPercus2003}; the square bipartite assignment
problem is not identified there. The survey of Aldous and Bandyopadhyay~\cite[Section~7.6.1, pp.~1101--1102]{AldousBandyopadhyay2005}, under the
heading of nonrigorous work on scaling exponents, treats near-optimal solutions of mean-field minimum matching on the
complete graph: it defines the limit function $\varepsilon(\delta)$ through a three-component extension of the
matching recursive distributional equation with a Lagrange multiplier (its equation (96)), states that numerical
study of that equation indicates the scaling exponent $3$ for both minimal matching and the travelling salesman
problem (the numerical study cited there, its reference [10], is~\cite{AldousPercus2003}), and states that the main requirement for a rigorous treatment would be proofs of uniqueness and endogeny for
the recursive distributional equations that arise. That discussion does not prove the coupled limit or exponent.

Pagnani, Parisi and Ratiéville~\cite{PagnaniParisiRatieville2003} generalized the cavity method to a system
coupled to its own ground state. In their model, matching on the complete graph with independent lengths uniform on
$[0,N]$ (the mean-field law of pseudo-dimension one), they add a penalty $\varepsilon$ to every edge of the optimal
matching, re-solve, and record the distance $d$ of the new optimum from the old one and its excess cost $\Delta L$
measured with the original lengths. They derived coupled zero-temperature cavity equations for the pair (original
optimum, penalized optimum), assuming a single pure state (replica symmetry), and solved them numerically by a
population algorithm, checking the output against exact optima of instances with $N=400$. This gives a numerical
cavity prediction for the parametric mean excess--distance response to an overlap penalty, with $d$ of order
$\varepsilon^{1/2}$ and
$\Delta L/N$ of order $d^3$; they report a one-parameter fit of the form $\mathrm{const}\times d^3$ for $\Delta L/N$
against $d$ and, in the inset of their Figure~2, a one-parameter fit of the form $\mathrm{const}\times\sqrt\varepsilon$
for $d$ against $\varepsilon$ (that is, $d\sim\varepsilon^{\beta}$ with $\beta=1/2$, hence $\alpha=(\beta+1)/\beta=3$), in
agreement on the exponent with~\cite{AldousPercus2003}.
In their equations (13)--(15) $d$ counts changed vertices as a
fraction of $N$, whereas $\Delta L/N$ counts each edge only once.
Thus the coefficient in these plot units is $\kappa/2$, compared
with $\kappa$ in root units and $4\kappa$ with both edge counts
and costs divided by $N$. They state that a completely analytic
study of their coupled equations might be done but that they did not undertake it, and they note that their approach
describes only the limit $N\to\infty$, with no access to finite-size effects. Uniqueness and endogeny of the coupled
fixed point, which~\cite[Section~7.6.1]{AldousBandyopadhyay2005} identify as the requirement for a rigorous
treatment, are not addressed in that numerical analysis. Also a penalty proportional to the overlap reaches only supporting points of the lower
convex envelope of the excess curve, not necessarily every constrained distance.

At the end of their Section~II, Pagnani, Parisi and Ratiéville
also report numerical evidence for low-lying states with both $d$
and $\Delta L$ on the scale $N^{-1/2}$, outside their calculation.
Houdayer and Martin~\cite[preprint pp.~2--4, (4)]{HoudayerMartin1998}
studied undirected matching with independent link lengths drawn
from the distance law of a three-dimensional Euclidean model.
They observed numerically a first excited loop of size of order
$\sqrt N$ and low excitation energies of order $N^{-1/2}$ in
their extensive total-length units. Neither the link law nor the
normalization is that of the square assignment gap here.

In our bipartite model
the recursion is used through primal and dual projections. Only the original optimum
must be recoverable from the unmarked tree. The projection argument does not use endogeny of the
perturbed process. We treat that separate question in
the extended edition (branch insertion). The repair argument is needed precisely because
the finite lower-quota function need not be convex.
The earlier work of Parisi and Ratiéville on random matching~\cite{ParisiRatieville2000,ParisiRatieville2002}
concerns, respectively, the probability that a point is matched to its $k$-th nearest neighbour and the finite-size
corrections to the mean optimal cost; neither treats solutions at positive distance from the optimum. Aldous and Percus~\cite{AldousPercus2003}, in the paragraph introducing Table~1 and in their discussion of $\varepsilon$-coupling, credit independent numerical work on matching to Ratiéville's Paris--Rome doctoral thesis (reference~11 in the published article, dated 2002 there; the French bibliographic record~\cite{Ratieville2003} gives 2003). We report this attribution secondhand; we have not read the thesis.

\subsection{Essential uniqueness}
Aldous~\cite[Theorem~4]{Aldous2001} proved asymptotic essential uniqueness for the exponential assignment problem: for
every $0<\delta<1$ there is $\varepsilon(\delta)>0$ such that any sequence of permutations $\mu_n$ (allowed to depend on
the costs) whose \emph{expected} fraction of rows differing from the optimum is at least $\delta$ has
$\liminf_n$ expected normalized cost at least $\zeta(2)+\varepsilon(\delta)$. This statement is in expectation and
gives no rate: its proof is by contradiction and yields only $\varepsilon(\delta)>0$. In Section~4.4 of the arXiv
version~\cite[pp.~34--35]{Aldous2001}, Aldous expressly seeks an explicit lower bound on $\varepsilon(\delta)$ and
identifies the obstacle in his infinite-tree formulation: a spatially invariant competing matching may depend on the
whole tree. Theorem~\ref{thm:finite} gives the explicit excess margin
$\delta^3/34^2$ in expectation at every finite size. Adding the expected optimum and taking
a lower limit gives the same margin above $\zeta(2)$. For spatially invariant perfect matchings on the infinite tree,
Theorem~\ref{thm:whole} gives the exact minimum margin $\mathcal F(\delta)$.
\subsection{The rooted chart and its antecedents}\label{sec:chart-antecedents}
Mordant~\cite{Mordant2026} proved a central limit theorem for the optimal cost of the assignment problem with
uniform costs, using shortest-path dual potentials relative to a uniformly random root and the associated
in-arborescence. The overlap with Section~\ref{sec:chart} includes his rooted charts with unit
Jacobian~\cite[Lemma~2.1]{Mordant2026} (our Lemmas~\ref{lem:inverse} and~\ref{lem:jacobian}), his independent gaps of
the ordered potentials~\cite[Lemma~3.3]{Mordant2026} (our Proposition~\ref{prop:spacings}(b)) and his triangular
Ferrers determinant~\cite[Lemma~5.2]{Mordant2026} (our Proposition~\ref{prop:forest}(a)). His gap law is stated for
uniform costs under a product reference law; it should not be confused with the exact exponential model treated
here. Section~\ref{sec:chart} develops the chart for exponential costs, together with the exact conditional
independence of the residuals and the prefix-map description of the tree, and proves everything needed here from
first principles. Mordant's paper does not study near-optimal solutions, tree heights or scaling exponents.

For exponentials, Atashbar~\cite[Section~18, Proposition~18]{Atashbar2026}
gives the fixed-root change of variables and the radial Gamma mixture.
The product law of the residuals follows before marginalization.
The public notes~\cite{Tharunekam2026} cited there give a grounded
Ferrers determinant, independent spacings and censored endpoint laws.
Remark~\ref{rem:NPS} details the overlap and the conversion between
out-trees and in-trees. We claim no priority for these shared results.
On Gaussian limits, which this paper neither uses nor proves:
Wästlund's seminar abstract of April 2026~\cite{WastlundSeminar2026} describes a Gaussian limit for the optimal cost
when a positive proportion of the vertices remains unmatched and calls the perfect-matching case open at that time.
A workshop announcement of Lund University~\cite{WastlundWorkshop2026} lists a talk by Wästlund on 24 September 2026,
``The random assignment problem: sampling and a central limit theorem''. We cite it only as the announcement of that
talk, and infer from it neither a published proof nor any result concerning near-optimal solutions or cubic scaling.

The marginal spacing law of Proposition~\ref{prop:spacings}(b) is the case $m=n-1$ of
\cite[Theorem~2.4]{NairPrabhakarSharma2005}, also stated as~\cite[Theorem~2]{Wastlund2006}; Remark~\ref{rem:NPS}
gives the identification $T_i-T_o=\operatorname{dist}(i,o)=-q_i$. The correspondence of
Proposition~\ref{prop:forest}(b) belongs to the tradition of Joyal's correspondence between maps and doubly rooted
trees~\cite{Joyal1981}; the Rényi--Joyal form of that correspondence~\cite[Section~2.2]{Heilman2022} respects the
prefixes directly (Remark~\ref{rem:NPS}). Neither the marginal spacing law nor the unrestricted
mapping principle is claimed as new here, and neither are the chart density, the residual law, the Ferrers count or the
Gamma-mixture bound. We use these identities to count disjoint climbs and sample viable routes.
\emph{Conditional truncation and tree laws in the asymmetric travelling salesman problem.} Conditional laws of
reduced costs given an optimal dual solution, and shortest-path arguments for the dual variables, have a longer history
in the random asymmetric travelling salesman problem. For uniform costs, Frieze and Sorkin~\cite{FriezeSorkin2007}
give a conditional truncation argument. For a fixed candidate basis with its basic costs
fixed, dual feasibility restricts the remaining entries separately to intervals
truncated by the dual variables, and they bound the dual variables by shortest-path arguments. For exponential costs,
Bell and Frieze~\cite{BellFrieze2026} used memorylessness to describe the conditional law of the nonbasic
reduced costs (their Proposition~5), asserted that an optimal basis tree is a uniformly random member of
a class of spanning trees containing the optimal matching (equation~(15) following their Lemma~7), and bounded the
probability of competing structures by counting paths in the tree linked by nonbasic edges, with a simplex
factorial (their (24)--(26)). The arXiv version of this work was withdrawn on 14 December 2026; the withdrawal
notice states that equation~(15) is incorrect and that the authors had not found a replacement
argument~\cite{BellFriezeArXiv}. That notice concerns the arXiv record, and we make no statement about the status of
the journal article. We cite the work only as historical context and as a precedent for the path-counting idea of
Section~\ref{sec:lower}; our proofs do not rely on it, and we have not checked its counting argument. Two differences from our setting should be noted. First, a bound on the number of
nonbasic arcs (our jumps) alone cannot bound the Hamming distance, since a single jump can close a long climb along
the tree. We control lengths through the counting and collision estimates of
Section~\ref{sec:lower}. Second, the tree law asserted in~\cite[equation~(15)]{BellFrieze2026} is a
different statement from Proposition~\ref{prop:spacings}(a). A unique optimal assignment does not determine a unique
optimal basis tree: for $n=2$ with the identity optimal, dual feasibility with tight diagonal requires only
$d_2-Y_{21}\le q_2-q_1\le Y_{12}-d_1$, an interval of positive length whose two endpoints give different tight trees,
so a law on optimal bases needs a selection rule. Moreover, not every spanning tree of the bipartite graph that
contains the optimal matching becomes an in-arborescence after contracting the matching: for $n=3$, the matching
together with the arcs $1\to2$ and $1\to3$ is a bipartite spanning tree, but after contraction vertex $1$ has two
outgoing arcs. In Section~\ref{sec:chart} the root is chosen first, independently of the costs; for that root the
shortest-path in-tree is unique off a null set, so the rooted trees partition the aligned cost space into disjoint
charts, and the chart density and the Ferrers count give equal weight exactly to the eligible rooted pairs. No rule for
choosing among optimal bases is assumed.

\subsection{Other related work}
Two other observables distinguish related questions from the distance constraint.
\begin{itemize}[leftmargin=*]
\item Mordant and Segers~\cite{MordantSegers2020} study the maxima and near-maxima of the random assignment field with
Gaussian weights, proving superconcentration of the maximum and a structural result on the set of
near-maximal assignments. Their near-maximal set is defined by the relative threshold $(1-\varepsilon)\E\max$ on the
value of the field, not by a prescribed Hamming distance from the sample optimizer; the weights are Gaussian, and
no distance-versus-excess exponent is proved.
\item Shkrob~\cite{Shkrob2026} determines the limiting free energy of the bipartite random assignment problem for all
pseudodimensions at positive temperature, and deduces the exponential growth rate of the number of assignments whose
normalized cost is at most the limiting ground-state constant plus a fixed $\varepsilon>0$. That threshold is not
literally the random optimum at finite $n$, and the statement concerns counting below a fixed threshold, not the
minimal excess at a given distance or the distance of the counted assignments from the optimum; it does not imply or
use a cubic law. The author lists the geometry of the solution space as a direction for future work.
\end{itemize}

\emph{Stability and near-optimal sets.} Chatterjee and Ray~\cite{ChatterjeeRay2024} study the stability of solutions of
random optimization problems under small perturbations of the input. Besides the Euclidean travelling salesman
problem and several spin-glass and random-matrix models, they treat the random assignment problem with the
normalized Hamming distance in their Section~3.5 (pp.~48--50 of the cited version), with unscaled costs as here, and
they attribute asymptotic essential uniqueness for this problem to Aldous~\cite{Aldous2001}. For i.i.d.\ costs with a
density on $[0,\infty)$ of finite mean satisfying their regularity assumption, their Proposition~3.5.2 proves that
for every $\varepsilon>0$ the $\varepsilon$-packing numbers, in the normalized Hamming distance, of the sets of
assignments whose cost exceeds the minimum by at most $\theta_n$ form a tight sequence when $\theta_n=O(1/n)$. Their
Remark~3.5.3 recalls Aldous's essential uniqueness theorem for exponential costs and states that it suggests, though
it does not directly imply, the stronger assertion that these packing numbers converge weakly to $1$ whenever
$\theta_n=o(1)$; their Theorem~3.5.4 proves stability of the optimal assignment when single cost entries are
resampled. This is close conceptual prior work on the geometry of near-optimal assignments. Tightness of a packing
number at a fixed separation does not exclude a single competitor at macroscopic distance with small excess, and it
gives neither a cubic margin nor a matching construction.
For exponential costs, the qualitative assertion of their Remark~3.5.3 already follows
from~\cite[Theorems~1 and~4]{Aldous2001} by a short argument. Let $\theta_n\ge0$ be deterministic with $\theta_n\to0$,
and suppose that for some $\delta>0$ the probability that some assignment of excess at most $\theta_n$ is at
normalized Hamming distance at least $\delta$ from the optimum stays at least $\eta>0$ along a subsequence. Along
that subsequence let $\mu_n$ be the first such assignment in a fixed enumeration of the permutations, and the optimum
when there is none (a measurable selection, since there are finitely many permutations); off the subsequence let
$\mu_n=c\circ\sigma$ for an $n$-cycle $c$. Then the expected fraction of rows where $\mu_n$ differs from the optimum is
at least $\eta\delta$ for every $n$, while along the subsequence $\E E(\mu_n)\le\E E(\sigma)+\theta_n\to\zeta(2)$, which
contradicts~\cite[Theorem~4]{Aldous2001} applied with $\delta'=\min\{\eta\delta,1/2\}\in(0,1)$ in place of $\delta$. Hence that probability tends to zero for every $\delta>0$, and taking
$\delta=\varepsilon/2$ the $\varepsilon$-packing numbers equal $1$ with probability tending to one. (Here an
$\varepsilon$-packing is a set of assignments at pairwise normalized Hamming distance greater than $\varepsilon$; if
``at least $\varepsilon$'' is used instead, the statements of this paragraph hold with $\varepsilon/2$ replaced by
$\varepsilon/3$.)

In fact, choose $b_n\sqrt n\to\infty$ with $b_n\downarrow0$ and any $a<1/81$ positive.
Theorem~\ref{thm:finite} puts every nonnegative excess sublevel $\theta$ on one common
high-probability event in a ball of radius $\max(b_n,(\theta/a)^{1/3})$ about the optimum.
This gives packing number one whenever twice this radius is at most the specified separation.
\paragraph{Deletion prices.}
The least increase from forbidding a single original edge, minimized over
original edges, is exactly $\Delta_n$, since every different matching omits
such an edge. For the related Vickrey payments and their sum see
Chebolu, Frieze, Melsted and Sorkin~\cite{CheboluEtAl}. A sum of deletion
prices does not determine their minimum or the response to a common surcharge.

\paragraph{Stability radius.}
The distance in entrywise maximum norm to a tie for the optimum is
$T_n^*/(2n)$. Indeed, for a competitor moving $m$ rows a perturbation of
size $z$ closes the gap by at most $2mz$, attained by raising the old and
lowering the new entries on those rows. The same translation of
optimality regions occurs in exact regularization. For the Birkhoff
polytope, adding $\lambda\|X\|_F^2/2$ preserves the optimizing
permutation matrix precisely up to $\lambda=T_n^*/n$: the gradient
there adds $\lambda$ to each selected entry, so the first-order
condition tests all competing permutations at that surcharge.
See Friedlander, Kubal, Plan and Scott~\cite[Section~2.1.1]{FKPS2025}
for Gaussian costs and Friedlander~\cite[Lemma~2.4]{Friedlander2026}
for the translated cones. Friedlander~\cite[Corollary~4.1]{Friedlander2026}
derives an exponential limit for the scaled stability radius under Gaussian
perturbations at a neutral base cost, including the assignment problem.
Theorem~\ref{thm:first} treats independent exponential costs and uses
translation of the selected entries together with the law of the spacings.

\subsection{Scope}
The fixed-price identification and
iterated coefficient are independent of Section~\ref{sec:collision-comparison}.
Neither the comparison nor the critical law gives an effective error in
Theorem~\ref{thm:composite}. For undirected matching the supplement
gives a logarithmic window and a necessary scale condition under
their respective regularity assumptions. Full shrinking-window
sufficiency in that model remains open here. We make
no assertion for Euclidean costs or the travelling salesman problem.